\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[width=160mm,height=240mm,centering]{geometry}
\usepackage{enumitem}
\usepackage{booktabs,array}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,90,220}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,filecolor=linkblue]{hyperref}
\newcommand{\repo}{https://github.com/alonamit1729/planar-distance-sets}
\newcommand{\reporef}{main}
\newcommand{\gfile}[2]{\href{\repo/blob/\reporef/#1}{\texttt{#2}}}
\newcommand{\gdir}[2]{\href{\repo/tree/\reporef/#1}{\texttt{#2}}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{introthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}

\newcommand{\cO}{\mathcal O}

\newcommand{\cA}{\mathcal A}

\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}

\newcommand{\cG}{\mathcal G}

\newcommand{\cJ}{\mathcal J}

\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}

\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}

\newcommand{\fa}{\mathfrak a}

\newcommand{\fc}{\mathfrak c}
\newcommand{\fd}{\mathfrak d}

\newcommand{\ff}{\mathfrak f}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fn}{\mathfrak n}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fP}{\mathfrak P}

\newcommand{\fJ}{\mathfrak J}
\newcommand{\fB}{\mathfrak B}
\newcommand{\fT}{\mathfrak T}

\newcommand{\tP}{\tau\mathfrak P}
\newcommand{\ha}{\widehat{\mathfrak a}}

\newcommand{\hnM}{\widehat{\mathfrak n}_{0,M}}

\newcommand{\bN}{\mathbf N}

\newcommand{\eps}{\varepsilon}

\newcommand{\sB}{\mathsf B}
\newcommand{\sn}{\mathsf n}
\newcommand{\sa}{\mathsf a}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Leb}{\mathrm{Leb}}

\newcommand{\covol}{\operatorname{covol}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\pos}{\operatorname{pos}}
\newcommand{\Ram}{\mathrm{Ram}}

\newcommand{\Sq}{\operatorname{Sq}}

\newcommand{\ctri}{c_{\triangle}}
\newcommand{\csq}{c_{\square}}

\newcommand{\KR}{K_{\R}}
\newcommand{\FR}{F_{\R}}
\title{Norms in number fields}
\author{Alon Amit}
\date{23 December 2026}

\begin{document}
\begin{abstract}
Let $K/F$ be a quadratic extension of number fields. We prove a norm analogue of
Kneser's theorem at the finite places: for compact open sets $X,Y$ in a product of local
rings of $K$, the image measure of the norms of $X-Y$ is at least $\sqrt{|X|\,|Y|}$, with
equality for $X=Y$ exactly on translates of products of an ideal and a ``saturated''
subgroup, which need not be an ideal. At the infinite places the analogous inequalities
have the sharp constants $4/\pi$, $1$ and $6/\pi$. For $K\subset\C$ stable under complex
conjugation and $F=K\cap\R$, we count the relative norms of the integers of $K$ in boxes
of $F$: for a CM field their number is asymptotic to $\beta_K\,x/\sqrt{\log x}$ with an
explicit constant $\beta_K$, uniformly in the shape of the box and equidistributed in
residue classes, and a version by type holds for every $K$. As a consequence, a box of
$n$ integers of a CM field $K$ has $(\kappa_K+o(1))\,n/\sqrt{\log n}$ distinct relative
norms of differences, with an explicit $\kappa_K$, and for every $K$ suitable boxes
have at most that many. Finally we show that $\kappa_K=0.70449\ldots$ for
$\Q(\sqrt{-3})$, $\kappa_K=0.97303\ldots$ for $\Q(i)$, and $\kappa_K>1.06$ for every other
field: by the class number formula and Chevalley's formula for CM fields, and by a
packing bound for units of relative norm one otherwise.
\end{abstract}
\maketitle
\tableofcontents

% ---- s1-intro.tex ----
\section{Introduction}\label{nf:sec:intro}

Let $K/F$ be a quadratic extension of number fields with norm $N=N_{K/F}$. This paper is
about three questions on the values of $N$: how large the set of norms of the
differences of a set must be, how many relative norms of integers of $K$ lie in a box of
$F$, and how few norms the differences of a box of integers of $K$ can have. The answers
are asymptotic, with explicit constants, and in the third two fields stand apart from
all others.

The results grew out of the study of planar point sets with few distinct distances
\cite{amit-ar}: if $K\subset\C$ is stable under complex conjugation, the squared distance
between two points $z,z'\in K$ is $N(z-z')$, with $F=K\cap\R$. Distances do not appear
in this paper except as a motivation, and the results are stated and proved for
their own sake.

\subsection{The norm Kneser inequality}

Kneser's theorem \cite{kneser} bounds the size of a sumset $A+B$ in an abelian group
from below by $|A|+|B|$, up to a correction by the stabilizer. The analogue that we need
replaces the sumset by the set of norms $N(X-Y)$ and the counting measure on the target
by a natural measure on norms. Let $v_1,\dots,v_m$ be finite primes of $F$, for
instance the primes dividing an integer $M$, and let
$G=\cO_{K,v_1}\times\dots\times\cO_{K,v_m}$, where $\cO_{K,v}=\cO_K\otimes_{\cO_F}\cO_v$ is
the completion of $\cO_K$ at $v$ (a product of two copies of $\cO_v$ if $v$ splits in
$K$). Let $N\colon G\to\prod_i\cO_{v_i}$ be the norm, coordinate by coordinate, let
$|\cdot|$ be the Haar probability measure on $G$, and let $\nu$ be the product of the
Haar probability measures of the sets $N(\cO_{K,v_i})\subseteq\cO_{v_i}$
(Section~\ref{nf:sec:local}, where $G$ may be any finite product of such factors, over
any nonarchimedean local fields).

\begin{introthm}[Norm Kneser inequality; Theorems~\ref{cm:thm:NK} and \ref{ds:thm:astraB}]
For all nonempty compact open $X,Y\subseteq G$,
\[
   \nu\bigl(N(X-Y)\bigr)\ \ge\ \sqrt{|X|\,|Y|},
\]
in particular $\nu(N(X-X))\ge|X|$. Equality $\nu(N(X-X))=|X|$ holds exactly for the
translates of products $H\times I$, where $I$ is an open ideal of the split factors and $H$
is an open subgroup of the nonsplit factors that is \emph{saturated}: a module over the
algebra generated by the units of norm one. Over $\Q_2$ the saturated subgroups include
sets that are not ideals, such as $\Z_2+2\Z_2[\sqrt{-2}]$ in $\Z_2[\sqrt{-2}]$.
\end{introthm}

The geometric-mean form, the classification of the cases of equality and the example
are due to ChatGPT-Astra \cite{astra}; Section~\ref{nf:sec:local} gives complete proofs,
over an arbitrary nonarchimedean local field. At the infinite places the norm is $|z|^2$
at a real place of $F$ below a complex place of $K$ (we call such places
\emph{Euclidean}), $xy$ at a real place that splits (\emph{Lorentzian}), and $z_1z_2$ at a
complex place. The analogue of Theorem~A has the sharp constants $\frac4\pi$, $1$ and
$\frac6\pi$, attained by the disc, the diamond $\{|x|+|y|\le1\}$ and the set
$\{|z_1|+|z_2|\le1\}$ (Theorem~\ref{nc:lem:twoset}); the two can be combined into an
inequality for sets with all kinds of places at once (Theorem~\ref{nc:thm:NKinf}).

\subsection{Relative norms in boxes}

Let $K\subset\C$ be as above, with $F=K\cap\R$ of degree $g$, and let $\fa$ be a
fractional ideal of $K$. Let $e$, $l$, $s$ be the numbers of Euclidean, Lorentzian and
complex places of $F$ (Section~\ref{nf:sec:setting}); $K$ is a CM field exactly when
$l=s=0$. Let $r$ be the number of primes of $F$ that ramify in $K$, $\chi$ the quadratic
character of $K/F$, $\rho_F$ the residue of $\zeta_F$ at $1$, and
\[
  \beta_K=2^{1-r}\sqrt{\frac{L(1,\chi)\,E}{\pi\,\rho_F}},\qquad
  E=\prod_{\fp\ \mathrm{ramified}}\Bigl(1-\frac1{N\fp}\Bigr)^{-1}\prod_{\fp\ \mathrm{inert}}
  \Bigl(1-\frac1{N\fp^2}\Bigr)^{-1}.
\]

\begin{introthm}[Norms in boxes; Theorem~\ref{nc:thm:EQ}, Corollary~\ref{qr:thm:A}]
Let $K$ be a CM field. The number of $\delta\in F$ with $0<\sigma_j\delta\le X_j$ for
$1\le j\le g$ that are norms $N(y)$ of nonzero elements $y\in\fa$ is
\[
  (\beta_K+o(1))\,\frac{x}{\sqrt{d_F}\,N\fa\,\sqrt{\log x}},\qquad x=X_1\cdots X_g\to\infty,
\]
uniformly in the shape of the box, and these norms are equidistributed in residue
classes according to explicit local densities. For every $K$, CM or not, the same holds
for the norms whose \emph{type} \textup{(}the position of
$\nu$ relative to the box, place by place\textup{)} lies in a given cell, with the factor
$\Leb(\cD)$ for the volume of the cell.
\end{introthm}

For $K=\Q(i)$ and $\Q(\sqrt{-3})$ this contains the theorems of Landau \cite{landau} and
Bernays \cite{bernays} on integers that are sums of two squares or of the form
$u^2+uv+v^2$. The exponent $\frac12$ of the logarithm and the existence of an asymptotic
for norms of principal ideals ordered by their norm are due to Odoni \cite{odoni3}; the
counts in boxes, their uniformity and the constant $\beta_K$ are new as far as we know
(Remark~\ref{nf:rem:odoni}).

\subsection{Norms of difference sets, and the gap}

For a finite set $S\subset K$ let $\cN^\Delta(S)$ be the number of distinct relative
norms $N(z-z')$, $z\ne z'\in S$. Theorems A and B combine to give the size of
$\cN^\Delta$ for boxes. The answer is governed by the constant
\[
  \kappa_K=2^l\,6^s\,m_K=\beta_K\Bigl(\frac2\pi\Bigr)^{e}\Bigl(\frac3\pi\Bigr)^{s}
  \sqrt{|d_F|\,N\fd_{K/F}} ,
\]
where $m_K$ is defined in \eqref{nc:eq:mK}.

\begin{introthm}[Differences of boxes; Theorems~\ref{qr:thm:B} and \ref{nf:thm:diamond}]
If $K$ is a CM field and $M$ is a box of $n$ points of $\fa$ \textup{(}with a polydisc or
any convex Reinhardt window\textup{)}, then $\cN^\Delta(M)=(\kappa_K+o(1))\,n/\sqrt{\log n}$
as $n\to\infty$. For every $K$, the boxes whose windows are diamonds at the Lorentzian
places and the sets $\{|z_1|+|z_2|\le R\}$ at the complex places satisfy
$\cN^\Delta\le(\kappa_K+o(1))\,n/\sqrt{\log n}$.
\end{introthm}

By \cite{amit-ar} the constant $\kappa_K$ is also a lower bound for every dense subset
of every box (Theorem~\ref{nf:thm:dense}), so $\kappa_K$ is the sharp constant for
$\cN^\Delta$ in $K$. The last theorem compares the fields.

\begin{introthm}[The gap; Theorem~\ref{qr:thm:gap}]
Let
$\ctri=\frac{2\sqrt3}\pi C_3=0.70449\ldots$ and $\csq=\frac4\pi b=0.97303\ldots$, where
$C_3$ is Bernays's constant for the form $u^2+uv+v^2$ and $b$ the Landau--Ramanujan
constant. Then $\kappa_{\Q(\sqrt{-3})}=\ctri$ and $\kappa_{\Q(i)}=\csq$; for every other
CM field $\kappa_K\ge1.066$; and for every field that is not CM, $\kappa_K>1.143$.
\end{introthm}

So among all fields, the Eisenstein integers have the fewest norms of differences,
followed by the Gaussian integers, and every other field is above $1$. For imaginary
quadratic fields, and their orders, this ranking is due to Moree and Osburn
\cite{moree-osburn}. In degree $4$ and more, the CM case rests on the class number
formula and Chevalley's formula for ambiguous classes, which make every ramified prime
help; the non-CM case rests on a packing bound for the units of relative norm one
(Theorem~\ref{nc:thm:packing}): a unit $u\ne1$ with $N(u)=1$ satisfies
$|N_{F/\Q}((u-1)(u^{-1}-1))|\ge1$, which prevents units of norm one from being close to
$1$ at all places at once. No lower bound for an $L$-value is used.

\subsection{Organization}

Section~\ref{nf:sec:setting} fixes the setting and lists the classical theorems we use,
with the sources against which each was checked. Section~\ref{nf:sec:local} proves
Theorem~A, and Section~\ref{nf:sec:infinite} its archimedean analogue.
Section~\ref{nf:sec:count} proves Theorem~B, Section~\ref{nf:sec:differences}
Theorem~C, and Section~\ref{nf:sec:gap} Theorem~D. Section~\ref{nf:sec:numerics}
reports numerical checks, Section~\ref{nf:sec:earlier} compares with earlier work, and
Section~\ref{nf:sec:provenance} says how the paper was produced.

The results are proved in full, except for the archimedean cases of equality, which we
quote. Their application to planar point sets with few distinct distances is in
\cite{amit-ar}, which uses them.
% ---- end s1-intro.tex ----
% ---- s2-setting.tex ----
\section{The setting, and the classical theorems we use}\label{nf:sec:setting}

\subsection{Fields and places}\label{nc:sub:setting}

Throughout, $K\subset\C$ is a number field with $\overline K=K$ and $K\not\subset\R$;
$\tau$ is the restriction of complex conjugation to $K$, $F=K\cap\R$ is its fixed field,
so $[K:F]=2$, and $N=N_{K/F}$, $N(z)=z\,\tau z$. Let $g=[F:\Q]$. A place $\rho$ of $F$ is
of one of three kinds:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item \emph{Euclidean}: $\rho$ is real and $K\otimes_FF_\rho\cong\C$. Above $\rho$ there is
one complex place $\sigma_\rho$ of $K$, and $\rho(N(z))=|\sigma_\rho z|^2$.
\item \emph{Lorentzian}: $\rho$ is real and $K\otimes_FF_\rho\cong\R\times\R$. Above
$\rho$ there are two real places $\sigma_\rho$ and $\sigma'_\rho=\sigma_\rho\circ\tau$ of
$K$, and $\rho(N(z))=\sigma_\rho(z)\,\sigma'_\rho(z)$.
\item \emph{complex}: then $K\otimes_FF_\rho\cong\C\times\C$, there are two complex
places $\sigma_\rho$, $\sigma'_\rho=\sigma_\rho\circ\tau$ of $K$ above $\rho$, and
$\rho(N(z))=\sigma_\rho(z)\,\sigma'_\rho(z)$ for an embedding $\rho$ and the embedding
$\sigma_\rho$ of $K$ that extends it.
\end{itemize}
Let $e$, $l$, $s$ be the numbers of Euclidean, Lorentzian and complex places, so
$g=e+l+2s$, and let $k=l+s$. The triple $(e,l,s)$ is the \emph{signature} of $K$. The
place $\rho_1$ given by the inclusion $F\subset\R$ is Euclidean, with $\sigma_{\rho_1}$ the
inclusion $K\subset\C$; so $e\ge1$. The field $K$ is a CM field if and only if $k=0$.
We write $n_\rho\in\{1,2\}$ and $n_\sigma\in\{1,2\}$ for the local degrees of places of
$F$ and of $K$ ($1$ for real, $2$ for complex places).

Every quadratic extension $K/F$ of number fields in which at least one real place of $F$
becomes complex arises in this way, after an embedding of $K$ in $\C$ that extends such
a place; so the setting is that of an arbitrary quadratic extension with a
distinguished Euclidean place. The local statements of
Sections~\ref{nf:sec:local} and~\ref{nf:sec:infinite} hold for every quadratic
extension of number fields, and we say so where it matters.

\emph{Radii} are vectors $R=(R_\sigma)_\sigma\in\R_{>0}^{e+2k}$ indexed by the places
$\sigma$ of $K$. For a fractional ideal $\fa$ of $K$ the \emph{box} (or \emph{model set})
is
\[
   M(\fa,R)=\{z\in\fa:\ |\sigma z|\le R_\sigma\ \text{for every place $\sigma$ of $K$}\}
   \subset\C .
\]
With $\KR=K\otimes_\Q\R=\prod_\sigma K_\sigma=\C^e\times(\R^2)^l\times(\C^2)^s$ and
\[
  \sB(R)=\{w\in\KR:\ |w_\sigma|\le R_\sigma\ \forall\sigma\},\qquad
  x(R)=\prod_\sigma R_\sigma^{\,n_\sigma},\qquad
  \vol\sB(R)=\pi^{e+2s}\,4^{l}\,x(R),
\]
we have $M(\fa,R)=\fa\cap\sB(R)$; the covolume of $\fa$ in $\KR$ is
$\covol(\fa)=2^{-e-2s}\sqrt{|d_K|}\,N\fa$.

\paragraph{Arithmetic invariants.} Let $d_F$, $d_K$ be the discriminants and $\fd=\fd_{K/F}$
the relative discriminant, so $|d_K|=d_F^2\,N\fd$. Let $\Ram$ be the set of finite
primes of $F$ that ramify in $K$, $r=|\Ram|$, $\chi$ the quadratic Hecke character of
$K/F$ \textup{(}$\chi(\fp)=1$ for split and $-1$ for inert primes\textup{)}, $\rho_F$ the
residue of $\zeta_F$ at $1$, and
\begin{equation}\label{nc:eq:mK}
\begin{gathered}
  E=\prod_{\fp\in\Ram}\Bigl(1-\frac1{N\fp}\Bigr)^{-1}\prod_{\fp\ \mathrm{inert}}
  \Bigl(1-\frac1{N\fp^2}\Bigr)^{-1},\qquad
  \beta_K=2^{1-r}\sqrt{\frac{L(1,\chi)\,E}{\pi\,\rho_F}},\\
  m_K=\beta_K\Bigl(\frac2\pi\Bigr)^{e}\Bigl(\frac12\Bigr)^{l}\Bigl(\frac1{2\pi}\Bigr)^{s}
  \sqrt{|d_F|\,N\fd},\qquad
  \kappa_K=2^l\,6^s\,m_K=\beta_K\Bigl(\frac2\pi\Bigr)^{e}\Bigl(\frac3\pi\Bigr)^{s}
  \sqrt{|d_F|\,N\fd}.
\end{gathered}
\end{equation}
For a CM field $\kappa_K=m_K$, and we also write $c_K$ for it. Norms of ideals written
$N\fc$ without a subscript are absolute norms, for ideals of $K$ and of $F$;
$N_{K/F}\fc$ is the relative norm of an ideal. $\mu_K$ is the group of roots of unity
of $K$, $w_K=|\mu_K|$, $U=\cO_F^\times$, $U^1=\{u\in\cO_K^\times:N(u)=1\}$, and $h=h_F$
and $h_K$ are the class numbers. Logarithms are natural, $e(t)=e^{2\pi it}$, and
$\sa(x)=x/\sqrt{\log x}$ is the unit in which norms are counted.

\subsection{The norm at infinity, types, and balanced radii}\label{nf:sub:infinity}

$\FR=F\otimes_\Q\R=\R^{e+l}\times\C^s$, with Lebesgue measure, and
\[
  \bN\colon\KR\to\FR,\qquad \bN(w)_\rho=|w_{\sigma_\rho}|^2\ \ (\rho\ \text{Euclidean}),
  \qquad \bN(w)_\rho=w_{\sigma_\rho}w_{\sigma'_\rho}\ \ (\text{otherwise}).
\]
For $z\in K$, $\bN(z)=N(z)$ under the embeddings $K\subset\KR$, $F\subset\FR$. The
automorphism $\tau$ extends to $\KR$: it is complex conjugation on the factor
$\C$ at a Euclidean place and exchanges the coordinates $\sigma_\rho,\sigma'_\rho$
elsewhere; $\bN(w)=w\,\tau w$. For $c>0$ let $\sB_c=\sB((c,\dots,c))$ and
\[
  \fT_c=\bN(\sB_{\sqrt c})=[0,c]^e\times[-c,c]^l\times\{v\in\C:|v|\le c\}^s,\qquad
  \vol\fT_c=c^{g}\,2^l\,\pi^s ,
\]
and let
$\FR^\circ=\{t\in\FR:\ t_\rho>0\ (\rho\ \text{Euclidean}),\ t_\rho\ne0\
(\text{otherwise})\}$.

Let $\fn_0=N_{K/F}\fa$, with $\covol(\fn_0)=2^{-s}\sqrt{|d_F|}\,N\fa$ in $\FR$; thus
\begin{equation}\label{nc:eq:covolratio}
   \frac{\covol(\fa)}{\covol(\fn_0)}=2^{-e-s}\sqrt{|d_F|\,N\fd}.
\end{equation}
For $\nu\in\fn_0\setminus\{0\}$ let $\fm_\nu=\nu\fn_0^{-1}$, an integral ideal of $F$.
Put
\[
  \cN_\fa=\{N(y):\ y\in\fa,\ y\ne0\}\subseteq\fn_0 .
\]
Elements of $\cN_\fa$ lie in $\FR^\circ$. With \eqref{nc:eq:covolratio} the constant
$\kappa_K$ of \eqref{nc:eq:mK} reads
\begin{equation}\label{nf:eq:kappacinf}
   \kappa_K\ =\ c_\infty\,\beta_K\,\frac{\covol(\fa)}{\covol(\fn_0)},\qquad
   c_\infty:=\Bigl(\frac4\pi\Bigr)^{e}\Bigl(\frac6\pi\Bigr)^{s};
\end{equation}
this is the form in which it arises (Section~\ref{nf:sec:differences}).

\paragraph{Types.} For radii $R$ let $X_\rho=X_\rho(R)$ be $R_{\sigma_\rho}^2$ at
Euclidean places and $R_{\sigma_\rho}R_{\sigma'_\rho}$ at the others; then
$x(R)=\prod_\rho X_\rho^{\,n_\rho}$. For $w\in\KR$ write $w/R=(w_\sigma/R_\sigma)_\sigma$.
The \emph{type of $\nu\in F^\times$ at scale $R$} is
\[
   t_R(\nu)=\bigl(\rho(\nu)/X_\rho\bigr)_\rho\in\FR ;\qquad
   t_R(N(d))=\bN(d/R)\quad(d\in K^\times).
\]
In particular $z\in\sB(R)$ implies $t_R(N(z))\in\fT_1$.

\paragraph{Units and balanced radii.}\label{nc:sub:units}
For $\epsilon\in\cO_K^\times$ and radii $R$ let
$\epsilon R=(|\sigma\epsilon|R_\sigma)_\sigma$; then $x(\epsilon R)=x(R)$. Multiplication
by $\epsilon$ maps $\fa$ onto $\fa$, $M(\fa,R)$ onto $M(\fa,\epsilon R)$ and $\cN_\fa$
onto $N(\epsilon)\cN_\fa=\cN_\fa$, it leaves $\fm_\nu$ and all $|t_\rho|$ unchanged
($|t_{\epsilon R}(N(\epsilon)\nu)_\rho|=|t_R(\nu)_\rho|$), and it is a similarity of the
plane $\C\supset K$. By Dirichlet's unit theorem for $K$ the vectors
$(\log|\sigma\epsilon|)_\sigma$ form a lattice of full rank in
$\{v:\sum_\sigma n_\sigma v_\sigma=0\}$. Hence there is $b_0\ge1$, depending on $K$ only, such that every $R$ is
of the form $\epsilon R'$ with $R'$ \emph{balanced}:
\begin{equation}\label{nc:eq:balanced}
   b_0^{-1}\varrho\le R'_\sigma\le b_0\,\varrho\quad\text{for all }\sigma,\qquad
   \varrho=x(R)^{1/2g}.
\end{equation}
The sign of
$\rho(N(\epsilon))$ at a Lorentzian place, and its argument at a complex place, are
arbitrary; statements about types that are not invariant under changes of sign or
argument are therefore made for balanced radii only.

\begin{lemma}\label{nc:lem:U1}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $u\in U^1$: $|\sigma_\rho u|=1$ at Euclidean places and
$|\sigma_\rho u|\,|\sigma'_\rho u|=1$ at the others. The map
$\pos\colon U^1\to\R^k$, $\pos(u)=(\log|\sigma_\rho u|)_{\rho\ \text{not Euclidean}}$, has
kernel $\mu_K$, and $\Lambda=\pos(U^1)$ is a lattice of full rank in $\R^k$.
\item Let $K^1_\R=\{w\in\KR:\bN(w)=1\}\cong(S^1)^e\times(\R^\times)^l\times(\C^\times)^s$.
Then $U^1$ is a discrete subgroup of $K^1_\R$ with compact quotient.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $u\,\tau u=1$ and $\sigma_\rho\tau=\overline{\sigma_\rho}$ at Euclidean places,
$\sigma_\rho\tau=\sigma'_\rho$ at the others. An element of the kernel is an algebraic
integer all of whose conjugates have absolute value $1$, a root of unity (Kronecker).
The norm $N\colon\cO_K^\times\to U$ has image of finite index (it contains $U^2$) and
kernel $U^1$, so by Dirichlet's theorem
$\operatorname{rank}U^1=(e+2l+2s-1)-(e+l+s-1)=k$. The image of $\cO_K^\times$ under
$\epsilon\mapsto(\log|\sigma\epsilon|)_\sigma$ is discrete, hence so is $\Lambda$, which
has rank $k$. (b) Extend $\pos$ to $K^1_\R$ by the same formula; it is a continuous
surjection onto $\R^k$ with compact kernel, and $\Lambda$ is cocompact in $\R^k$.
\end{proof}

\subsection{Local notation}\label{nf:sub:localnotation}

For a finite prime $v$ of $F$ let $F_v$ be the completion, $\cO_v$ its ring of
integers, $\fp_v$ its maximal ideal, $q_v$ the cardinality of the residue field, and
$v(\cdot)$ the normalised valuation. Let $K_v=K\otimes_FF_v$, with the norm
$N\colon K_v\to F_v$; it is $F_v\times F_v$ with $N(x_1,x_2)=x_1x_2$ if $v$ splits in
$K$, and a quadratic field extension of $F_v$ otherwise (unramified if $v$ is inert).
Let $\cO_{K,v}=\cO_K\otimes_{\cO_F}\cO_v$, $\fa_v=\fa\otimes_{\cO_F}\cO_v$, and
$\fn_{0,v}=\fn_0\otimes_{\cO_F}\cO_v$. Then $\fa_v=\alpha_v\cO_{K,v}$ for some
$\alpha_v\in K_v^\times$, and $\fn_{0,v}=N(\alpha_v)\cO_v$. For an integer $M\ge1$ let
$\ha_M=\prod_{v\mid M}\fa_v$ and $\hnM=\prod_{v\mid M}\fn_{0,v}$, the products over the
primes of $F$ dividing $M$, with the product norm $N\colon\ha_M\to\hnM$; $\fa$ and
$\fn_0$ are embedded diagonally, densely, and $\ha_M/M\ha_M=\fa/M\fa$. Haar measures of
compact groups are normalised to total mass $1$ and written $|\cdot|$.

\begin{definition}\label{cm:def:local}
For a finite prime $v$ of $F$ let $\sn_v$ be the Haar measure of $\fn_{0,v}$, restricted
to the closed set $N(\fa_v)$ and normalised to total mass $1$. For $M\ge1$ let
$\sn_M=\prod_{v\mid M}\sn_v$, a probability measure on $\hnM$.
\end{definition}

Section~\ref{nf:sec:local} shows that $\sn_v$ is the image of the Haar measure of
$\fa_v$ under $N$ when $v$ is inert or ramified, and that $N(\fa_v)$ has Haar measure
$1$, $q_v/(q_v+1)$, $\frac12$ in $\fn_{0,v}$ for $v$ split, inert, ramified. The measure
$\sn_M$ is the distribution of the relative norms in residue classes
(Theorem~\ref{nc:thm:EQ}).

\subsection{Cited theorems}\label{nc:sub:cited}

The proofs use the following classical theorems and nothing else beyond textbook
algebraic number theory.

\begin{description}[leftmargin=1.5em,itemsep=3pt]
\item[(H) Hecke.] Let $k_0$ be a number field ($F$ or $K$). A
\emph{Gr\"ossencharacter of $k_0$ modulo an integral ideal $\fm$} is a character
$\omega$ of the group $I^\fm$ of fractional ideals prime to $\fm$ such that
$\omega((\alpha))=\omega_f(\alpha)\,\omega_\infty(\alpha)$ for all integers $\alpha$ prime
to $\fm$, with $\omega_f$ a character of $(\cO/\fm)^\times$ and $\omega_\infty$ a
continuous character of $(k_0\otimes\R)^\times$. No restriction is put on
$\omega_\infty$: it may have factors $|x|^{iy}\sgn(x)^a$ at real places and
$|z|^{iy}(z/|z|)^n$ at complex places. If $\omega$ is not of the form
$\fc\mapsto N\fc^{\,it}$ on $I^\fm$, then $L(s,\omega)=\sum_{\fc}\omega(\fc)N\fc^{-s}$,
the sum over the integral ideals $\fc$ prime to $\fm$, extends to an entire function
without zeros on $\re s=1$; $\zeta_{k_0}$ is meromorphic with a single simple pole at
$1$, residue $\rho_{k_0}$, and no zero on $\re s=1$. Sources: Hecke \cite{hecke};
Neukirch \cite[Ch.~VII, (6.1), (5.11), (8.5)]{neukirch}; Lang \cite[Ch.~XIV, Thms~12
and~14; Ch.~XV, \S4, Thms~2 and~3]{lang-ant}.
\item[(D) Delange.] Let $a_n\ge0$ and suppose that $f(s)=\sum_na_nn^{-s}$ converges
for $\re s>1$ and equals $(s-1)^{-\varpi}g(s)+h(s)$ there, with $\varpi>0$ real and
$g,h$ holomorphic on an open set containing $\{\re s\ge1\}$. Then
$\sum_{n\le y}a_n=(g(1)/\Gamma(\varpi)+o(1))\,y(\log y)^{\varpi-1}$. Source: Delange
\cite[Th\'eor\`eme~III]{delange}; Tenenbaum
\cite[Ch.~II.7, Thm~7.28]{tenenbaum}. For $\varpi=1$ this is the
Wiener--Ikehara theorem.
\item[(N) Hasse's norm theorem and local symbols.] For a place $v$ of $F$ let
$\eta_v\colon F_v^\times\to\{\pm1\}$ be the norm residue symbol of $K/F$:
$\eta_v(a)=1$ if and only if $a$ is a norm from $K\otimes_FF_v$. Then: $\eta_v=1$ if $v$
is a split prime, a Lorentzian place or a complex place; $\eta_v(a)=(-1)^{v(a)}$ if $v$
is an inert prime; if $v\in\Ram$ then $\eta_v$ is not trivial on $\cO_v^\times$ and is
trivial on $1+\fp_v^{f_v}$ for some $f_v\ge1$; $\eta_v=\sgn$ at Euclidean places;
$\prod_v\eta_v(a)=1$ for $a\in F^\times$; and $a\in N(K^\times)$ if and only if
$\eta_v(a)=1$ for all $v$. Sources: Neukirch \cite[Ch.~VI, (4.5)]{neukirch} (Hasse's
theorem); Lang \cite[Ch.~IX, \S3, Lemma~4; Ch.~VII, \S4; Ch.~X, \S3; Ch.~XI, \S4,
Thm~3]{lang-ant}, from which the statements on local symbols and the product formula
follow for quadratic extensions.
\item[(LC) Local class field theory, quadratic case.] For a quadratic field extension
$L/F_v$ of nonarchimedean local fields, $N(L^\times)$ has index $2$ in $F_v^\times$; if
$L/F_v$ is unramified, $N$ maps the units of $L$ onto $\cO_v^\times$; if it is
ramified, $N(\cO_L^\times)$ has index $2$ in $\cO_v^\times$, and the norm of a
uniformiser of $L$ is a uniformiser of $F_v$. Source: Lang \cite[Ch.~IX, \S3, Lemma~4
and Ch.~VII, \S4]{lang-ant}. This holds for wildly ramified extensions too.
\item[(WA) Weak approximation.] $k_0^\times$ is dense in $\prod_{v\in\Sigma}k_{0,v}^\times$
for every finite set $\Sigma$ of places of $k_0$, archimedean places included.
\item[(P) Pontryagin.] A continuous character of a closed subgroup of a locally compact
abelian group extends to a continuous character of the group; a character of a
subgroup of a discrete abelian group extends. \textbf{(SW)} On a compact abelian group the
finite linear combinations of continuous characters are dense in the continuous
functions, for the supremum norm. Source: Hewitt and Ross, \emph{Abstract Harmonic
Analysis~I}, (24.12) and (22.17).
\item[(BM) Brunn--Minkowski.] For nonempty compact $A,B\subset\R^n$:
$|A+B|^{1/n}\ge|A|^{1/n}+|B|^{1/n}$. Used for $n=2$. Source: the survey of
Gardner \cite{gardner}.
\item[(Mk) Minkowski's convex body theorem.] A compact convex set in $\R^n$ that is
symmetric about $0$ and has volume at least $2^n\covol(L)$ contains a nonzero point of
the lattice $L$. \textbf{(Kr) Kronecker.} An algebraic integer all of whose conjugates
have absolute value $1$ is a root of unity.
\item[(CNF) Class number formula.] Let $k_0$ be a number field with $r_1$ real and
$r_2$ complex places, class number $h_{k_0}$, $w_{k_0}$ roots of unity and discriminant
$d_{k_0}$. Its \emph{regulator} $R_{k_0}$ is $|\det(n_v\log|\epsilon_i|_v)_{i,\,v\ne v_0}|$,
where $\epsilon_1,\dots,\epsilon_{r_1+r_2-1}$ is a basis of the units modulo roots of unity,
$v$ runs over the infinite places except one place $v_0$, $|\cdot|_v$ is the ordinary
absolute value and $n_v\in\{1,2\}$. Then
\[
  \rho_{k_0}=\frac{2^{r_1}(2\pi)^{r_2}\,h_{k_0}R_{k_0}}{w_{k_0}\sqrt{|d_{k_0}|}} .
\]
Moreover $\zeta_K(w)=\zeta_F(w)L(w,\chi)$, so $L(1,\chi)=\rho_K/\rho_F$, and
$|d_K|=d_F^2N\fd$ with $\fd$ divisible exactly by the primes of $\Ram$ (Dedekind).
Sources: Neukirch \cite[Ch.~VII, \S5]{neukirch}; Lang \cite[Ch.~VIII, XIII]{lang-ant}.
\item[(Ch) Chevalley's formula for ambiguous classes.] Let $\mathrm{Cl}_K^\tau$ be
the group of ideal classes of $K$ that are fixed by $\tau$. Then
\[
  |\mathrm{Cl}_K^\tau|=\frac{h_F\,2^{\,t}}{2\,[\cO_F^\times:\cO_F^\times\cap N(K^\times)]},
\]
where $t$ is the number of places of $F$, finite or infinite, that ramify in $K$, a real
place of $F$ being ramified when the places of $K$ above it are complex; so $t=r+e$.
Sources: Chevalley \cite{chevalley}; Lang \cite[Ch.~13, \S4,
Lemma~4.1]{lang-cyc} (in the form: for $K/F$ cyclic, $|\mathrm{Cl}_K^G|=h_F\,e(K/F)/([K:F]\,
[\cO_F^\times:N K^\times\cap\cO_F^\times])$, with $e(K/F)$ the product of the
ramification indices over all places of $F$). Only $h_K\ge|\mathrm{Cl}_K^\tau|$ and this
formula are used.
\item[($\Xi$) Monotonicity of the completed zeta function.] For a number field
$k_0$ with $r_1$ real and $r_2$ complex places let
\[
  \xi_{k_0}(\sigma)=\sigma(\sigma-1)\,|d_{k_0}|^{\sigma/2}
  \bigl(\pi^{-\sigma/2}\Gamma(\sigma/2)\bigr)^{r_1}
  \bigl((2\pi)^{-\sigma}\Gamma(\sigma)\bigr)^{r_2}\zeta_{k_0}(\sigma).
\]
Then $\xi_{k_0}$ is positive and nondecreasing on $[1,\infty)$; in particular
$\xi_{k_0}(1)\le\xi_{k_0}(2)$, where $\xi_{k_0}(1)$ is the limit at $1$. Reason: $\xi_{k_0}$
is, up to a constant factor, $\sigma(\sigma-1)$ times the completed Dedekind zeta
function, which is entire of order $1$ after this multiplication and satisfies
$\xi_{k_0}(\sigma)=\xi_{k_0}(1-\sigma)$; its zeros $\varrho$ are those of $\zeta_{k_0}$
with $0<\re\varrho<1$; the Hadamard product and the functional equation give
$\xi_{k_0}'/\xi_{k_0}(\sigma)=\sum_\varrho\re(\sigma-\varrho)^{-1}$ for real $\sigma$,
and every term is positive for $\sigma\ge1$. Source: Stark \cite[Lemma~3]{stark}.
\item[(L1), (L2) Louboutin.] (L1) For every number field $F$ of degree $m>1$:
$\rho_F\le\big(\mathrm e\log d_F/(2(m-1))\big)^{m-1}$ \cite[Theorem~1]{louboutin00},
\cite{louboutin01}. (L2) For a primitive even Dirichlet character $\chi$ of conductor
$f>1$: $|L(1,\chi)|\le\frac12(\log f+c_0)$ with $c_0=2+\gamma-\log(4\pi)=0.0462$
\cite{louboutin93,louboutin04}; Ramar\'e \cite{ramare} has the sharper $\frac12\log f$.
They are used only for the constant $1.066$ in
Theorem~\ref{qr:thm:C}; the weaker gap $c_K>1$ of Remark~\ref{qr:rem:shortgap} does not
use them.
\end{description}
% ---- end s2-setting.tex ----
% ---- s3-local.tex ----
\section{The norm Kneser inequality at the finite places}\label{nf:sec:local}

This section is purely local. Its statements hold for every quadratic extension $K/F$
of number fields, and more generally for products of quadratic \'etale algebras over
nonarchimedean local fields of characteristic $0$; the hypotheses of
Section~\ref{nc:sub:setting} on $K\subset\C$ play no part.

\subsection{Local factors}\label{nf:sub:factors}

Let $F_v$ be a nonarchimedean local field of characteristic $0$, with ring of integers
$\cO_v$, uniformiser $\varpi$, residue field of $q=q_v$ elements, and normalised
absolute value $|\cdot|_v$, so that $|\varpi|_v=q^{-1}$ and the Haar probability
measure $\lambda$ of $\cO_v$ satisfies $\lambda(c\,Z)=|c|_v\,\lambda(Z)$ for
$c\in\cO_v$ and measurable $Z\subseteq\cO_v$. A \emph{local factor} is a triple
$(\Lambda,N,\nu)$ of one of the following three kinds.
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item \emph{Split:} $\Lambda=\cO_v\times\cO_v$ and $N(x,y)=xy$.
\item \emph{Inert:} $\Lambda$ is the ring of integers of the unramified quadratic
extension $L$ of $F_v$ and $N$ is the norm to $\cO_v$.
\item \emph{Ramified:} $\Lambda$ is the ring of integers of a ramified quadratic extension
$L$ of $F_v$ and $N$ is the norm.
\end{itemize}
In each case $\nu$ is the Haar measure $\lambda$ of $\cO_v$ restricted to the closed set
$N(\Lambda)$ and divided by $\lambda(N(\Lambda))$. The inert and ramified factors are
called \emph{nonsplit}; in them $\Lambda^1=\{u\in\Lambda^\times:N(u)=1\}$ is the group of
units of norm $1$. Haar measures of compact groups have mass $1$ and are written
$|\cdot|$.

If $v$ is a finite prime of $F$, then dividing by $\alpha_v$ (Section~\ref{nf:sub:localnotation})
identifies $(\fa_v,N,\sn_v)$ with the local factor $(\cO_{K,v},N,\nu)$ of the kind
given by the splitting of $v$ in $K$, the norm being multiplied by the constant
$N(\alpha_v)$; the identification preserves the Haar probability measures of $\fa_v$ and
$\cO_{K,v}$ and maps $\sn_v$ to $\nu$. All statements below are therefore stated for
local factors and apply to $(\fa_v,N,\sn_v)$ and to the products
$(\ha_M,N,\sn_M)$.

\begin{lemma}\label{cm:lem:local}
Let $(\Lambda,N,\nu)$ be a local factor.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\lambda(N(\Lambda))$ equals $1$, $q/(q+1)$, $\frac12$ in the split, inert and
ramified case.
\item In the nonsplit cases the image of the Haar measure of $\Lambda$ under $N$ is
$\nu$. Consequently $\nu(N(Z))=|N^{-1}(N(Z))|\ge|Z|$ for every compact
$Z\subseteq\Lambda$.
\item In the split case $\nu=\lambda$, and the image of the Haar measure of $\Lambda$ under
$N$ has density $(v(t)+1)(1-1/q)$ with respect to $\lambda$ at
$t\in\cO_v\setminus\{0\}$.
\item $N(\Lambda)\setminus\{0\}$ is open in $\cO_v$, $\nu(\{0\})=0$, and $\nu$ has full
support on $N(\Lambda)$: every nonempty relatively open subset of $N(\Lambda)$ has
positive $\nu$-measure. For every compact open $C\subseteq\Lambda$ the set $N(C)$ is
compact and relatively open in $N(\Lambda)$.
\item In the nonsplit cases, for $\delta\in N(\Lambda)\setminus\{0\}$ the fibre
$N^{-1}(\delta)$ is a single orbit of $\Lambda^1$. In the split case it is the union of
the $e+1$ orbits $\{(x_1,x_2):x_1x_2=\delta,\ (v(x_1),v(x_2))=(e-i,i)\}$, $0\le i\le e$,
$e=v(\delta)$, of the group $\{(u,u^{-1}):u\in\cO_v^\times\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Inert case: $\Lambda\setminus\{0\}$ is the disjoint union of the sets
$\varpi^j\Lambda^\times$, $j\ge0$, and $N(\varpi^ju)=\varpi^{2j}N(u)$. By (LC) the norm
$\Lambda^\times\to\cO_v^\times$ is a surjective continuous homomorphism of compact groups,
so it maps Haar measure to Haar measure. Now $|\varpi^j\Lambda^\times|=q^{-2j}(1-q^{-2})$
and $\lambda(\varpi^{2j}\cO_v^\times)=q^{-2j}(1-q^{-1})$. Summing over $j$ gives
$\lambda(N(\Lambda))=q/(q+1)$, and
$\nu(\varpi^{2j}\cO_v^\times)=q^{-2j}(1-q^{-1})(q+1)/q=|\varpi^j\Lambda^\times|$. This proves
(a) and (b) in the inert case. Ramified case: let $\pi$ be a uniformiser of $\Lambda$.
Then $N(\pi^ju)=N(\pi)^jN(u)$, $N(\pi)$ is a uniformiser of $F_v$, and
$N(\Lambda^\times)$ is a subgroup of index $2$ in $\cO_v^\times$, by (LC). The norm maps
the Haar measure of $\Lambda^\times$ to that of $N(\Lambda^\times)$;
$|\pi^j\Lambda^\times|=q^{-j}(1-q^{-1})$ and
$\lambda(N(\pi)^jN(\Lambda^\times))=\frac12q^{-j}(1-q^{-1})$. Hence
$\lambda(N(\Lambda))=\frac12$ and the image of Haar measure is $\nu$. The consequence in
(b) is immediate, since $N(Z)$ is compact. Split case: $N$ is onto, and the set
$\{(x,y):v(x)=a,\ v(y)=b\}$ has Haar measure $(1-1/q)^2q^{-a-b}$ and is mapped onto
$\varpi^{a+b}\cO_v^\times$ with uniform image; there are $e+1$ pairs $(a,b)$ with
$a+b=e$, and $\lambda(\varpi^e\cO_v^\times)=q^{-e}(1-1/q)$. This proves (a), (c).

(d) $N(\Lambda)\setminus\{0\}$ is $\cO_v\setminus\{0\}$ in the split case and the union
of the open sets $N(\pi)^jN(\Lambda^\times)$ ($\pi$ a uniformiser of $\Lambda$) in the
others, since $N(\Lambda^\times)$ is an open subgroup of $\cO_v^\times$. A nonempty
relatively open subset of $N(\Lambda)$ contains a point of $N(\Lambda)\setminus\{0\}$,
hence a nonempty open subset of $\cO_v$, which has positive measure. Let $C$ be compact
open and $c\in C$. Nonsplit case, $c\ne0$: for $k$ large,
$c(1+\varpi^k\Lambda)\subseteq C$, and $N(c(1+\varpi^k\Lambda))\supseteq
N(c)\,(1+\varpi^k\cO_v)^2$, a neighbourhood of $N(c)$ in $\cO_v$, because the squares of
$1+\varpi^k\cO_v$ form an open subgroup of $\cO_v^\times$. Nonsplit case, $c=0$: $C$
contains $\varpi^k\Lambda$ for some $k$, and every $y\in N(\Lambda)$ with $v(y)\ge2k$ is
$N(\lambda)$ with $\lambda\in\varpi^k\Lambda$, because $v(N(\lambda))$ is twice the
valuation of $\lambda$ in $L$ if $L/F_v$ is unramified and equal to it if $L/F_v$ is
ramified; so $N(C)$ contains a relative neighbourhood of $0$. Split
case, $c=(c_1,c_2)$: if $c_1\ne0$, $N(C)\supseteq c_1(c_2+\varpi^k\cO_v)$, an open set
containing $N(c)$; likewise if $c_2\ne0$; and if $c=0$,
$N(C)\supseteq N(\varpi^k\cO_v\times\varpi^k\cO_v)=\varpi^{2k}\cO_v$. Compactness of
$N(C)$ is clear.

(e) In a field two elements of the same norm have the same valuation, so their quotient
is a unit of norm $1$. The split case is clear.
\end{proof}

For $\Z_2[i]$ one has $N(\Lambda^\times)=1+4\Z_2$, and for $\Z_3[\omega]$,
$N(\Lambda^\times)=1+3\Z_3$. Part~(c) is the reason why the inequalities below have
content: at a split prime the norm map concentrates mass on the norms of high
valuation, and a set can lie in the cone $\{xy\equiv0\}$.

The global form of (a) is the following description of the local norm images of an
ideal.

\begin{lemma}\label{nc:lem:localnorms}
Let $v$ be a finite prime of $F$ and $v(\fn_0)$ the valuation of $\fn_0$ at $v$. The set
$N(\fa_v)\setminus\{0\}$ is $\fn_{0,v}\setminus\{0\}$ if $v$ splits;
$\{\delta\in\fn_{0,v}\setminus0:\ v(\delta)-v(\fn_0)\ \text{even}\}$ if $v$ is inert;
$\{\delta\in\fn_{0,v}\setminus0:\ \eta_v(\delta)=1\}$ if $v$ is ramified. Its Haar
measure in $\fn_{0,v}$ is $1$, $q_v/(q_v+1)$, $\frac12$ respectively. Moreover
$v(\fn_0)$ is even at inert $v$, and every $\delta\in\fn_0$ that is a norm from
$K^\times$ lies in $N(\fa_v)$ for every $v$.
\end{lemma}

\begin{proof}
$\fa_v=\alpha_v\cO_{K,v}$ and $\fn_{0,v}=N(\alpha_v)\cO_v$, so it suffices to treat
$\fa_v=\cO_{K,v}$ and to note $\eta_v(N(\alpha_v))=1$. Split: $N(x_1,x_2)=x_1x_2$.
Inert: by (LC) the norm maps $\cO_{K,v}^\times$ onto $\cO_v^\times$, and a uniformiser of
$F_v$ is one of $K_v$, with norm of valuation $2$. Ramified: an element of $K_v^\times$
is integral if and only if its norm is, so
$N(\cO_{K,v})\setminus0=N(K_v^\times)\cap\cO_v$, which is $\{\eta_v=1\}$ by (N). The
measures are Lemma~\ref{cm:lem:local}(a). $v(\fn_0)$ is even at inert $v$ because
$N_{K/F}\fP=\fp^2$ for the prime $\fP$ above an inert $\fp$. A global norm is a local
norm at every $v$, and in all three cases
$N(\fa_v)\setminus\{0\}=N(K_v^\times)\cap\fn_{0,v}$.
\end{proof}

\subsection{Two sets in one factor}

\begin{lemma}\label{nf:lem:onefactor}
Let $(\Lambda,N,\nu)$ be a local factor and $X,Y\subseteq\Lambda$ nonempty compact open
sets. Then
\[
\nu\bigl(N(X-Y)\bigr)\ \ge\ \sqrt{|X|\,|Y|}\ \ge\ \min(|X|,|Y|).
\]
In the nonsplit cases even $\nu(N(X-Y))\ge\max(|X|,|Y|)$.
\end{lemma}

\begin{proof}
Nonsplit cases: $X-Y$ contains a translate of $X$ and one of $Y$, so by
Lemma~\ref{cm:lem:local}(b), $\nu(N(X-Y))\ge|X-Y|\ge\max(|X|,|Y|)$.

Split case, $\Lambda=\cO_v\times\cO_v$. Let $A,B\subseteq\cO_v$ be the projections of $X$ and $Y$
to the first coordinate, $\alpha=\lambda(A)$, $\beta=\lambda(B)$, and for $x\in A$ let
$X_x=\{y:(x,y)\in X\}$; define $Y_x$ likewise. Then $|X|=\int_A\lambda(X_x)\,dx$, so some
$x\in A$ has $\lambda(X_x)\ge|X|/\alpha$. The set $\{x'\in\cO_v:|x-x'|_v<\beta\}$ is a
closed ball of radius $q^{-j}<\beta$ for some $j$, so it has measure less than $\beta$
and does not contain $B$: there is $x'\in B$ with $|x-x'|_v\ge\beta$. Pick $y'\in Y_{x'}$.
Then
\[
  N(X-Y)\ \supseteq\ \{(x-x')(y-y'):\ y\in X_x\}=(x-x')(X_x-y'),
\]
a set of measure $|x-x'|_v\,\lambda(X_x)\ge\beta|X|/\alpha$. By symmetry also
$\nu(N(X-Y))\ge\alpha|Y|/\beta$. The product of the two lower bounds is $|X|\,|Y|$, so
the larger of them is at least $\sqrt{|X||Y|}$.
\end{proof}

The bound with $\max(|X|,|Y|)$ is false for split factors: take
$X=\{xy\equiv0\bmod\varpi\}$ and $Y$ a small neighbourhood of $0$.

\subsection{The inequality}

Let $(\Lambda_i,N_i,\nu_i)$, $1\le i\le m$, be local factors, over local fields $F_{v_i}$
that need not be distinct or have distinct residue characteristics,
$G=\prod_i\Lambda_i$ with its Haar probability measure, $N=(N_i)_i$ and
$\nu=\prod_i\nu_i$. For nonempty compact open $X,Y\subseteq G$ put
\[
   \mathsf M(X,Y)=\nu\bigl(N(X-Y)\bigr).
\]

\begin{theorem}[Norm Kneser inequality]\label{cm:thm:NK}
For all nonempty compact open sets $X,Y\subseteq G$,
\[
  \mathsf M(X,Y)\ =\ \nu\bigl(N(X-Y)\bigr)\ \ge\ \sqrt{|X|\,|Y|} .
\]
In particular $\nu(N(X-X))\ge|X|$. For a fractional ideal $\fa$ of $K$, an integer
$M\ge1$ and a nonempty compact open $X\subseteq\ha_M$: $\sn_M(N(X-X))\ge|X|$.
\end{theorem}

The form with the geometric mean, and the proof below, are due to the note \cite{astra} of ChatGPT-Astra (Section~\ref{nf:sec:provenance}).

\begin{proof}
By induction on $m$; the case $m=1$ is Lemma~\ref{nf:lem:onefactor}. Let $m\ge2$ and
write $G=G_1\times G_2$, where $G_2=\Lambda_m$ and $G_1$ is the product of the other
factors, with norms $N^{(1)}$, $N^{(2)}$ and measures $\nu^{(1)}$, $\nu^{(2)}$; the
inequality holds on $G_1$ by induction and on $G_2$ by Lemma~\ref{nf:lem:onefactor}.

The sets $X$, $Y$ are finite unions of cosets of an open subgroup of the form
$L_1\times L_2$. For $x\in G_1$ let $X_x=\{y\in G_2:(x,y)\in X\}$ and $a(x)=|X_x|$, and
define $Y_x$ and $b(x)=|Y_x|$ likewise; $a$ and $b$ are constant on the cosets of
$L_1$ and take finitely many values. For $t,s\ge0$ let
\[
  E_t=\{a>t\},\quad F_s=\{b>s\},\quad u(t)=|E_t|,\quad v(s)=|F_s|,\qquad
  A=|X|=\int_0^\infty u,\quad B=|Y|=\int_0^\infty v .
\]
The sets $E_t$, $F_s$ are compact open; $u$ and $v$ are nonincreasing step functions,
positive on $[0,\max a)$ and $[0,\max b)$. The functions $t\mapsto\int_0^tu$ and
$s\mapsto\int_0^sv$ are continuous, piecewise linear and strictly increasing on these
intervals, so for $0<r<1$ there are unique $t(r)\in(0,\max a)$, $s(r)\in(0,\max b)$ with
\[
   \int_0^{t(r)}u=rA,\qquad\int_0^{s(r)}v=rB ;
\]
$t$ and $s$ are continuous, increasing and piecewise linear, with $t'(r)=A/u(t(r))$ and
$s'(r)=B/v(s(r))$ except at finitely many $r$.

For $z$ in the target of $N^{(1)}$ let $h(z)$ be the $\nu^{(2)}$-measure of the section
of $N(X-Y)$ over $z$. If $z=N^{(1)}(x-x')$ with $x\in E_t$, $x'\in F_s$, then the
section contains $N^{(2)}(X_x-Y_{x'})$, whose measure is at least
$\sqrt{a(x)b(x')}>\sqrt{ts}$ by the inequality on $G_2$. Hence, by the inequality on
$G_1$,
\begin{equation}\label{nf:eq:synch}
  \nu^{(1)}\{h>\sqrt{ts}\}\ \ge\ \nu^{(1)}\bigl(N^{(1)}(E_t-F_s)\bigr)\ \ge\
  \sqrt{u(t)\,v(s)}\qquad(0\le t<\max a,\ 0\le s<\max b).
\end{equation}
Let $\phi(r)=\sqrt{t(r)s(r)}$, a continuous increasing function on $(0,1)$ with
$\phi(0+)=0$, which is absolutely continuous on every compact subinterval. By Fubini's
theorem and the layer cake formula, and the substitution $\lambda=\phi(r)$,
\[
  \mathsf M(X,Y)=\int h\,d\nu^{(1)}=\int_0^\infty\nu^{(1)}\{h>\lambda\}\,d\lambda
  \ \ge\ \int_0^1\nu^{(1)}\{h>\phi(r)\}\,\phi'(r)\,dr
  \ \ge\ \int_0^1\sqrt{u(t(r))\,v(s(r))}\;\phi'(r)\,dr .
\]
By the inequality between the arithmetic and the geometric mean,
\[
   \phi'=\frac{t's+ts'}{2\sqrt{ts}}\ \ge\ \sqrt{t's'}
   =\sqrt{\frac{AB}{u(t)\,v(s)}}
\]
almost everywhere, so the integrand is at least $\sqrt{AB}$, and
$\mathsf M(X,Y)\ge\sqrt{AB}$. The last sentence of the theorem is the case of the
factors $(\fa_v,N,\sn_v)$, $v\mid M$.
\end{proof}

The synchronisation of the two thresholds $t(r)$, $s(r)$, so that each has swept the same
proportion of its set, is what allows two different sets. For one set ($Y=X$) one may take
$t=s$, and the proof becomes a plain induction on the number of factors.

\begin{corollary}\label{ds:cor:NK}
Let $\fa$ be a fractional ideal of $K$, $M\ge1$, and $A\subseteq\fa/M\fa$ nonempty. Let
$\tilde A\subseteq\ha_M$ be the preimage of $A$ and $\mu_M(B)=\sn_M(N(\tilde B))$ for
$B\subseteq\fa/M\fa$. Then $\mu_M(A-A)\ge|A|/[\fa:M\fa]$.
\end{corollary}

\begin{proof}
$\tilde A$ is compact open of Haar measure $|A|/[\fa:M\fa]$, and
$\tilde A-\tilde A$ is the preimage of $A-A$.
\end{proof}

In words: among the unions of residue classes modulo $M$, the cosets of ideals lose no
more norms than they lose points. The measure $\sn_M$ is the right one because the
relative norms of the elements of $\fa$ are equidistributed with respect to it
(Theorem~\ref{nc:thm:EQ}). For example, in $\Z[i]$ the sublattice $\Z+2i\Z$ (index $2$)
has $\mu_2(A-A)=\frac34$, so it loses half as many norms as points, while the ideal
$(1+i)$ has $\mu_2=\frac12$.

\subsection{The cases of equality}\label{nf:sub:equality}

Write $G=G_0\times G_{\mathrm s}$, where $G_0$ is the product of the nonsplit factors and
$G_{\mathrm s}$ the product of the split factors (an empty product is a point), and let
$N_0$ be the norm map of $G_0$. An open subgroup $H\subseteq G_0$ is \emph{saturated} if
$H=N_0^{-1}(N_0(H))$. An \emph{open ideal} of $G_{\mathrm s}$ is a product, over the
split factors $\cO_v\times\cO_v$, of ideals $\varpi^a\cO_v\times\varpi^b\cO_v$.

\begin{theorem}[Equality, after ChatGPT-Astra]\label{ds:thm:astraB}
Let $X\subseteq G$ be nonempty and compact open.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\nu(N(X-X))=|X|$ if and only if $X$ is a translate of $H\times I$, where $H$ is a
saturated open subgroup of $G_0$ and $I$ is an open ideal of $G_{\mathrm s}$.
\item An open subgroup of one nonsplit factor $\Lambda$ is saturated if and only if it
is a module over the closed $\Z_p$-subalgebra $R_\Lambda$ of $\Lambda$ generated by
$\Lambda^1$ \textup{(}$p$ the residue characteristic\textup{)}. If the nonsplit
factors lie over pairwise distinct rational primes, the saturated open subgroups of
$G_0$ are the products $\prod_iH_i$ of saturated open subgroups of the factors.
\item Let $F_v=\Q_p$. Then $R_\Lambda=\Lambda$ for every inert factor, for every ramified
factor with $p$ odd, and for $\Lambda=\Z_2[\sqrt d]$ with $d\equiv3\bmod4$. In the
remaining case $\Lambda=\Z_2[\sqrt d]$ with $d$ even, $R_\Lambda=\Z_2+2\Lambda$ has index
$2$, and the saturated open subgroups of $\Lambda$ are the sets $xR_\Lambda$ and
$x\Lambda$ with $x\ne0$; the sets $xR_\Lambda$ are not ideals.
\end{enumerate}
\end{theorem}

So for the ring of integers of an imaginary quadratic field and residue classes modulo
$m$ (Corollary~\ref{ds:cor:NK} with $F=\Q$), equality holds for every coset of an ideal,
and for $\Z[i]$ and $\Z[\omega]$ only for these; in $\Z[\sqrt{-2}]$ it also holds for
the order $\Z[2\sqrt{-2}]=\Z+2\sqrt{-2}\,\Z$, which is not an ideal ($A=\{0,1\}$ modulo
$2$). In a split factor equality forces an ideal; in a nonsplit factor it forces the
weaker property of saturation, and the difference appears only at dyadic ramified
primes (over $\Q_2$). The equality statement concerns one set. For two sets, equality
in Theorem~\ref{cm:thm:NK} occurs for other pairs: in $\Z_2\times\Z_2$ with
$N(x,y)=xy$ the sets $X=\{x\equiv y\bmod2\}$ and $Y=\{x\not\equiv y\bmod2\}$ have
measure $\frac12$ and $N(X-Y)=2\Z_2$ \cite{astra}.

The theorem, its proof below and the examples are due to \cite{astra}, which treats
$F_v=\Q_p$; we follow it, supplying details, and we extend part~(a) to arbitrary local
fields. In a split factor over a field $F_v\ne\Q_p$ one more step is needed, because an
open additive subgroup of $\cO_v$ need not be an ideal (Step~2 below).

\begin{proof}
\emph{Step 0: the converse.} If $X=c+H\times I$, then $X-X=H\times I$ and
$N(X-X)=N_0(H)\times N_{\mathrm s}(I)$. By Lemma~\ref{cm:lem:local}(b) and saturation,
$\nu(N_0(H))=|N_0^{-1}(N_0(H))|=|H|$. For a split factor and
$I_v=\varpi^a\cO_v\times\varpi^b\cO_v$, $N(I_v)=\varpi^{a+b}\cO_v$ has measure
$q^{-a-b}=|I_v|$. So $\nu(N(X-X))=|X|$.

\emph{Step 1: the nonsplit block alone} ($G=G_0$). By Lemma~\ref{cm:lem:local}(b),
$\nu(N(X-X))=|N^{-1}(N(X-X))|\ge|X-X|\ge|X|$. If equality holds, then for every
$x_0\in X$ the compact open set $X-x_0\subseteq X-X$ has the same measure as $X-X$, so
$X-x_0=X-X$ (a nonempty open set has positive measure). Hence $H:=X-X$ satisfies
$H-H=(X-x_0)-(X-x_0)=H$ and contains $0$: it is an open subgroup, and $X=x_0+H$.
Moreover $|N^{-1}(N(H))|=|H|$. The set $N^{-1}(N(H))$ contains $H$, and it is open: by
Lemma~\ref{cm:lem:local}(e) it is the union of the sets $uH$ over the tuples $u$ of
units of norm $1$ of the factors (each factor is a domain, and the fibre over a tuple
with a zero coordinate is handled coordinatewise). So $N^{-1}(N(H))=H$: $H$ is
saturated. No hypothesis on the primes is used.

\emph{Step 2: one split factor} ($G=\cO_v\times\cO_v$). Suppose $\nu(N(X-X))=|X|$. Let
$A$ be the projection of $X$ to the first coordinate and $d=\max\{|x-x'|_v:x,x'\in A\}$;
$A$ is open, so $d>0$, and $A$ lies in a closed ball $D$ of radius $d$, which has measure
$d$. Every $x\in A$ has a point $x'\in A$ with $|x-x'|_v=d$: if $|a-b|_v=d$ with
$a,b\in A$, then $\max(|x-a|_v,|x-b|_v)\ge d$. For such $x'$ and $y'\in X_{x'}$,
$N(X-X)\supseteq(x-x')(X_x-y')$, of measure $d\,\lambda(X_x)$. So
$d\,\lambda(X_x)\le|X|$ for every $x\in A$, and
\[
   |X|=\int_A\lambda(X_x)\,dx\ \le\ \lambda(A)\,\frac{|X|}d\ \le\ |X| .
\]
Hence $\lambda(A)=d$, so $A=D$ ($A$ is open in $D$, $D\setminus A$ is open, and a nonempty
open set has positive measure), and $\lambda(X_x)=|X|/d=:b$ for almost every, hence (by
local constancy) every, $x\in A$.

Let $x,x'\in A$ with $|x-x'|_v=d$. The set $(x-x')(X_x-X_{x'})$ is compact, open,
contained in $N(X-X)$, and has measure $d\,\lambda(X_x-X_{x'})\ge db=|X|=\nu(N(X-X))$. By
Lemma~\ref{cm:lem:local}(d) the set $N(X-X)$ is compact and open in $\cO_v$, so
$(x-x')(X_x-X_{x'})=N(X-X)$ and $\lambda(X_x-X_{x'})=b$. Since $0\in N(X-X)$, also
$0\in X_x-X_{x'}$. Two compact open sets $P,Q\subseteq\cO_v$ of measure $b$ with
$\lambda(P-Q)=b$ are cosets of one open subgroup: $P-q\subseteq P-Q$ has the same measure
for every $q\in Q$, so $P-q=P-Q$ for all $q$, and $P$ is invariant under translation by
$Q-Q$; the stabiliser $J=\{c:P+c=P\}$ is an open subgroup containing $Q-Q$, $P$ is a
union of cosets of $J$, so $\lambda(J)\le b$; and $Q\subseteq q+J$ with $\lambda(Q)=b$,
so $Q=q+J$, $\lambda(J)=b$, and $P$ is a single coset of $J$. As $P\cap Q\ne\emptyset$
here, $X_x=X_{x'}$. If $x,x''\in A$ with $|x-x''|_v<d$, choose $x'\in D=A$ with
$|x-x'|_v=d$; then $|x''-x'|_v=d$, and $X_x=X_{x'}=X_{x''}$. So all sections equal one
coset $y_0+J$, and $X=D\times(y_0+J)$, with $D-D=\varpi^m\cO_v$, $d=q^{-m}$.

Finally $N(X-X)=\{cj:\ c\in\varpi^m\cO_v,\ j\in J\}$ contains $\varpi^mJ$, which has
measure $d\,\lambda(J)=|X|$. The difference is open (it is a union of the open sets
$cJ$, $c\ne0$, minus $\varpi^mJ$, the point $0$ lying in $\varpi^mJ$) and null, hence
empty. So $\varpi^m uJ\subseteq\varpi^mJ$ for every unit $u$: $J$ is stable under
multiplication by $\cO_v^\times$. Every element of $\cO_v$ is a sum of at most two
units ($x=(x-1)+1$, and $x-1$ is a unit when $x$ is not), so $J$ is an $\cO_v$-module,
that is, an ideal $\varpi^{m'}\cO_v$, and $X$ is a translate of
$\varpi^m\cO_v\times\varpi^{m'}\cO_v$.

\emph{Step 3: cross inequality for ideal cosets of the split block.} Let $U,V$ be cosets
of open ideals of $G_{\mathrm s}$. We claim $\mathsf M(U,V)\ge\sqrt{|U||V|}$, with
equality only if $U=V$. Both sides are products over the split factors, so it suffices
to treat one factor, $U=u+\varpi^a\cO_v\times\varpi^b\cO_v$,
$V=u'+\varpi^{a'}\cO_v\times\varpi^{b'}\cO_v$. Put $\alpha=\min(a,a')$,
$\beta=\min(b,b')$; then $U-V=(c_1+\varpi^\alpha\cO_v)\times(c_2+\varpi^\beta\cO_v)$ with
$c=u-u'$. If $c_1\in\varpi^\alpha\cO_v$, the first coset contains an element of absolute
value $q^{-\alpha}$; otherwise all its elements have absolute value $|c_1|_v>q^{-\alpha}$.
Fixing such a first coordinate gives $\mathsf M(U,V)\ge q^{-\alpha}q^{-\beta}$, with strict
inequality if $c_1\notin\varpi^\alpha\cO_v$, and symmetrically for the second coordinate.
Since $q^{-\alpha-\beta}\ge\sqrt{q^{-a-b}q^{-a'-b'}}=\sqrt{|U||V|}$ with equality only if
$a=a'$ and $b=b'$, equality forces $a=a'$, $b=b'$ and $c\in\varpi^a\cO_v\times\varpi^b\cO_v$,
that is, $U=V$.

\emph{Step 4: adding an outer block.} Let $G=G_1\times G_2$, where the equality sets of
$G_1$ are known to be cosets of open subgroups, and $G_2$ is a product of split factors
whose equality sets are cosets of open ideals, so that Step~3 applies in $G_2$; the
inequality of Theorem~\ref{cm:thm:NK} holds in both. We show that if
$\nu(N(X-X))=|X|$, then $X=E\times P$ with $E$ an equality set of $G_1$ and $P$ a coset
of an open ideal of $G_2$. With $a(x)=|X_x|$, $E_t=\{a>t\}$ and $h$ as in the proof of
Theorem~\ref{cm:thm:NK} (now with $Y=X$), for $z=N^{(1)}(x-x')$, $x,x'\in E_t$, the
section of $N(X-X)$ over $z$ contains $N^{(2)}(X_x-X_{x'})$, of measure
$>t$; so $\nu^{(1)}\{h>t\}\ge\nu^{(1)}(N^{(1)}(E_t-E_t))\ge|E_t|$, and
\[
   |X|=\nu(N(X-X))=\int_0^\infty\nu^{(1)}\{h>t\}\,dt\ \ge\ \int_0^\infty|E_t|\,dt=|X| .
\]
So $\nu^{(1)}(N^{(1)}(E_t-E_t))=|E_t|$ for almost every $t$, and since $E_t$ is constant
on the intervals between consecutive values of $a$, for every $t\in[0,\max a)$. In
particular $E=E_0=\{a>0\}$ is an equality set of $G_1$, a coset of an open subgroup.
Let $b=\min_Ea$ and $B=\max a$, and suppose $b<B$. Pick $y\in\{a=B\}$. Since $E$ is a
coset and $y\in E$, every $z\in N^{(1)}(E-E)$ is $N^{(1)}(x-y)$ for some $x\in E$, so
$h(z)\ge\sqrt{a(x)B}\ge\sqrt{bB}$. For $b<t<\sqrt{bB}$ this gives
$\nu^{(1)}\{h>t\}\ge\nu^{(1)}(N^{(1)}(E-E))=|E|>|E_t|$, because $E\setminus E_t=\{a=b\}$
is a nonempty open set; this contradicts the equality for almost every $t$. So $a=b$
on $E$, and $h\ge b$ on $N^{(1)}(E-E)$, whence
$|X|=\int h\,d\nu^{(1)}\ge b\,|E|=|X|$: $h=b$ almost everywhere on $N^{(1)}(E-E)$.

The function $h$ is constant on the cells of a finite partition of the target into
relatively open sets: if $X=\bigcup_iC_i\times P_i$ with cosets $C_i$ of an open
subgroup of $G_1$, then $N(X-X)=\bigcup_{i,j}N^{(1)}(C_i-C_j)\times N^{(2)}(P_i-P_j)$, and
$h(z)$ depends only on the set of pairs $(i,j)$ with $z\in N^{(1)}(C_i-C_j)$; these sets
are relatively open and closed in the support of $\nu^{(1)}$ by
Lemma~\ref{cm:lem:local}(d), and nonempty relatively open sets have positive measure.
Hence $h=b$ everywhere on $N^{(1)}(E-E)$. For $x,x'\in E$ this gives
$\nu^{(2)}(N^{(2)}(X_x-X_{x'}))\le b=\sqrt{|X_x||X_{x'}|}$, so equality holds in
Theorem~\ref{cm:thm:NK} for the pair $(X_x,X_{x'})$. Taking $x=x'$, each $X_x$ is an
equality set of $G_2$, a coset of an open ideal; by Step~3 all $X_x$, $x\in E$,
coincide. So $X=E\times P$.

\emph{Assembly.} Build $G_{\mathrm s}$ one split factor at a time, each new factor being
the outer block $G_1$ of Step~4 (classified by Step~2) and the product of the previous
ones the inner block $G_2$; this classifies the equality sets of $G_{\mathrm s}$ as the
cosets of open ideals. Then take $G_1=G_0$ (classified by Step~1) and
$G_2=G_{\mathrm s}$. This proves (a).

(b) If $H$ is saturated and $u\in\Lambda^1$, then $N(uh)=N(h)$, so $uH\subseteq H$; and
$H$ is closed, hence a $\Z_p$-module; so $H$ is an $R_\Lambda$-module. Conversely, if
$H$ is an $R_\Lambda$-module and $N(\lambda)=N(h)$ with $h\in H$, then $\lambda=uh$ with
$u\in\Lambda^1$ (Lemma~\ref{cm:lem:local}(e); trivially if $h=0$), so $\lambda\in H$. If
the nonsplit factors lie over distinct rational primes $p_i$, an open subgroup $H$
contains $\prod_ip_i^n\Lambda_i$ for some $n$, and $G_0/\prod_ip_i^n\Lambda_i$ is a finite
abelian group whose primary components are the $\Lambda_i/p_i^n\Lambda_i$; every subgroup
of it is the product of its primary components. So $H=\prod_iH_i$, and
$N_0^{-1}(N_0(H))=\prod_iN_i^{-1}(N_i(H_i))$.

(c) Inert, $F_v=\Q_p$: the elements of norm $1$ of $\mathbb F_{p^2}^\times$ form a cyclic
group of order $p+1$, and a generator $\bar\zeta$ does not lie in $\mathbb F_p$ (for
$p=2$ it has order $3$). Its Teichm\"uller lift $\zeta$ is a root of unity of order
$p+1$ prime to $p$; the Frobenius acts as $\zeta\mapsto\zeta^p$, so
$N(\zeta)=\zeta^{p+1}=1$, and $\Z_p[\zeta]=\Lambda$ by Nakayama's lemma. Ramified, $p$
odd: $\Lambda=\Z_p[\sqrt d]$ with $v_p(d)=1$, and $1+d$ is a square $a^2$ in $\Z_p$, so
$a+\sqrt d$ has norm $1$ and generates $\Lambda$. Dyadic, $d\equiv3\bmod 8$: take $a=2$,
$b^2=3/d\equiv1\bmod8$; $d\equiv7\bmod8$: take $a=0$, $b^2=-1/d\equiv1\bmod8$; in both
cases $b\in\Z_2^\times$, $a+b\sqrt d$ has norm $a^2-db^2=1$ and generates $\Lambda$. Dyadic,
$d=2d'$ with $d'$ odd: if $a^2-db^2=1$ with $b$ odd then $a^2=1+2d'b^2\equiv3\bmod4$,
impossible; so $\Lambda^1\subseteq\Z_2+2\sqrt d\,\Z_2=\Z_2+2\Lambda$, and $b=2$,
$a^2=1+4d\equiv1\bmod8$ is solvable, so $R_\Lambda=\Z_2+2\Lambda$. If $H$ is a saturated
open subgroup and $x\in H$ has minimal valuation, then $x^{-1}H$ is an
$R_\Lambda$-module with $1\in x^{-1}H\subseteq\Lambda$, so $R_\Lambda\subseteq
x^{-1}H\subseteq\Lambda$, and $H\in\{xR_\Lambda,x\Lambda\}$. The set $xR_\Lambda$ is an
$R_\Lambda$-module, hence saturated, and it is not $\Lambda$-stable.
\end{proof}

\begin{remark}[Repeated primes]\label{ds:rem:repeated}
The hypothesis in the second sentence of (b) cannot be dropped. Let
$G=\Z_2[i]\times\Z_2[i]$ and $H=\{(x,y):x\equiv y\bmod(1+i)\}$, a subgroup of index $2$.
The norm of an element of $\Z_2[i]$ is odd exactly when the element is a unit, so $H$ is
the set of pairs whose two norms have the same parity; hence $H=N^{-1}(N(H))$ and
$\nu(N(H))=|H|=\frac12$. Each factor has $R_\Lambda=\Lambda$, but $H$ is not a product:
$(1,1)\in H$ and $(1,0)\notin H$. Such products arise from $\ha_M$ when two primes of
$F$ above the same rational prime are inert or ramified in $K$; in particular they do
not arise for $F=\Q$. The same example (from \cite{astra}) shows that for two different
residue classes of a nonsplit block there is no strict cross inequality: in $\Z_2[i]$
the two classes modulo $1+i$ have cross norm image of measure $\frac12$, and each has
measure $\frac12$. This is why the nonsplit block is added last in the assembly.
\end{remark}

\begin{remark}[Fields other than $\Q_p$]
For a nonsplit factor over a local field $F_v\ne\Q_p$ the ring $R_\Lambda$ is generated
over $\Z_p$, not over $\cO_v$, and it can be smaller than $\Lambda$ also when $v$ is not
dyadic; saturated open subgroups need not then be ideals or $\cO_v$-modules. If one
restricts to $\cO_v$-submodules, the saturated ones are the modules over the
$\cO_v$-algebra generated by $\Lambda^1$, which is $\Lambda$ when $v$ is inert (the
Teichm\"uller lift of an element of order $q_v+1$ generates the residue extension) or
ramified with $q_v$ odd (as above, with $d$ a uniformiser times a unit). We do not
pursue the classification further.
\end{remark}
% ---- end s3-local.tex ----
% ---- s4-infinite.tex ----
\section{The norm Kneser inequality at the infinite places}\label{nf:sec:infinite}

At an infinite place $\rho$ of $F$ the norm $\bN_\rho\colon K_\rho\to F_\rho$ is
$w\mapsto|w|^2$ on $\C$ (Euclidean), $(x,y)\mapsto xy$ on $\R^2$ (Lorentzian) or
$(z_1,z_2)\mapsto z_1z_2$ on $\C^2$ (complex). The analogue of
Lemma~\ref{nf:lem:onefactor} is a two-set inequality for the image of a difference set
under these maps, with Lebesgue measure on both sides. Unlike the finite places, the
three kinds of infinite places have three different sharp constants, and the extremal
sets are a disc, a diamond and the set $\{|z_1|+|z_2|\le1\}$; the box
$\{|x|,|y|\le1\}$ and the bidisc are not extremal. This is the reason why the constant
$\kappa_K$ of a field that is not CM is attained by diamond-shaped windows and not by
boxes (Section~\ref{nf:sec:differences}).

\subsection{Two sets at one infinite place: the sharp constants}\label{nc:sub:twoset}

\begin{lemma}[Euclidean place]\label{ds:lem:Linf}
For nonempty compact sets $W,W'\subset\C$,
\[
\Leb\bigl\{|w-w'|^2:\ w\in W,\ w'\in W'\bigr\}\ \ge\ \frac1\pi\,\bigl(\sqrt{|W|}+\sqrt{|W'|}\bigr)^2
\ \ge\ \frac4\pi\,\sqrt{|W|\,|W'|} .
\]
\end{lemma}

\begin{proof}
The map $w\mapsto|w|^2$ sends the area measure of $\C$ to $\pi$ times Lebesgue measure on
$[0,\infty)$. Hence for a compact set $Z\subset\C$ the compact set
$E=\{|w|^2:w\in Z\}$ satisfies $\pi\,\Leb(E)=|\{w:|w|^2\in E\}|\ge|Z|$. Apply this to
$Z=W-W'$ and use (BM): $|W-W'|^{1/2}\ge|W|^{1/2}+|W'|^{1/2}$.
\end{proof}

For one set this is the inequality $\vol(\Sq(\cW-\cW))\ge(4/\pi)\vol(\cW)$ for
$\cW\subset\C$, with equality for discs centred at $0$; in several Euclidean places it is
Proposition~\ref{qr:prop:BM}.

\begin{theorem}[Two sets]\label{nc:lem:twoset}
Let $W,W'$ be nonempty compact sets, and let $|\cdot|$ denote Lebesgue measure.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Euclidean.)} If $W,W'\subset\C$, then
$\Leb\{|w-w'|^2:\ w\in W,\ w'\in W'\}\ge\frac4\pi\min(|W|,|W'|)$.
\item \textup{(Lorentzian.)} If $W,W'\subset\R^2$, then
\[
  \Leb\{(x-x')(y-y'):\ (x,y)\in W,\ (x',y')\in W'\}\ \ge\ \min(|W|,|W'|).
\]
\item \textup{(Complex.)} If $W,W'\subset\C^2$, then the planar measure of
$\{(z_1-z'_1)(z_2-z'_2):\ z\in W,\ z'\in W'\}\subset\C$ is at least
$\frac6\pi\min(|W|,|W'|)$, where $|W|$, $|W'|$ are four-dimensional volumes.
\end{enumerate}
The constants $\frac4\pi$, $1$ and $\frac6\pi$ are best possible: there is equality for
$W=W'$ equal to the unit disc in \textup{(a)}, to the diamond $\{|x|+|y|\le1\}$ in
\textup{(b)}, and to the set $\{|z_1|+|z_2|\le1\}$ in \textup{(c)}.
\end{theorem}

Part (a) is Lemma~\ref{ds:lem:Linf}. Parts (b) and (c) are proved below. In both proofs the image set is unchanged when $W$ and $W'$ are exchanged,
because $(x-x')(y-y')=(x'-x)(y'-y)$; it is compact, being a continuous image of
$W\times W'$; and there is nothing to prove unless $|W|>0$ and $|W'|>0$, which we
assume. We use three elementary lemmas.

\begin{lemma}[Sections]\label{nc:lem:sections}
Let $W\subset\R^m\times\R^n$ be compact with $|W|>0$, $W_x=\{y:(x,y)\in W\}$ and
$a(x)=|W_x|$ \textup{(}Lebesgue measure in $\R^n$\textup{)}. Then $a$ is upper
semicontinuous and vanishes outside a compact set; it attains its maximum $h_a>0$; for
$0<t\le h_a$ the set $A_t=\{x:a(x)\ge t\}$ is nonempty and compact, and $W_x\ne\emptyset$
for $x\in A_t$; the function $\alpha(t)=|A_t|$ is nonincreasing on $(0,h_a]$; and
$|W|=\int_0^{h_a}\alpha(t)\,dt$.
\end{lemma}

\begin{proof}
Let $x_j\to x$ and let $O\supseteq W_x$ be open. By compactness of $W$, $W_{x_j}\subseteq O$
for large $j$; so $\limsup a(x_j)\le|O|$, and the infimum over $O$ is $a(x)$. Hence $a$ is
upper semicontinuous; it vanishes outside the projection of $W$, so it attains its
maximum, and the sets $A_t$, $t>0$, are closed and bounded. By Fubini's theorem
$|W|=\int a(x)\,dx=\int_0^\infty|\{a\ge t\}|\,dt$, and $\{a\ge t\}$ is empty for $t>h_a$;
as $|W|>0$, $h_a>0$.
\end{proof}

\begin{lemma}\label{nc:lem:line}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $A,B\subset\R$ are nonempty and compact, then $|A+B|\ge|A|+|B|$.
\item Let $E,E'\subset\R$ be nonempty measurable sets and $D\ge0$ such that
$|\vartheta-\vartheta'|\le D$ for all $\vartheta\in E$, $\vartheta'\in E'$. Then
$|E|+|E'|\le2D$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $A+B$ contains $A+\min B$ and $\max A+B$, which meet in the single point
$\max A+\min B$. (ii) $E'$ is bounded; let $m=\inf E'$ and $m'=\sup E'$. Then
$E\subseteq[m'-D,\,m+D]$, an interval of length $2D-(m'-m)$, and $E'\subseteq[m,m']$.
\end{proof}

\begin{lemma}\label{nc:lem:hyp}
For $x>0$: $x<\sinh x$ and
$3(x\cosh x-\sinh x)<\sinh^3x\le\sinh^3x\,\cosh2x$.
\end{lemma}

\begin{proof}
The first inequality is clear from the power series. For the second,
\[
  3(x\cosh x-\sinh x)=\sum_{n\ge1}3\Bigl(\frac1{(2n)!}-\frac1{(2n+1)!}\Bigr)x^{2n+1}
  =\sum_{n\ge1}\frac{6n}{(2n+1)!}\,x^{2n+1},
\]
and, since $\sinh^3x=\frac14(\sinh3x-3\sinh x)$,
\[
  \sinh^3x=\sum_{n\ge1}\frac{3^{2n+1}-3}{4}\cdot\frac{x^{2n+1}}{(2n+1)!}
\]
(the term $n=0$ vanishes). Now $24n+3\le3^{2n+1}$ for $n\ge1$: there is equality for
$n=1$, and if it holds for $n$ then $3^{2n+3}\ge9(24n+3)>24(n+1)+3$. So the coefficients
of the first series are at most those of the second, with strict inequality for
$n\ge2$. Finally $\cosh2x\ge1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nc:lem:twoset}\textup{(b)}]
Let $M$ be the measure of the image set $I=\{(x-x')(y-y')\}$. Apply
Lemma~\ref{nc:lem:sections} to $W$ and to $W'$ with $m=n=1$ (sections over the first
coordinate): we get $a$, $h_a$, $A_t$, $\alpha$ for $W$ and $b$, $h_b$, $B_u$, $\beta$ for
$W'$. Exchanging $W$ and $W'$ if necessary we assume $h_a\le h_b$, and put
$\lambda=h_a/h_b\in(0,1]$.

\emph{Step 1.} Let $x,x'$ be such that $W_x$ and $W'_{x'}$ are not empty. Then $I$
contains $(x-x')\,(W_x-W'_{x'})$, and $|W_x-W'_{x'}|\ge a(x)+b(x')$ by
Lemma~\ref{nc:lem:line}(i). So
\[
   |x-x'|\,\bigl(a(x)+b(x')\bigr)\le M .
\]

\emph{Step 2.} Let $0<t\le h_a$ and $0<u\le h_b$. For $x\in A_t$ and $x'\in B_u$, Step~1
gives $|x-x'|\le M/(t+u)$. By Lemma~\ref{nc:lem:line}(ii), applied to the nonempty sets
$A_t$ and $B_u$,
\begin{equation}\label{nc:eq:Lor1}
   \alpha(t)+\beta(u)\ \le\ \frac{2M}{t+u}\qquad(0<t\le h_a,\ 0<u\le h_b).
\end{equation}

\emph{Step 3.} For $t\in(0,h_a)$ let $u(t)=h_b(1-t/h_a)\in(0,h_b)$. Then
$t+u(t)=h_b-t(1-\lambda)/\lambda$, and by Lemma~\ref{nc:lem:sections} and the substitution
$u=u(t)$, $du=-dt/\lambda$,
\[
  \int_0^{h_a}\alpha(t)\,dt=|W|,\qquad
  \int_0^{h_a}\beta(u(t))\,dt=\lambda\int_0^{h_b}\beta(u)\,du=\lambda|W'| .
\]
Integrating \eqref{nc:eq:Lor1} along $u=u(t)$,
\[
  |W|+\lambda|W'|\ \le\ 2M\int_0^{h_a}\frac{dt}{h_b-t(1-\lambda)/\lambda}
  =\begin{cases}2M\,\dfrac{\lambda\log(1/\lambda)}{1-\lambda}&(\lambda<1),\\[2mm]
  2M&(\lambda=1);\end{cases}
\]
for $\lambda<1$ the integral is
$\frac\lambda{1-\lambda}\log\frac{h_b}{h_b-h_a(1-\lambda)/\lambda}$ and
$h_b-h_a(1-\lambda)/\lambda=\lambda h_b$. The left side is at least
$(1+\lambda)\min(|W|,|W'|)$. For $\lambda=1$ this gives $\min(|W|,|W'|)\le M$. For
$\lambda<1$ put $x=\log(1/\lambda)>0$; then
\[
  \min(|W|,|W'|)\ \le\ M\,\frac{2\lambda\log(1/\lambda)}{1-\lambda^2}
  =M\,\frac{2x}{e^{x}-e^{-x}}=M\,\frac{x}{\sinh x}\ <\ M
\]
by Lemma~\ref{nc:lem:hyp}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nc:lem:twoset}\textup{(c)}]
Let $M$ be the planar measure of the image set $I=\{(z_1-z_1')(z_2-z_2')\}$ and
\[
   c=\sqrt{\pi M}.
\]
Apply Lemma~\ref{nc:lem:sections} with $m=n=2$ (sections over the first coordinate
$z_1\in\C$; $a(z)$ is the planar measure of $W_z=\{z_2:(z,z_2)\in W\}$): we get $a$,
$h_a$, $A_t$, $\alpha$ for $W$ and $b$, $h_b$, $B_u$, $\beta$ for $W'$. Here $A_t$,
$B_u$ are subsets of $\C$ and $\alpha$, $\beta$ are planar measures.

\emph{Step 1 \textup{(}Brunn--Minkowski in the fibre\textup{)}.} Let $z,z'\in\C$ be such
that $W_z$ and $W'_{z'}$ are not empty. Then $I$ contains $(z-z')\,(W_z-W'_{z'})$, of
planar measure $|z-z'|^2\,|W_z-W'_{z'}|$, and by (BM) in $\R^2$,
$|W_z-W'_{z'}|\ge\bigl(\sqrt{a(z)}+\sqrt{b(z')}\bigr)^2$. So
\[
   |z-z'|\,\bigl(\sqrt{a(z)}+\sqrt{b(z')}\bigr)\le\sqrt M .
\]

\emph{Step 2 \textup{(}Brunn--Minkowski in the base\textup{)}.} Let $0<t\le h_a$ and
$0<u\le h_b$. By Step~1 the compact set $A_t-B_u$ lies in the closed disc of radius
$\sqrt M/(\sqrt t+\sqrt u)$ about $0$, and by (BM)
$|A_t-B_u|^{1/2}\ge\alpha(t)^{1/2}+\beta(u)^{1/2}$. Hence
\begin{equation}\label{nc:eq:cx1}
  \bigl(\sqrt{\alpha(t)}+\sqrt{\beta(u)}\bigr)\bigl(\sqrt t+\sqrt u\bigr)\ \le\ c
  \qquad(0<t\le h_a,\ 0<u\le h_b).
\end{equation}

\emph{Step 3 \textup{(}a planar picture\textup{)}.} Let
\[
  G_a=\bigl\{(x,y)\in\R^2:\ 0<y\le\sqrt{h_a},\ 0\le x\le\sqrt{\alpha(y^2)}\bigr\},
\]
and define $G_b$ in the same way from $\beta$ and $h_b$. These are Borel sets, because
$\alpha$ and $\beta$ are monotone. Since $\alpha(y^2)=\int_0^{\sqrt{\alpha(y^2)}}2x\,dx$,
the substitution $t=y^2$ in Lemma~\ref{nc:lem:sections} gives
\begin{equation}\label{nc:eq:cx2}
  |W|=\int_0^{h_a}\alpha(t)\,dt=\int_{G_a}4xy\,dx\,dy,\qquad
  |W'|=\int_{G_b}4xy\,dx\,dy .
\end{equation}
By \eqref{nc:eq:cx1} with $t=y^2$, $u=y'^2$,
\begin{equation}\label{nc:eq:cx3}
  (x+x')(y+y')\le c\qquad\text{for all }(x,y)\in G_a,\ (x',y')\in G_b .
\end{equation}
The sets $G_a$ and $G_b$ are star-shaped about the origin: if $(x,y)\in G_a$ and
$0<\theta\le1$, then $(\theta x,\theta y)\in G_a$, because $\alpha$ is nonincreasing and
so $\theta x\le x\le\sqrt{\alpha(y^2)}\le\sqrt{\alpha(\theta^2y^2)}$. (For $W=\{|z_1|+|z_2|\le1\}$ the set $G_a$ is, up to a null set, the triangle $x,y\ge0$, $x+y\le\sqrt\pi$.)

\emph{Step 4 \textup{(}hyperbolic coordinates\textup{)}.} The map
$(q,\vartheta)\mapsto(x,y)=(qe^{-\vartheta/2},\,qe^{\vartheta/2})$ is a diffeomorphism of
$(0,\infty)\times\R$ onto the open quadrant $\{x>0,\ y>0\}$, with
$dx\,dy=q\,dq\,d\vartheta$ and $xy=q^2$. For $q>0$ let
\[
  E_q=\{\vartheta\in\R:\ (qe^{-\vartheta/2},qe^{\vartheta/2})\in G_a\},\qquad
  \eps_a(q)=|E_q|,
\]
and define $E'_q$ and $\eps_b(q)$ in the same way from $G_b$. The part of $G_a$ on the
line $x=0$ is a null set, so by \eqref{nc:eq:cx2}
\begin{equation}\label{nc:eq:cx4}
  |W|=\int_0^\infty4q^3\,\eps_a(q)\,dq,\qquad|W'|=\int_0^\infty4q^3\,\eps_b(q)\,dq .
\end{equation}
Let $\vartheta\in E_q$ and $\vartheta'\in E'_{q'}$, with corresponding points
$(x,y)\in G_a$ and $(x',y')\in G_b$. Then
\[
  (x+x')(y+y')=q^2+q'^2+qq'\bigl(e^{(\vartheta'-\vartheta)/2}+e^{(\vartheta-\vartheta')/2}\bigr)
  =q^2+q'^2+2qq'\cosh\frac{\vartheta-\vartheta'}2 ,
\]
and this is at most $c$ by \eqref{nc:eq:cx3}. As $\cosh\ge1$ it follows that
$(q+q')^2\le c$, and that
\[
  |\vartheta-\vartheta'|\ \le\ D(q,q'):=2\operatorname{arcosh}\frac{c-q^2-q'^2}{2qq'} .
\]
By Lemma~\ref{nc:lem:line}(ii),
\begin{equation}\label{nc:eq:cx5}
  \eps_a(q)+\eps_b(q')\ \le\ 2D(q,q')\qquad\text{whenever }E_q\ne\emptyset\text{ and }
  E'_{q'}\ne\emptyset .
\end{equation}
Let $q_a=\sup\{q>0:E_q\ne\emptyset\}$ and $q_b=\sup\{q>0:E'_q\ne\emptyset\}$. Both are
positive, because $|W|,|W'|>0$ in \eqref{nc:eq:cx4}. Because $G_a$ is star-shaped,
$E_{\theta q}\supseteq E_q$ for $0<\theta\le1$; so $E_q\ne\emptyset$ for every $q<q_a$, and
likewise $E'_{q'}\ne\emptyset$ for every $q'<q_b$. For such $q,q'$ we saw
$q+q'\le\sqrt c$; hence
\begin{equation}\label{nc:eq:cx6}
   q_a+q_b\le\sqrt c .
\end{equation}

\emph{Step 5 \textup{(}pairing\textup{)}.} Exchanging $W$ and $W'$ if necessary we assume
$q_b\le q_a$, and put $\kappa=q_b/q_a\in(0,1]$. For $q\in(0,q_a)$ we have $\kappa q<q_b$,
so \eqref{nc:eq:cx5} applies to the pair $(q,\kappa q)$:
\[
  \eps_a(q)+\eps_b(\kappa q)\ \le\ 2D(q,\kappa q)
  =4\operatorname{arcosh}\frac{c-(1+\kappa^2)q^2}{2\kappa q^2}.
\]
By \eqref{nc:eq:cx4}, since $\eps_a$ vanishes beyond $q_a$ and $\eps_b$ beyond $q_b=\kappa q_a$,
\[
  \int_0^{q_a}4q^3\eps_a(q)\,dq=|W|,\qquad
  \int_0^{q_a}4q^3\eps_b(\kappa q)\,dq=\kappa^{-4}\int_0^{q_b}4q'^3\eps_b(q')\,dq'
  =\kappa^{-4}|W'| .
\]
By \eqref{nc:eq:cx6}, $q_a\le\sqrt c/(1+\kappa)$, and the argument of $\operatorname{arcosh}$
above is at least $1$ exactly for $q\le\sqrt c/(1+\kappa)$. So, substituting $q=\sqrt c\,\varsigma$,
\begin{equation}\label{nc:eq:cx7}
  |W|+\kappa^{-4}|W'|\ \le\ \int_0^{\sqrt c/(1+\kappa)}16q^3
  \operatorname{arcosh}\frac{c-(1+\kappa^2)q^2}{2\kappa q^2}\,dq=c^2\,I(\kappa),
\end{equation}
where
\[
  I(\kappa)=\int_0^{1/(1+\kappa)}16\,\varsigma^3
  \operatorname{arcosh}\frac{1-(1+\kappa^2)\varsigma^2}{2\kappa\varsigma^2}\,d\varsigma .
\]

\emph{Step 6 \textup{(}the integral\textup{)}.} Put $p_\pm=(1\pm\kappa)^2$, $w=\varsigma^2$
and $h(w)=(1/w-1-\kappa^2)/2\kappa$, so that
$I(\kappa)=\int_0^{1/p_+}8w\operatorname{arcosh}h(w)\,dw$. We have $h(1/p_+)=1$,
\begin{align*}
  h(w)^2-1&=\frac{(1/w-p_+)(1/w-p_-)}{4\kappa^2}=\frac{(1-p_+w)(1-p_-w)}{4\kappa^2w^2},\\
  \frac{d}{dw}\operatorname{arcosh}h(w)&=\frac{h'(w)}{\sqrt{h(w)^2-1}}
  =-\frac1{w\sqrt{(1-p_+w)(1-p_-w)}}\qquad\Bigl(h'(w)=-\frac1{2\kappa w^2}\Bigr),
\end{align*}
and $w^2\operatorname{arcosh}h(w)\to0$ as $w\to0$. Integrating by parts,
\[
  I(\kappa)=4\int_0^{1/p_+}\frac{w\,dw}{\sqrt{Q(w)}},\qquad
  Q(w)=(1-p_+w)(1-p_-w)=1-2(1+\kappa^2)\,w+(1-\kappa^2)^2w^2 .
\]
\emph{Case $\kappa=1$.} Then $Q(w)=1-4w$, and with $m=\sqrt{1-4w}$:
$I(1)=4\int_0^1\frac{1-m^2}4\cdot\frac12\,dm=\frac13$. By \eqref{nc:eq:cx7},
$2\min(|W|,|W'|)\le|W|+|W'|\le c^2/3$.

\noindent\emph{Case $\kappa<1$.} Let $x=\log(1/\kappa)>0$, $\mathsf A=(1-\kappa^2)^2$ and
$\mathsf B=1+\kappa^2$, so $Q(w)=\mathsf Aw^2-2\mathsf Bw+1$. Since
$\frac{d}{dw}\sqrt Q=(\mathsf Aw-\mathsf B)/\sqrt Q$,
\[
  \frac w{\sqrt Q}=\frac1{\mathsf A}\,\frac{d}{dw}\sqrt Q+\frac{\mathsf B}{\mathsf A}\cdot
  \frac1{\sqrt Q},\qquad
  \frac{d}{dw}\log\bigl(\mathsf B-\mathsf Aw-\sqrt{\mathsf A\,Q(w)}\bigr)
  =\frac{\sqrt{\mathsf A}}{\sqrt{Q(w)}}
\]
on $[0,1/p_+)$; the logarithm is defined because
$(\mathsf B-\mathsf Aw)^2-\mathsf AQ(w)=\mathsf B^2-\mathsf A=4\kappa^2>0$ and
$\mathsf B-\mathsf Aw\ge\mathsf B-\mathsf A/p_+=1+\kappa^2-(1-\kappa)^2=2\kappa>0$ there.
At the ends: $Q(0)=1$ and $\mathsf B-\sqrt{\mathsf A}=2\kappa^2$; $Q(1/p_+)=0$ and
$\mathsf B-\mathsf A/p_+=2\kappa$. Hence
\[
  \int_0^{1/p_+}\frac{dw}{\sqrt Q}=\frac1{\sqrt{\mathsf A}}\log\frac{2\kappa}{2\kappa^2}
  =\frac{x}{1-\kappa^2},\qquad
  I(\kappa)=4\Bigl(-\frac1{\mathsf A}+\frac{\mathsf B}{\mathsf A}\cdot\frac x{1-\kappa^2}\Bigr)
  =\frac{4\bigl[(1+\kappa^2)x-(1-\kappa^2)\bigr]}{(1-\kappa^2)^3} .
\]
With $\kappa=e^{-x}$: $1-\kappa^2=2e^{-x}\sinh x$, $1+\kappa^2=2e^{-x}\cosh x$ and
$1+\kappa^{-4}=2e^{2x}\cosh2x$, so
\[
  I(\kappa)=\frac{e^{2x}(x\cosh x-\sinh x)}{\sinh^3x},\qquad
  \frac{I(\kappa)}{1+\kappa^{-4}}=\frac{x\cosh x-\sinh x}{2\sinh^3x\,\cosh2x}\ <\ \frac16
\]
by Lemma~\ref{nc:lem:hyp}. By \eqref{nc:eq:cx7},
$(1+\kappa^{-4})\min(|W|,|W'|)\le|W|+\kappa^{-4}|W'|\le c^2I(\kappa)$.

In both cases $\min(|W|,|W'|)\le c^2/6=\pi M/6$, which is the claim.
\end{proof}

\begin{proof}[Proof that the constants are best possible]
(a) The unit disc has area $\pi$, and the squared distances between its points fill
$[0,4]$. (b) The diamond $\{|x|+|y|\le1\}\subset\R^2$ has area $2$; its difference set is
$\{|x|+|y|\le2\}$, on which $|xy|\le1$, and the image is $[-1,1]$, of measure $2$. (c)
The set $\{|z_1|+|z_2|\le1\}\subset\C^2$ has volume
$\int_{|z_1|\le1}\pi(1-|z_1|)^2\,d^2z_1=\pi^2/6$; its difference set is
$\{|z_1|+|z_2|\le2\}$, and the image is the closed unit disc, of area
$\pi=\frac6\pi\cdot\frac{\pi^2}6$.
\end{proof}

\begin{remark}\label{nc:rem:twoset}
(1) For comparison, squares $[-1,1]^2$ and bidiscs give the ratios $2$ and $16/\pi$, the
Euclidean disc in $\R^2$ gives $4/\pi$ in \textup{(b)}, and the unit ball of $\C^2$ gives
$8/\pi$ in \textup{(c)}. (2) Both proofs use only pairs of sections. In \textup{(b)} the
problem for arbitrary compact sets is reduced to the inequality \eqref{nc:eq:Lor1} for the
two distribution functions, and in \textup{(c)} to \eqref{nc:eq:cx3} for two star-shaped
plane sets; this is why the diamond is extremal among all compact sets, convex or not.
(3) The hyperbolic coordinates of Step~4 give a second proof of \textup{(b)} (with
$|W|=\int_{G}dx\,dy$ and the weight $q$ in place of $4q^3$); we do not write it out.
(4) The inequalities are stated with $\min(|W|,|W'|)$, which is the form that
Theorem~\ref{nc:thm:NKinf} needs. They also hold with $\sqrt{|W|\,|W'|}$; see
Proposition~\ref{nc:prop:geomean}.
\end{remark}

\begin{proposition}[Geometric mean form]\label{nc:prop:geomean}
Let $W,W'$ be nonempty compact sets as in Theorem~\ref{nc:lem:twoset}. Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $W,W'\subset\C$, then
$\Leb\{|w-w'|^2:\ w\in W,\ w'\in W'\}\ge\frac4\pi\sqrt{|W|\,|W'|}$;
\item if $W,W'\subset\R^2$, then
$\Leb\{(x-x')(y-y'):\ (x,y)\in W,\ (x',y')\in W'\}\ge\sqrt{|W|\,|W'|}$;
\item if $W,W'\subset\C^2$, then the planar measure of
$\{(z_1-z'_1)(z_2-z'_2):\ z\in W,\ z'\in W'\}$ is at least $\frac6\pi\sqrt{|W|\,|W'|}$.
\end{enumerate}
The constants are best possible, by the examples of Theorem~\ref{nc:lem:twoset}, in which
$W=W'$.
\end{proposition}

Parts (b) and (c) are due to the referee report \cite{chatgpt-report}, which observed that the proofs of
Theorem~\ref{nc:lem:twoset}(b), (c) give them if the weighted sum of the two measures is
kept until the last step. Since $\min(|W|,|W'|)\le\sqrt{|W|\,|W'|}$, the proposition
contains Theorem~\ref{nc:lem:twoset}. It concerns the local inequalities only: a theorem on
the norms of the differences between two different dense subsets of a box would need its own
transfer argument, which we do not give.

\begin{proof}
We may assume $|W|>0$ and $|W'|>0$, and we write $A=|W|$, $B=|W'|$. Both sides of each
inequality are unchanged when $W$ and $W'$ are exchanged.

(a) By Lemma~\ref{ds:lem:Linf} the measure is at least
$\frac1\pi(\sqrt A+\sqrt B)^2\ge\frac4\pi\sqrt{AB}$.

(b) We use the notation of the proof of Theorem~\ref{nc:lem:twoset}(b), with $h_a\le h_b$
and $\lambda=h_a/h_b$. Step~3 of that proof gives $A+\lambda B\le2M$ if $\lambda=1$, and
\[
   A+\lambda B\ \le\ 2M\,\frac{\lambda x}{1-\lambda}\qquad(\lambda=e^{-x}<1,\ x>0).
\]
By the inequality of arithmetic and geometric means, $A+\lambda B\ge2\sqrt{\lambda AB}$. For
$\lambda=1$ this gives $\sqrt{AB}\le M$. For $\lambda<1$ it gives
\[
   \sqrt{AB}\ \le\ M\,\frac{x\sqrt\lambda}{1-\lambda}=M\,\frac{x}{e^{x/2}-e^{-x/2}}
   =M\,\frac{x/2}{\sinh(x/2)}\ <\ M
\]
by Lemma~\ref{nc:lem:hyp}.

(c) We use the notation of the proof of Theorem~\ref{nc:lem:twoset}(c), with $q_b\le q_a$,
$\kappa=q_b/q_a$ and $c^2=\pi M$. By \eqref{nc:eq:cx7}, $A+\kappa^{-4}B\le c^2I(\kappa)$, and
$A+\kappa^{-4}B\ge2\kappa^{-2}\sqrt{AB}$. For $\kappa=1$ we have $I(1)=\frac13$, so
$2\sqrt{AB}\le\pi M/3$. For $\kappa=e^{-x}<1$ the value of $I(\kappa)$ found in Step~6 gives
\[
   2e^{2x}\sqrt{AB}\ \le\ \pi M\,\frac{e^{2x}(x\cosh x-\sinh x)}{\sinh^3x},\qquad
   \sqrt{AB}\ \le\ \frac{\pi M}2\cdot\frac{x\cosh x-\sinh x}{\sinh^3x}\ <\ \frac{\pi M}6
\]
by Lemma~\ref{nc:lem:hyp}. In both cases $M\ge\frac6\pi\sqrt{AB}$.
\end{proof}

\subsection{The inequality}

We combine the infinite places with the finite places of Section~\ref{nf:sec:local}.
For an integer $M\ge1$ we use the compact groups $\ha_M$ and $\hnM$, the norm
$N\colon\ha_M\to\hnM$ and the measure $\sn_M$ of Section~\ref{nf:sub:localnotation}.

For a place $\rho\mid\infty$ of $F$ let $K_\rho=K\otimes_FF_\rho$ ($\C$, $\R^2$ or $\C^2$)
and $\bN_\rho\colon K_\rho\to F_\rho$ the corresponding coordinate of $\bN$. For a set
$P$ of infinite places of $F$ let $K_P=\prod_{\rho\in P}K_\rho$,
$F_P=\prod_{\rho\in P}F_\rho$, both with Lebesgue measure, and let $e_P,l_P,s_P$ be the
numbers of Euclidean, Lorentzian and complex places in $P$. A set $X\subseteq K_P\times\ha_M$
is \emph{of level $M$ with compact windows} if
$X=\bigcup_{a\in\fa/M\fa}W_a\times(a+M\ha_M)$ with compact $W_a\subseteq K_P$. On
$K_P\times\ha_M$ we use $m=\Leb\times\mathrm{Haar}$ and the map
$\bN(w,x)=((\bN_\rho(w_\rho))_{\rho\in P},N(x))\in F_P\times\hnM$.

\begin{theorem}[Norm Kneser inequality with places of all kinds]\label{nc:thm:NKinf}
Let $P$ be a set of infinite places of $F$ and let $X\subseteq K_P\times\ha_M$ be
nonempty, of level $M$ with compact windows. Then $\bN(X-X)$ is compact and
\[
  (\Leb_{F_P}\times\sn_M)\bigl(\bN(X-X)\bigr)\ \ge\
  \Bigl(\frac4\pi\Bigr)^{e_P}\Bigl(\frac6\pi\Bigr)^{s_P}\ m(X).
\]
For $P$ the set of all infinite places the constant is
\[
  c_\infty:=\Bigl(\frac4\pi\Bigr)^{e}\Bigl(\frac6\pi\Bigr)^{s}
\]
\textup{(}the factor at a Lorentzian place is $1$\textup{)}.
\end{theorem}

\begin{proof}
We add one place of $F$ at a time. Compactness is clear. For $P=\emptyset$ the statement is Theorem~\ref{cm:thm:NK}.
Let $P=P'\cup\{\rho\}$, $Y=K_{P'}\times\ha_M$ with its map $\bN_1$ and measure $m_1$, and
let $c_\rho\in\{\frac4\pi,1,\frac6\pi\}$ be the constant of
Theorem~\ref{nc:lem:twoset} for the kind of $\rho$. For $y=(w',a)\in Y$ let
$X_y=\{w\in K_\rho:(w',w)\in W_a\}$, a compact subset of $K_\rho$ that depends on $w'$ and
on $a$ modulo $M$. For $\tau>0$ let
\[
  A_\tau=\{y\in Y:\ |X_y|\ge\tau\}=\bigcup_{a\in\fa/M\fa}W^\tau_a\times(a+M\ha_M),\qquad
  W^\tau_a=\{w'\in K_{P'}:\ |(W_a)_{w'}|\ge\tau\}.
\]
For a compact set $W_a$ the function $w'\mapsto|(W_a)_{w'}|$ is upper semicontinuous, so
$W^\tau_a$ is compact, and $A_\tau$ is of level $M$ with compact windows. The section of
$\bN(X-X)$ over a point $s\in F_{P'}\times\hnM$ contains
$\{\bN_\rho(w-w''):\ w\in X_y,\ w''\in X_{y'}\}$ for every pair $y,y'\in Y$ with
$\bN_1(y-y')=s$ and $X_y,X_{y'}\ne\emptyset$; by Theorem~\ref{nc:lem:twoset} this set has
measure at least $c_\rho\min(|X_y|,|X_{y'}|)$. Hence the section over $s$ has measure at
least $c_\rho\,h(s)$, where $h(s)=\sup\{\tau>0:\ s\in\bN_1(A_\tau-A_\tau)\}$ ($h(s)=0$ if
there is no such $\tau$). The sets $\bN_1(A_\tau-A_\tau)$ are compact and decrease as
$\tau$ increases, so $h$ is measurable and
$\{h\ge\tau\}\supseteq\bN_1(A_\tau-A_\tau)$. By Fubini's theorem, the layer cake formula
and the induction hypothesis for the nonempty sets among the $A_\tau$,
\[
  (\Leb_{F_P}\times\sn_M)\bigl(\bN(X-X)\bigr)\ge c_\rho\int_0^\infty
  (\Leb_{F_{P'}}\times\sn_M)\bigl(\bN_1(A_\tau-A_\tau)\bigr)\,d\tau\ge
  c_\rho\,c_{P'}\int_0^\infty m_1(A_\tau)\,d\tau ,
\]
with $c_{P'}$ the constant for $P'$, and
$\int_0^\infty m_1(A_\tau)\,d\tau=\int_Y|X_y|\,dm_1(y)=m(X)$.
\end{proof}

\begin{remark}[Extremal sets and equality]\label{nf:rem:NKinfequality}
(1) The constant $c_\infty$ is attained: for $X=\mathsf D\times\ha_M$, where
$\mathsf D\subset\KR$ is the product of unit discs at the Euclidean places, diamonds
$\{|x|+|y|\le1\}$ at the Lorentzian places and sets $\{|z_1|+|z_2|\le1\}$ at the
complex places, both sides equal $c_\infty\,m(X)$; this is the computation of
Theorem~\ref{nc:lem:twoset} at each place, since $\bN(2\mathsf D)$ is the product of
$[0,4]$, $[-1,1]$ and the unit disc over the three kinds of places
(Section~\ref{nf:sec:differences}). For a CM field the box $\sB(R)\times\ha_M$ itself is
extremal.
(2) When $P$ consists of Euclidean places only and $F=\Q$, so that $K$ is an imaginary
quadratic field and $X\subseteq\C\times\ha_M$, the cases of equality are known:
$X$ is extremal if and only if $X=\Delta\times U$ with $\Delta$ a closed disc and $U$ a
coset of an open subgroup of $\ha_M$ of the form of
Theorem~\ref{ds:thm:astraB}(a) \cite{astra}. The proof combines Step~4 of the proof of
Theorem~\ref{ds:thm:astraB} with the case of equality of the Brunn--Minkowski inequality
for measurable sets \cite{figalli-jerison}; we do not reproduce it. We do not classify the
cases of equality at Lorentzian and complex places, nor the extremal sets in
Theorem~\ref{nc:thm:NKinf} for fields of higher degree.
\end{remark}
% ---- end s4-infinite.tex ----
% ---- s5-count.tex ----
\section{Relative norms in boxes}\label{nc:sec:EQ}\label{nf:sec:count}

This section counts the relative norms of the elements of a fractional ideal $\fa$ of
$K$ that lie in a large box of $\FR$, with prescribed signs at the Lorentzian places,
arguments at the complex places, and residue classes at finitely many primes. The answer
is a proportion $\beta_K/\sqrt{\log x}$ of the points of the lattice $\fn_0=N_{K/F}\fa$,
distributed in residue classes according to the measure $\sn_M$ of
Definition~\ref{cm:def:local} and independently of signs and arguments. The proof uses
(H) for $F$ and for class characters of $K$, (D), (N), (P), (SW), (WA), and nothing else.
The proof treats all signatures at once: the cone of totally positive elements, which
suffices for CM fields, is replaced by a compact group that remembers signs and
arguments.

\subsection{Statement}

\paragraph{Cells.} A \emph{cell} is a product $\cD=\prod_\rho\cD_\rho\subset\FR$ where
$\cD_\rho$ is a bounded interval contained in $(0,\infty)$ if $\rho$ is Euclidean; a
bounded interval contained in $(0,\infty)$ or in $(-\infty,0)$ if $\rho$ is Lorentzian;
and a polar rectangle $\{v\in\C:\ r_1<|v|\le r_2,\ \alpha_1<\arg v\le\alpha_2\}$ with
$0\le r_1<r_2$, $\alpha_1<\alpha_2\le\alpha_1+2\pi$, if $\rho$ is complex. Intervals may
be open, closed or half-open. For $c\in\R_{>0}^{e+l+s}$ the set
$c\,\cD=\{(c_\rho t_\rho)_\rho:t\in\cD\}$ is again a cell.

\begin{theorem}[Norms by type]\label{nc:thm:EQ}
Let $K$, $\fa$ be as in Section~\ref{nc:sub:setting}, $M\ge1$, $\Omega\subseteq\hnM$ compact
and open, and $\cD$ a cell. As $x=x(R)\to\infty$, uniformly over balanced radii $R$,
\[
  \#\{\nu\in\cN_\fa:\ t_R(\nu)\in\cD,\ \nu\in\Omega\}
  =\bigl(\sn_M(\Omega)\,\Leb(\cD)+o(1)\bigr)\,\frac{\beta_K}{\covol(\fn_0)}\,
  \frac{x}{\sqrt{\log x}} .
\]
The same holds with $\cN_\fa$ replaced by $N(K^\times)\cap\fn_0$.
\end{theorem}

Since $t_R(\nu)\in\cD$ means $\nu\in X\cD$ with
$X=(X_\rho(R))_\rho$, a set of volume $\Leb(\cD)\,x$, the theorem says: among the points
of the lattice $\fn_0$ in a large cell, a proportion $\beta_K/\sqrt{\log x}$ are norms
of elements of $\fa$, and these are distributed in $\hnM$ according to $\sn_M$,
independently of signs and arguments at the infinite places.

\subsection{Coordinates}

Let $|\mathrm N t|=\prod_\rho|t_\rho|^{n_\rho}$ for $t\in\FR$,
$F^1_\R=\{t\in\FR^\times:|\mathrm Nt|=1\}$, so that $\FR^\times=F^1_\R\times\R_{>0}$ by
$t=|\mathrm Nt|^{1/g}\,t^1$ ($\R_{>0}$ embedded diagonally). By Dirichlet's unit theorem
$U$ is a discrete subgroup of $F^1_\R$ with compact quotient
\[
   \T_F=F^1_\R/U ,
\]
a compact abelian group, in general not connected. Its characters are the continuous
characters of $\FR^\times$ that are trivial on $U$ and on $\R_{>0}$. For a real place
$\rho$ let $\sgn_\rho(t)=\sgn(t_\rho)$, and $\sgn_E=\prod_{\rho\ \text{Euclidean}}\sgn_\rho$.
There is $C_F$ such that for every $A\ge1$ and every coset $\vartheta\in\T_F$
\begin{equation}\label{nc:eq:cosetcount}
  \#\{t\in\vartheta:\ |t_\rho|\le A\ \text{for all }\rho\}\le C_F(1+\log A)^{e+l+s-1},
\end{equation}
because $t\mapsto(\log|t_\rho|)_\rho$ maps $\vartheta$, with fibres of cardinality
$|\mu_F|$, into a translate of a lattice in the hyperplane $\sum n_\rho a_\rho=0$, and the
part of that hyperplane with all $a_\rho\le\log A$ is a simplex of diameter $O(1+\log A)$.

Let $I_F$ be the group of fractional ideals of $F$, $\cC$ the ideal class of
$\fn_0^{-1}$. For an integral ideal $\fm\in\cC$ the ideal $\fm\fn_0$ is principal,
$\fm\fn_0=(\nu)$ with $\nu$ unique up to $U$; put
$\theta(\fm)=\nu^1U\in\T_F$. The nonzero elements of $\fn_0$ are exactly these
generators, and $|\mathrm N\nu|=N\fm\cdot N\fn_0$. For every character $\omega$ of
$\T_F$ the map $(\nu)\mapsto\omega(\nu)$ is a well defined character of the group of
principal ideals; we fix an extension $\tilde\omega$ to $I_F$ by (P), with
$\tilde\omega=1$ for $\omega=1$. Then
\begin{equation}\label{nc:eq:thetachar}
  \omega(\theta(\fm))=\tilde\omega(\fm\fn_0)\qquad(\fm\in\cC),\qquad
  1_{\cC}(\fm)=\frac1h\sum_\psi\overline{\psi}(\cC)\,\psi(\fm),
\end{equation}
the sum over the characters $\psi$ of the class group of $F$.

Let $S$ be the set of integral ideals of $F$ with even valuation at every inert prime.
Let $V$ be a finite set of primes of $F$. For $a=(a_v)\in\Z_{\ge0}^V$ let
\[
  S_a=\{\fm\in S:\ v(\fm)=a_v\ \forall v\in V\},\qquad d_a=\prod_{v\in V}d_v(a_v),
\]
where $d_v(j)=q_v^{-j}(1-q_v^{-1})$ if $v$ is split or ramified, $d_v(j)=q_v^{-j}(1-q_v^{-2})$
if $v$ is inert and $j$ is even, and $d_v(j)=0$ if $v$ is inert and $j$ is odd. For
$V=\emptyset$: $S_a=S$, $d_a=1$.

\subsection{Norms and characters}

For $J\subseteq\Ram$ let $\eta_J=\prod_{v\in J}\eta_v$, a character of $F^\times$.

\begin{lemma}[Local description of norms]\label{nc:lem:hasse}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\nu\in\fn_0\setminus\{0\}$ be positive at every Euclidean place, and
$\fm=\fm_\nu$. Then $\nu\in N(K^\times)$ if and only if $\fm\in S$ and $\eta_v(\nu)=1$ for
all $v\in\Ram$. If $\fm\in S$ then $\eta_{\Ram}(\nu)=1$. Hence
\[
  1[\nu\in N(K^\times)]=1_S(\fm)\,2^{-r}\sum_{J\subseteq\Ram}\eta_J(\nu),\qquad
  \eta_J(\nu)=\eta_{\Ram\setminus J}(\nu)\ \text{ if }\fm\in S .
\]
\item For $\nu\in F^\times$ that is a unit at every prime of $\Ram$:
$\chi((\nu))=\eta_{\Ram}(\nu)\,\sgn_E(\nu)$.
\item If $r=0$ then $\chi$ is a character of $I_F$ with $\chi((\nu))=\sgn_E(\nu)$ for
all $\nu\in F^\times$; $\sgn_E$ is trivial on $U$ \textup{(}so $e$ is even, and $\sgn_E$
is a character of $\T_F$\textup{)}; $\chi=1$ on $S$; and $\chi(\fn_0)=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By (N), $\eta_v(\nu)=1$ at split primes, at Lorentzian and complex places, at
Euclidean places (positivity), and at an inert prime if and only if $v(\nu)$ is even,
that is, $v(\fm)$ is even (Lemma~\ref{nc:lem:localnorms}). So if $\fm\in S$ the product
formula gives $\eta_{\Ram}(\nu)=1$, and Hasse's theorem gives the first statement. The
formula follows from $\sum_J\eta_J(\nu)=\prod_{v\in\Ram}(1+\eta_v(\nu))$. (b) For a
prime $\fp\notin\Ram$, $\eta_\fp$ is trivial on units and takes the value $\chi(\fp)$ on
uniformisers. So $\chi((\nu))=\prod_{\fp\notin\Ram}\eta_\fp(\nu)$, which by the product
formula equals $\prod_{v\in\Ram}\eta_v(\nu)\prod_{\rho\mid\infty}\eta_\rho(\nu)$. (c)
The first statement is (b). For $u\in U$: $\sgn_E(u)=\chi((u))=1$; with $u=-1$,
$(-1)^e=1$. $\chi(\fp)=1$ for split and $\chi(\fp^2)=1$ for inert $\fp$, and there are
no other primes; $\fn_0$ is a product of relative norms of primes of $K$, which are
split primes and squares of inert primes.
\end{proof}

\begin{remark}
When $r=0$ the signs at the Euclidean places are not independent of the ideal: for
$\fm\in S\cap\cC$ every generator of $\fm\fn_0$ has $\sgn_E=+1$. This is the only sign
obstruction. It produces a factor $2$ that is already contained in
$\beta_K=2^{1-r}\dots$, and it does not involve the Lorentzian places. As $r=0$ forces
$e$ to be even, it does not occur for quartic fields that are not CM; the first
instance has $(e,l,s)=(2,1,0)$.
\end{remark}

A character $\alpha_v$ of $F_v^\times$ is \emph{unramified} if it is trivial on
$\cO_v^\times$. For a finite set $V'$ of primes, a \emph{local character on $V'$} is a
product $\alpha=\prod_{v\in V'}\alpha_v$ of characters of finite order of the groups
$F_v^\times$; it is a character of $F^\times$ by the diagonal embedding. It is
\emph{unramified} if every $\alpha_v$ is. Let $I^{V'}$ be the group of fractional ideals
prime to $V'$.

\begin{lemma}[Local characters are Gr\"ossencharacters up to a factor at infinity]
\label{nc:lem:char}
Let $\alpha$ be a local character on a finite set $V'$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are a continuous character $\alpha_\infty$ of $\FR^\times$, trivial on
$\R_{>0}$, and a character $\xi$ of $I_F$ such that
$\alpha(\nu)=\alpha_\infty(\nu)\,\xi((\nu))$ for all $\nu\in F^\times$.
\item Let $\upsilon$ be a character of $I_F$ and $\omega_\infty$ a continuous character of
$\FR^\times$, trivial on $\R_{>0}$, such that
$\upsilon((\nu))=\alpha(\nu)\,\omega_\infty(\nu)$ for every $\nu\in F^\times$ that is a unit
at all $v\in V'$. Then the restriction of $\upsilon$ to $I^{V'}$ is a Gr\"ossencharacter
of $F$ modulo an ideal supported on $V'$. If this restriction is of the form $N^{it}$,
then $t=0$, $\omega_\infty=1$, and $\alpha$ is unramified.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The restriction of $\alpha$ to $U$ is a character of the closed subgroup $U$ of
$F^1_\R$; by (P) it extends to a continuous character of $F^1_\R$, and then to
$\FR^\times=F^1_\R\times\R_{>0}$, trivially on the second factor. This is
$\alpha_\infty$. Now $(\nu)\mapsto\alpha(\nu)\alpha_\infty(\nu)^{-1}$ is well defined on
principal ideals; extend it to $I_F$ by (P).

(ii) Each $\alpha_v$ is continuous of finite order, hence trivial on $1+\fp_v^{f_v}$ for
some $f_v\ge1$. Let $\ff=\prod_{v\in V'}\fp_v^{f_v}$. For $a\in\cO_F$ prime to $V'$,
$\alpha(a)$ depends only on $a$ modulo $\ff$ and defines a character of
$(\cO_F/\ff)^\times$, and $\upsilon((a))=\alpha(a)\omega_\infty(a)$: this is the
definition in (H). Suppose $\upsilon=N^{it}$ on $I^{V'}$. Then
$\omega_\infty(b)=|\mathrm Nb|^{it}$ for all $b\in F^\times$ with
$b\equiv1$ modulo $\ff$ in every $\cO_v$, $v\in V'$. By (WA) these $b$ are dense in
$\FR^\times$, so $\omega_\infty=|\mathrm N|^{it}$ on $\FR^\times$; on the scalars
$c\in\R_{>0}$ this reads $1=c^{git}$, so $t=0$ and $\omega_\infty=1$. Then
$\alpha(a)=1$ for every $a\in\cO_F$ prime to $V'$, and these $a$ map onto
$\prod_{v\in V'}\cO_v^\times/(1+\fp_v^{f_v})$; so each $\alpha_v$ is trivial on
$\cO_v^\times$.
\end{proof}

\subsection{Dirichlet series}

For a finite set $\Sigma$ of primes and a character $\upsilon$ of $I_F$ let
$L^\Sigma(s,\upsilon)=\prod_{\fp\notin\Sigma}(1-\upsilon(\fp)N\fp^{-s})^{-1}$. If the
restriction of $\upsilon$ to $I^\Sigma$ is a Gr\"ossencharacter modulo an ideal supported
on $\Sigma$, this is its $L$-function. The character $\chi$, restricted to $I^{\Ram}$,
is a Gr\"ossencharacter (Lemma~\ref{nc:lem:hasse}(b)), $L(s,\chi)=\zeta_K(s)/\zeta_F(s)$ is
entire, and $L(1,\chi)>0$. Let
\[
   b_K=\sqrt{\frac{\rho_F\,L(1,\chi)\,E}{\pi}},\qquad\text{so that}\qquad
   \beta_K=2^{1-r}\,\frac{b_K}{\rho_F}.
\]

\begin{lemma}[Sums over $S_a$]\label{nc:lem:dirichlet}
Let $V$ be a finite set of primes of $F$, $a\in\Z_{\ge0}^V$, and $\upsilon$ a character
of $I_F$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\#\{\fm\in S_a:\ N\fm\le y\}=(d_a\,b_K+o(1))\,y/\sqrt{\log y}$ as $y\to\infty$.
\item Let $\Sigma_1\supseteq V$ and $\Sigma_2\supseteq V\cup\Ram$ be finite sets of
primes such that the restrictions of $\upsilon$ to $I^{\Sigma_1}$ and of $\upsilon\chi$ to
$I^{\Sigma_2}$ are Gr\"ossencharacters, modulo ideals supported on $\Sigma_1$ and
$\Sigma_2$, neither of the form $N^{it}$. Then
$\sum_{\fm\in S_a,\ N\fm\le y}\upsilon(\fm)=o(y/\sqrt{\log y})$.
\item $\#\{\fm\subseteq\cO_F:\ N\fm\le y\}=(\rho_F+o(1))\,y$, and
$\sum_{N\fm\le y}\upsilon(\fm)=o(y)$ if $\upsilon$ is a Gr\"ossencharacter modulo $(1)$
not of the form $N^{it}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\upsilon$ is completely multiplicative and unimodular, for $\re s>1$
\[
  \sum_{\fm\in S_a}\frac{\upsilon(\fm)}{N\fm^{s}}=P_a(s)\,\cD^{(V)}_\upsilon(s),\qquad
  \cD^{(V)}_\upsilon(s)=\prod_{\substack{\fp\notin V\\ \text{split or ramified}}}
  \frac1{1-\upsilon(\fp)N\fp^{-s}}\prod_{\substack{\fp\notin V\\ \text{inert}}}
  \frac1{1-\upsilon(\fp)^2N\fp^{-2s}},
\]
where $P_a(s)=\prod_{v\in V}\epsilon_v\,\upsilon(\fp_v)^{a_v}q_v^{-a_vs}$ is entire;
$\epsilon_v=0$ if $v$ is inert and $a_v$ odd, and $\epsilon_v=1$ otherwise. For finite
sets $\Sigma_1\supseteq V$, $\Sigma_2\supseteq V\cup\Ram$ we compare Euler factors:
\begin{equation}\label{nc:eq:Dsquare}
  \cD^{(V)}_\upsilon(s)^2=L^{\Sigma_1}(s,\upsilon)\,L^{\Sigma_2}(s,\upsilon\chi)\,
  \mathcal H(s),
\end{equation}
with $\mathcal H$ holomorphic and without zeros in $\re s>\frac12$. Indeed, at a split
prime outside $\Sigma_1\cup\Sigma_2$ both sides have the factor
$(1-\upsilon(\fp)N\fp^{-s})^{-2}$. At an inert prime outside $\Sigma_1\cup\Sigma_2$ the
left side has $(1-\upsilon(\fp)^2N\fp^{-2s})^{-2}$ and the two $L$-functions contribute
$(1-\upsilon(\fp)N\fp^{-s})^{-1}(1+\upsilon(\fp)N\fp^{-s})^{-1}$; the quotient
$(1-\upsilon(\fp)^2N\fp^{-2s})^{-1}$ goes into $\mathcal H$, and the product of these
quotients converges absolutely for $\re s>\frac12$. All ramified primes are in
$\Sigma_2$. At the finitely many primes of $\Sigma_1\cup\Sigma_2$ each side has a
factor that is holomorphic without zeros in $\re s>0$ (or no factor).

(a) For $\upsilon=1$ and $V=\emptyset$ let $\cD_1=\cD_1^{(\emptyset)}$. Then
\eqref{nc:eq:Dsquare} with $\Sigma_1=\emptyset$, $\Sigma_2=\Ram$ reads
$\cD_1^2=\zeta_F\,L(\cdot,\chi)\,\mathcal H_1$ with
$\mathcal H_1(s)=\prod_{\Ram}(1-N\fp^{-s})^{-1}\prod_{\rm inert}(1-N\fp^{-2s})^{-1}$,
$\mathcal H_1(1)=E$. By (H) the function $(s-1)\cD_1(s)^2$ is holomorphic without zeros
on an open set $\Omega_0\supseteq\{\re s\ge1\}$ of the form
$\{\re s>1-\epsilon(\im s)\}$ with $\epsilon>0$ continuous; $\Omega_0$ is simply
connected, so there is a holomorphic square root $g_1$ on $\Omega_0$, positive for real
$s>1$, with $\cD_1(s)=(s-1)^{-1/2}g_1(s)$ and
$g_1(1)=\sqrt{\rho_FL(1,\chi)E}$. For general $V$ and $a$,
$\sum_{\fm\in S_a}N\fm^{-s}=E_a(s)\cD_1(s)$ where $E_a(s)$ is the product over $v\in V$
of $\epsilon_vq_v^{-a_vs}$ times the inverse of the Euler factor of $\cD_1$ at $v$;
$E_a$ is entire and $E_a(1)=d_a$. If $d_a=0$ then $S_a$ is empty. Otherwise (D) with
exponent $\frac12$ and $\Gamma(\frac12)=\sqrt\pi$ gives (a).

(b) We may assume $d_a\ne0$. By (H) and \eqref{nc:eq:Dsquare}, $(\cD^{(V)}_\upsilon)^2$
extends to a holomorphic function without zeros on a simply connected open set
containing $\{\re s\ge1\}$; a holomorphic square root on that set agrees with
$\pm\cD^{(V)}_\upsilon$ on $\re s>1$. So $\sum_{S_a}\upsilon(\fm)N\fm^{-s}$ is holomorphic
on a neighbourhood of $\re s\ge1$, and the same holds for $\overline\upsilon$, which
satisfies the same hypotheses. Apply (D) to the coefficients
$\sum_{\fm\in S_a,N\fm=n}(1+\re\upsilon(\fm))\ge0$, whose Dirichlet series is
$E_a\cD_1$ plus a function holomorphic near $\re s\ge1$: their sum up to $y$ is
$(d_ab_K+o(1))y/\sqrt{\log y}$. Subtracting (a) gives
$\sum\re\upsilon(\fm)=o(y/\sqrt{\log y})$. The same argument with
$1+\im\upsilon(\fm)$ gives the imaginary part.

(c) (H) and (D) with exponent $1$, applied to $1$, to $1+\re\upsilon$ and to
$1+\im\upsilon$.
\end{proof}

\subsection{From ideals to elements of a cell}

Fix $V$ and $a$. For $y\ge2$ and a character $\xi$ of $I_F$ let $m^{\xi}_y$ and
$m^{\rm all}_y$ be the (complex) measures on $\T_F\times[0,1]$
\[
  m^\xi_y=\frac{\sqrt{\log y}}{y}\sum_{\substack{\fm\in S_a\cap\cC\\ N\fm\le y}}
  \xi(\fm)\,\delta_{(\theta(\fm),\,N\fm/y)},\qquad
  m^{\rm all}_y=\frac1y\sum_{\fm\in\cC,\ N\fm\le y}\delta_{(\theta(\fm),\,N\fm/y)},
\]
and let $\mathsf m$ be the product of the Haar probability measure of $\T_F$ and
Lebesgue measure on $[0,1]$.

\begin{lemma}[Weak convergence]\label{nc:lem:weak}
Let $f\colon\T_F\times[0,1]\to\C$ be bounded with $\mathsf m$-null set of
discontinuities. As $y\to\infty$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $m^1_y(f)\to\dfrac{d_a\,b_K}{h}\displaystyle\int f(\vartheta,\zeta)\,
\bigl(1+1[r=0]\,\sgn_E(\vartheta)\bigr)\,d\mathsf m$;
\item $m^\xi_y(f)\to0$ if $\xi$ has the following property: for every class character
$\psi$ of $F$ and every character $\omega$ of $\T_F$,
$\sum_{\fm\in S_a,\,N\fm\le y}(\xi\psi\tilde\omega)(\fm)=o(y/\sqrt{\log y})$;
\item $m^{\rm all}_y(f)\to\dfrac{\rho_F}h\displaystyle\int f\,d\mathsf m$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $f=\omega(\vartheta)1_{[0,\zeta_0]}(\zeta)$ with $\omega$ a character of $\T_F$ and
$0<\zeta_0\le1$. By \eqref{nc:eq:thetachar},
\begin{equation}\label{nc:eq:mxi}
  m^\xi_y(f)=\frac{\sqrt{\log y}}{y}\cdot\frac{\tilde\omega(\fn_0)}{h}\sum_\psi
  \overline\psi(\cC)\sum_{\fm\in S_a,\ N\fm\le\zeta_0y}(\xi\psi\tilde\omega)(\fm).
\end{equation}
In case (ii) this tends to $0$. In case (i), $\xi=1$, we determine for which
$(\psi,\omega)$ the inner sum is not $o(y/\sqrt{\log y})$. Let
$\upsilon=\psi\tilde\omega$; then $\upsilon((\nu))=\omega(\nu)$ for all $\nu\in F^\times$,
and $(\upsilon\chi)((\nu))=\eta_{\Ram}(\nu)\,(\omega\sgn_E)(\nu)$ for $\nu$ a unit at
$\Ram$ (Lemma~\ref{nc:lem:hasse}(b)). We apply Lemma~\ref{nc:lem:char}(ii) to $\upsilon$ (with
the trivial local character on $V$) and to $\upsilon\chi$ (with the local character
$\eta_{\Ram}$ on $V\cup\Ram$), and Lemma~\ref{nc:lem:dirichlet}(b) with $\Sigma_1=V$,
$\Sigma_2=V\cup\Ram$. The inner sum is $o(y/\sqrt{\log y})$ unless one of the following
holds.

\emph{$\upsilon$ is trivial on $I^V$.} Then $\omega=1$, so $\upsilon=\psi$ is a class
character that is trivial on the ideals prime to $V$; every ideal class contains such
ideals, so $\psi=1$ and $\upsilon=1$.

\emph{$\upsilon\chi$ is trivial on $I^{V\cup\Ram}$.} Then $\eta_{\Ram}$ is unramified,
which by (N) means $r=0$; and $\omega\sgn_E=1$. By Lemma~\ref{nc:lem:hasse}(c),
$\upsilon\chi$ is then trivial on all principal ideals, so it is a class character,
trivial on $I^V$, hence trivial: $\upsilon=\chi$ on $I_F$, and $\upsilon=1$ on $S$.

In both cases the inner sum is $(d_ab_K+o(1))\zeta_0y/\sqrt{\log y}$ by
Lemma~\ref{nc:lem:dirichlet}(a). The first case is $(\psi,\omega)=(1,1)$, with coefficient
$1/h$ in \eqref{nc:eq:mxi}. The second occurs only for $r=0$, $\omega=\sgn_E$,
$\psi=\psi_0:=\chi\,\widetilde{\sgn_E}^{\,-1}$; its coefficient is
$\widetilde{\sgn_E}(\fn_0)\overline{\psi_0}(\cC)/h=
\widetilde{\sgn_E}(\fn_0)\psi_0(\fn_0)/h=\chi(\fn_0)/h=1/h$, by
Lemma~\ref{nc:lem:hasse}(c). (The two cases are different, since $\sgn_E\ne1$.) Hence
$m^1_y(f)\to(d_ab_K/h)\,\zeta_0\,(1[\omega=1]+1[r=0,\ \omega=\sgn_E])$, which is the right
side of (i) for this $f$, by orthogonality of characters on $\T_F$. Case (iii) is the
same computation with Lemma~\ref{nc:lem:dirichlet}(c): $\psi\tilde\omega$ is a
Gr\"ossencharacter modulo $(1)$, of the form $N^{it}$ only for $(\psi,\omega)=(1,1)$.

The total masses of $m^1_y$ and $m^{\rm all}_y$ are bounded, and $|m^\xi_y|\le m^1_y$.
Finite linear combinations of the functions $\omega(\vartheta)1_{[0,\zeta_0]}(\zeta)$
approximate every continuous function on $\T_F\times[0,1]$ uniformly outside sets
$\T_F\times[0,\zeta_1]$ with $\zeta_1$ arbitrarily small, by (SW) and uniform
continuity in $\zeta$; and $\limsup_ym^1_y(\T_F\times[0,\zeta_1])\le C\zeta_1$. So
(i), (ii), (iii) hold for continuous $f$. For real bounded $f$ with $\mathsf m$-null
discontinuity set and $\epsilon>0$ there are continuous $f_1\le f\le f_2$ with
$\int(f_2-f_1)\,d\mathsf m<\epsilon$. This gives (i) and (iii), since the limit
measures have bounded densities; and (ii), from
$|m^\xi_y(f)|\le|m^\xi_y(f_1)|+m^1_y(f_2-f_1)$. For complex $f$ take real and imaginary
parts.
\end{proof}

Now let $\cD$ be a cell and $\lambda\ge1$. Let $D_0=\sup\{|\mathrm Nt|:t\in\cD\}$,
\[
   y=y(\lambda)=\frac{D_0\,\lambda^g}{N\fn_0},
\]
and for a bounded continuous function $h_0$ on $F^1_\R$, $\vartheta\in\T_F$,
$\zeta\in(0,1]$:
\[
   G_{h_0}(\vartheta,\zeta)=\sum_{t\in\vartheta}h_0(t)\,
   1\bigl[(\zeta D_0)^{1/g}\,t\in\cD\bigr].
\]
If $\fm\in\cC$ and $\nu$ is a generator of $\fm\fn_0$, then $\nu\in\lambda\cD$ if and only
if $(\zeta D_0)^{1/g}\nu^1\in\cD$ with $\zeta=N\fm/y$ (because
$|\mathrm N\nu|^{1/g}/\lambda=(\zeta D_0)^{1/g}$), and this requires $\zeta\le1$. Hence
for every function $\Xi$ on ideals and every $h_0$
\begin{equation}\label{nc:eq:group}
  \sum_{\nu\in\fn_0\cap\lambda\cD}\Xi(\fm_\nu)\,h_0(\nu^1)=
  \sum_{\fm\in\cC,\ N\fm\le y}\Xi(\fm)\,G_{h_0}\bigl(\theta(\fm),N\fm/y\bigr).
\end{equation}

\begin{lemma}\label{nc:lem:G0}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|G_{h_0}(\vartheta,\zeta)|\le\|h_0\|_\infty\,G_1(\vartheta,\zeta)\le
C_\cD\|h_0\|_\infty(1+\log\frac1\zeta)^{g}$.
\item For every $\zeta_0\in(0,1)$ the function $G_{h_0}1[\zeta\ge\zeta_0]$ on
$\T_F\times[0,1]$ is bounded and its set of discontinuities is $\mathsf m$-null.
\item \textup{(Tails.)} Let $\cA$ be a set of integral ideals of $\cC$ with
$\#\{\fm\in\cA:N\fm\le y'\}\le C_0\,y'(\log(2+y'))^{-\beta'}$ for all $y'\ge1$, where
$\beta'\ge0$. Then for $y\ge3$ and $0<\zeta_0\le1$
\[
  \sum_{\fm\in\cA,\ N\fm\le\zeta_0y}G_1\bigl(\theta(\fm),N\fm/y\bigr)\le
  C_1C_0\frac{y}{(\log y)^{\beta'}}\,\zeta_0\Bigl(1+\log\frac1{\zeta_0}\Bigr)^{g}
  +C_1\sqrt y\,(\log y)^{g},
\]
with $C_1$ depending on $F$, $\cD$ and $\beta'$ only.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $(\zeta D_0)^{1/g}t\in\cD$ then $|t_\rho|\le C\zeta^{-1/g}$ for all $\rho$; use
\eqref{nc:eq:cosetcount}. (b) Boundedness is (a). The map
$(t,\zeta)\mapsto(\zeta D_0)^{1/g}t$ is a homeomorphism from $F^1_\R\times[\zeta_0,1]$
onto $\{u\in\FR^\times:\zeta_0D_0\le|\mathrm Nu|\le D_0\}$. The measure $du/|\mathrm Nu|$
is a Haar measure of $\FR^\times=F^1_\R\times\R_{>0}$, hence a product of a Haar measure
of $F^1_\R$ and $d\zeta/\zeta$; so the homeomorphism maps null sets for
$\mathrm{Haar}\times\Leb$ to Lebesgue null sets and conversely. The boundary of the cell
$\cD$ is Lebesgue null. So the set of $(t,\zeta)$ with
$(\zeta D_0)^{1/g}t\in\partial\cD$ is null, and so is its image in $\T_F\times[\zeta_0,1]$
under the covering map. Off this image, $G_{h_0}$ is locally a finite sum of continuous
functions.
(c) Split according to $N\fm\in(ye^{-j-1},ye^{-j}]$, $j\ge j_0=\lfloor\log(1/\zeta_0)
\rfloor$; there $G_1\le C_\cD(2+j)^{g}$ by (a). If $e^j\le\sqrt y$ the number of
$\fm\in\cA$ in the range is at most $C_0ye^{-j}(\log(2+\sqrt y))^{-\beta'}$, and
$\sum_{j\ge j_0}e^{-j}(2+j)^{g}\le C\zeta_0(1+\log(1/\zeta_0))^{g}$. The ideals with
$N\fm<\sqrt y$ number $O(\sqrt y)$, each with weight $O((\log y)^{g})$.
\end{proof}

(The exponent $g$ in (a) and (c) can be replaced by $e+l+s-1$; this is not needed.)

\subsection{One local cell}

Let $M\ge1$ and let $V$ be the set of primes of $F$ dividing $M$. For each $v\in V$ fix
a uniformiser $p_v$ of $F_v$ and an integer $k_v\ge1$, with $k_v\ge f_v$ if
$v\in\Ram$ ($f_v$ as in (N)). Let $G'=\prod_{v\in V}\cO_v^\times/(1+\fp_v^{k_v})$. For
$a\in\Z^V_{\ge0}$ and $c\in G'$ the \emph{local cell} is
\[
  C(a,c)=\bigl\{\delta\in\hnM:\ v(\delta)=a_v+v(\fn_0),\
  \delta\,p_v^{-v(\delta)}\in c_v(1+\fp_v^{k_v})\ \ \forall v\in V\bigr\}.
\]
The local cells are disjoint, compact and open, and every $\nu\in\fn_0\setminus\{0\}$
lies in exactly one of them, with $a_v=v(\fm_\nu)$.

\begin{lemma}\label{nc:lem:cellmeasure}
The values $\eta_v(\delta)$, $v\in\Ram\cap V$, are constant on $C(a,c)$, and
\[
  \sn_M\bigl(C(a,c)\bigr)=d_a\,\frac{2^{|\Ram\cap V|}}{|G'|}\,
  1\bigl[\eta_v=1\ \text{on}\ C(a,c)\ \text{for all}\ v\in\Ram\cap V\bigr].
\]
\end{lemma}

\begin{proof}
One prime at a time. The Haar measure (of mass $1$ on $\fn_{0,v}$) of the set
$\{v(\delta)=a_v+v(\fn_0)\}$ is $q_v^{-a_v}(1-q_v^{-1})$, and it is divided equally among
the $|G'_v|$ classes $c_v$. By Lemma~\ref{nc:lem:localnorms}: if $v$ splits, $\sn_v$ is the
Haar measure. If $v$ is inert, the local cell lies in $N(\fa_v)$ if $a_v$ is even and is
disjoint from it otherwise, and the normalisation multiplies by $(q_v+1)/q_v$:
$q_v^{-a_v}(1-q_v^{-1})(1+q_v^{-1})=d_v(a_v)$. If $v$ is ramified, $\eta_v$ is constant
on the local cell because $k_v\ge f_v$; the cell lies in $N(\fa_v)$ or is disjoint from
it accordingly, and the normalisation multiplies by $2$.
\end{proof}

\begin{proposition}[One local cell, one cell, dilation]\label{nc:prop:onecell}
Let $\cD$ be a cell, $a\in\Z_{\ge0}^V$, $c\in G'$. As $\lambda\to\infty$,
\[
  \#\{\nu\in N(K^\times)\cap\fn_0:\ \nu\in\lambda\cD,\ \nu\in C(a,c)\}=
  \bigl(\sn_M(C(a,c))\,\Leb(\cD)+o(1)\bigr)\frac{\beta_K}{\covol(\fn_0)}\,
  \frac{\lambda^g}{\sqrt{g\log\lambda}} .
\]
\end{proposition}

\begin{proof}
Throughout, $y=y(\lambda)$, so $\log y\sim g\log\lambda$, and ``negligible'' means
$o(y/\sqrt{\log y})$. All $\nu\in\lambda\cD$ are positive at the Euclidean places.

\emph{Step 1: characters.} For a character $\phi$ of $G'$ let $\phi$ also denote the
local character on $V$ that is $\phi_v$ on $\cO_v^\times$ and $1$ at $p_v$. For
$\nu\in F^\times$ with $v(\nu)=a_v+v(\fn_0)$ for all $v\in V$ we have
$1[\nu\in C(a,c)]=|G'|^{-1}\sum_\phi\overline\phi(c)\,\phi(\nu)$. With
Lemma~\ref{nc:lem:hasse}(a) the count of the proposition is
\begin{equation}\label{nc:eq:countchar}
  \frac{2^{-r}}{|G'|}\sum_\phi\overline\phi(c)\sum_{J\subseteq\Ram}\Sigma(\phi\eta_J),
  \qquad\Sigma(\alpha):=\sum_{\nu\in\fn_0\cap\lambda\cD,\ \fm_\nu\in S_a}\alpha(\nu),
\end{equation}
for local characters $\alpha$ on $V\cup\Ram$. By the last statement of
Lemma~\ref{nc:lem:hasse}(a),
\begin{equation}\label{nc:eq:Jswap}
   \Sigma(\phi\eta_J)=\Sigma(\phi\eta_{\Ram\setminus J}).
\end{equation}

\emph{Step 2: if neither $\alpha$ nor $\alpha\eta_{\Ram}$ is unramified, then
$\Sigma(\alpha)$ is negligible.} Take $\alpha_\infty$, $\xi$ as in
Lemma~\ref{nc:lem:char}(i). For a generator $\nu$ of $\fm\fn_0$,
$\alpha(\nu)=\xi(\fm)\xi(\fn_0)\alpha_\infty(\nu^1)$, so by \eqref{nc:eq:group}
\[
  \Sigma(\alpha)=\xi(\fn_0)\sum_{\fm\in S_a\cap\cC,\ N\fm\le y}\xi(\fm)\,
  G_{\alpha_\infty}\bigl(\theta(\fm),N\fm/y\bigr)
  =\xi(\fn_0)\frac{y}{\sqrt{\log y}}\,m^\xi_y(G_{\alpha_\infty}).
\]
We check the hypothesis of Lemma~\ref{nc:lem:weak}(ii). Let $\upsilon=\xi\psi\tilde\omega$.
Then $\upsilon((\nu))=\alpha(\nu)\,(\omega\alpha_\infty^{-1})(\nu)$ for all
$\nu\in F^\times$, and
$(\upsilon\chi)((\nu))=(\alpha\eta_{\Ram})(\nu)\,(\omega\alpha_\infty^{-1}\sgn_E)(\nu)$ for
$\nu$ a unit at $\Ram$. By Lemma~\ref{nc:lem:char}(ii), neither the restriction of
$\upsilon$ to $I^{V\cup\Ram}$ nor that of $\upsilon\chi$ is of the form $N^{it}$, and
Lemma~\ref{nc:lem:dirichlet}(b) with $\Sigma_1=\Sigma_2=V\cup\Ram$ gives the hypothesis.
So $m^\xi_y(G_{\alpha_\infty}1[\zeta\ge\zeta_0])\to0$ for every $\zeta_0>0$, by
Lemma~\ref{nc:lem:G0}(b). The part $\zeta<\zeta_0$ is bounded by Lemma~\ref{nc:lem:G0}(a), (c)
with $\cA=S\cap\cC$, $\beta'=\frac12$ (Lemma~\ref{nc:lem:dirichlet}(a)): it is at most
$C\zeta_0(1+\log\frac1{\zeta_0})^g\,y/\sqrt{\log y}$ for large $y$. Let $\zeta_0\to0$.

\emph{Step 3: the untwisted count.} Let
$Y_a=\Sigma(1)=\#\{\nu\in\fn_0\cap\lambda\cD:\fm_\nu\in S_a\}$. By \eqref{nc:eq:group},
$Y_a=(y/\sqrt{\log y})\,m^1_y(G_1)$. The function $G_1$ vanishes at $(\vartheta,\zeta)$
unless the coset $\vartheta$ contains an element that is positive at the Euclidean
places; when $r=0$ this means $\sgn_E(\vartheta)=1$. By Lemma~\ref{nc:lem:weak}(i),
Lemma~\ref{nc:lem:G0} and the same truncation,
\[
  Y_a=\Bigl(\frac{d_a\,b_K}{h}\bigl(1+1[r=0]\bigr)\,I_\cD+o(1)\Bigr)\frac{y}{\sqrt{\log y}},
  \qquad I_\cD:=\int_{\T_F\times[0,1]}G_1\,d\mathsf m<\infty .
\]
The same argument for all ideals of $\cC$ (Lemma~\ref{nc:lem:weak}(iii), tails with
$\beta'=0$) gives $\#(\fn_0\cap\lambda\cD)=(\frac{\rho_F}hI_\cD+o(1))\,y$. On the other
hand $\cD$ is bounded with null boundary, so
$\#(\fn_0\cap\lambda\cD)=(\Leb(\cD)+o(1))\lambda^g/\covol(\fn_0)$. Comparing,
\[
   I_\cD=\frac{h\,\Leb(\cD)\,N\fn_0}{\rho_F\,D_0\,\covol(\fn_0)},\qquad
   Y_a=\Bigl(d_a\frac{b_K}{\rho_F}\bigl(1+1[r=0]\bigr)\Leb(\cD)+o(1)\Bigr)
   \frac{\lambda^g}{\covol(\fn_0)\sqrt{g\log\lambda}} .
\]

\emph{Step 4: the main terms.} Let $\alpha=\phi\eta_J$ be unramified. Since $\eta_v$ is
ramified for $v\in\Ram$ and $\phi$ lives on $V$, this means $J\subseteq\Ram\cap V$, and
$\phi=\phi_J$, the character of $G'$ that equals $\eta_v$ on $\cO_v^\times$ for $v\in J$
and is trivial for $v\in V\setminus J$ (it exists because $k_v\ge f_v$). On the $\nu$ of
the sum $\Sigma(\alpha)$ the valuations at $V$ are fixed, so $\alpha(\nu)$ is the
constant $\kappa_J=\prod_{v\in J}\eta_v(p_v)^{a_v+v(\fn_0)}$, and
$\Sigma(\phi_J\eta_J)=\kappa_JY_a$. If instead $\alpha\eta_{\Ram}=\phi\eta_{\Ram\setminus J}$
is unramified, then $\Ram\setminus J=:J'\subseteq\Ram\cap V$, $\phi=\phi_{J'}$, and by
\eqref{nc:eq:Jswap} $\Sigma(\phi_{J'}\eta_J)=\Sigma(\phi_{J'}\eta_{J'})=\kappa_{J'}Y_a$. For
$r\ge1$ the two families of pairs $(\phi,J)$ are disjoint; for $r=0$ there is the single
pair $(1,\emptyset)$. All other pairs are negligible by Step~2. For $\delta\in C(a,c)$
and $J'\subseteq\Ram\cap V$ we have
$\overline{\phi_{J'}}(c)\,\kappa_{J'}=\eta_{J'}(\delta)$, and
$\sum_{J'\subseteq\Ram\cap V}\eta_{J'}(\delta)=2^{|\Ram\cap V|}\,1[\eta_v(\delta)=1\
\forall v\in\Ram\cap V]$. So \eqref{nc:eq:countchar} equals, up to a negligible error,
\[
  \frac{2^{-r}}{|G'|}\cdot2^{1[r\ge1]}\cdot2^{|\Ram\cap V|}\,
  1[\eta_v=1\ \text{on}\ C(a,c),\ v\in\Ram\cap V]\cdot Y_a .
\]
With Step~3, Lemma~\ref{nc:lem:cellmeasure} and
$2^{-r}2^{1[r\ge1]}(1+1[r=0])\,b_K/\rho_F=2^{1-r}b_K/\rho_F=\beta_K$ this is the claim.
\end{proof}

\subsection{Integrality}

Not every norm from $K^\times$ that lies in $\fn_0$ is the norm of an element of $\fa$;
the exceptions are few. Let $\cJ$ be the group of fractional ideals $\fJ$ of $K$ with
$N_{K/F}\fJ=(1)$, $\cP^1=\{(s):s\in K^\times,\ N(s)=1\}$ and $\cG=\cJ/\cP^1$. The group
$\cJ$ is free on the ideals $\tP/\fP$, $\fp=\fP\,\tP$ split (a prime of $K$ above an
inert or ramified prime is fixed by $\tau$ and cannot occur in an ideal of relative norm
$1$). The homomorphism $\fc\mapsto\tau\fc/\fc$ from the ideals of $K$ onto $\cJ$ maps
principal ideals into $\cP^1$, so it induces a surjection
$\varphi\colon\mathrm{Cl}_K\to\cG$; $\cG$ is finite. For a split $\fp$ let
$\gamma_\fp\in\cG$ be the class of $\tP/\fP$ (it depends on the choice of $\fP$ up to
inversion), and for $\gamma\in\cG$ and an integral ideal $\fm$ of $F$ let
$\mathsf p_\gamma(\fm)$ be the number of distinct split primes $\fp\mid\fm$ with
$\gamma\in\{\gamma_\fp,\gamma_\fp^{-1}\}$.

\begin{lemma}\label{nc:lem:integral}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\nu\in\fn_0\cap N(K^\times)$ and suppose that $\mathsf p_\gamma(\fm_\nu)\ge2|\cG|$
for every $\gamma\in\cG\setminus\{1\}$. Then $\nu\in\cN_\fa$.
\item For $\gamma\ne1$ and every $n\ge0$:
$\#\{\fm\in S:\ N\fm\le y,\ \mathsf p_\gamma(\fm)<n\}\le C_{K,n}\,y\,(\log(2+y))^{-1/2-\kappa_0}$
with $\kappa_0=1/(4|\cG|)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\nu=N(z_0)$, $z_0\in K^\times$, and $\fB=(z_0)\fa^{-1}$, so $N_{K/F}\fB=\fm_\nu$
is integral. The exponents of $\fB$ at primes above inert and ramified primes are
nonnegative; at a split $\fp$ they are $(\alpha_\fp,\beta_\fp)$ at $(\fP,\tP)$, with
$\alpha_\fp+\beta_\fp=v_\fp(\fm_\nu)\ge0$. For integers $i_\fp$ with
$0\le i_\fp\le v_\fp(\fm_\nu)$ the ideal
$\fB\prod_\fp(\tP/\fP)^{i_\fp-\beta_\fp}$ is integral. The classes in $\cG$ of the ideals
$\prod_\fp(\tP/\fP)^{i_\fp-\beta_\fp}$ are $\gamma_0\prod_\fp\gamma_\fp^{\,i_\fp}$, where $\gamma_0$
is the class for $i=0$. If $\gamma_0\ne1$: among the at least $2|\cG|$ split primes
$\fp\mid\fm_\nu$ with $\gamma_0\in\{\gamma_\fp^{\pm1}\}$ at least $|\cG|$ have the same
$\gamma_\fp=\gamma'\in\{\gamma_0,\gamma_0^{-1}\}$; choosing $i_\fp\in\{0,1\}$ on them gives all
powers $\gamma'^{\,j}$, $0\le j\le|\cG|$, among them $\gamma_0^{-1}$. So one of these ideals
is $(s)$ with $N(s)=1$, and $z=z_0s$ has $N(z)=\nu$ and $(z)\fa^{-1}$ integral, that is,
$z\in\fa$.

(b) For $0<z<1$,
$\sum_{\fm\in S}z^{\mathsf p_\gamma(\fm)}N\fm^{-s}=\cD_1(s)\prod_{\fp\in\cQ_\gamma}
(1-(1-z)N\fp^{-s})$, where $\cQ_\gamma$ is the set of split primes with
$\gamma\in\{\gamma_\fp^{\pm1}\}$ (at such a prime the factor $(1-u)^{-1}$,
$u=N\fp^{-s}$, is replaced by $1+zu/(1-u)$). The logarithm of the product is
$-(1-z)\sum_{\fp\in\cQ_\gamma}N\fp^{-s}$ plus a function holomorphic in
$\re s>\frac12$. Each $\fp\in\cQ_\gamma$ has exactly two primes of $K$ above it, both
with class in $\varphi^{-1}(\{\gamma,\gamma^{-1}\})$, a union of
$|\{\gamma,\gamma^{-1}\}|\,h_K/|\cG|$ ideal classes, and both of norm $N\fp$; primes of
$K$ not above split primes contribute a function holomorphic in $\re s>\frac12$. By (H)
for the class characters of $K$,
$\sum_{\fp\in\cQ_\gamma}N\fp^{-s}=\kappa_\gamma\log\frac1{s-1}+$ a function holomorphic
near $\re s\ge1$, with $\kappa_\gamma=|\{\gamma,\gamma^{-1}\}|/(2|\cG|)$. So the series
is $(s-1)^{-\varpi}$ times a holomorphic function near $\re s\ge1$, with
$\varpi=\frac12-(1-z)\kappa_\gamma>0$, and by (D) its coefficient sum is
$O(y(\log y)^{\varpi-1})$. Take $z=\frac12$; the number of $\fm$ with
$\mathsf p_\gamma(\fm)<n$ is at most $2^n$ times that sum, and
$\kappa_\gamma/2\ge\kappa_0$.
\end{proof}

\subsection{Proof of Theorem~\ref{nc:thm:EQ}}

\emph{Step 1: norms from $K^\times$, one cell, dilation.} Let $\cD$ be a cell and
$\Omega\subseteq\hnM$ compact open. We claim that, as $\lambda\to\infty$,
\begin{equation}\label{nc:eq:EQdil}
  \#\{\nu\in N(K^\times)\cap\fn_0\cap\lambda\cD:\ \nu\in\Omega\}=
  \bigl(\sn_M(\Omega)\Leb(\cD)+o(1)\bigr)\frac{\beta_K}{\covol(\fn_0)}
  \frac{\lambda^g}{\sqrt{g\log\lambda}} .
\end{equation}
$\Omega$ is a finite union of cosets of $\prod_{v\in V}\fp_v^{n}\fn_{0,v}$ for some
$n\ge1$. Let $L\le n$ and choose all $k_v\ge n$. A local cell $C(a,c)$ with all
$a_v<L$ is contained in one such coset (two of its elements differ by an element of
$\fp_v^{k_v+a_v}\fn_{0,v}$ at each $v$). So
$\Omega\cap\{\delta:\ v(\delta)<v(\fn_0)+L\ \forall v\}$ is a finite union of local
cells, and the rest of $\Omega$ lies in the tail
$\mathcal Z_L=\{\delta:\ v(\delta)\ge v(\fn_0)+L\ \text{for some }v\in V\}$, with
$\sn_M(\mathcal Z_L)\le2\sum_vq_v^{-L}$. The ideals $\fm\in S$ divisible by $\fp_v^L$ are
the products $\fp_v^{j}\fm'$ with $j\ge L$ and $\fm'\in S$; by
Lemma~\ref{nc:lem:dirichlet}(a) (and the trivial bound $O(y'/q_v^j)$ when
$q_v^j>\sqrt{y'}$) their number up to $y'$ is at most
$C\,q_v^{-L/2}\,y'(\log(2+y'))^{-1/2}$. By \eqref{nc:eq:group} and Lemma~\ref{nc:lem:G0}(c)
with $\zeta_0=1$, the number of $\nu\in N(K^\times)\cap\fn_0\cap\lambda\cD$ in
$\mathcal Z_L$ is at most $C\sum_vq_v^{-L/2}\lambda^g/\sqrt{\log\lambda}$ for large
$\lambda$. Summing Proposition~\ref{nc:prop:onecell} over the local cells in $\Omega$ with
all $a_v<L$, and letting $L\to\infty$ (with $n$), gives \eqref{nc:eq:EQdil}.

\emph{Step 2: integrality.} By Lemma~\ref{nc:lem:integral}(a) the elements of
$N(K^\times)\cap\fn_0$ that are not in $\cN_\fa$ have $\fm_\nu$ in the set $\cA$ of
$\fm\in S\cap\cC$ with $\mathsf p_\gamma(\fm)<2|\cG|$ for some $\gamma\ne1$. By
Lemma~\ref{nc:lem:integral}(b), \eqref{nc:eq:group} and Lemma~\ref{nc:lem:G0}(c) with
$\beta'=\frac12+\kappa_0$, $\zeta_0=1$, their number in $\lambda\cD$ is
$O(\lambda^g(\log\lambda)^{-1/2-\kappa_0})$. So \eqref{nc:eq:EQdil} holds for $\cN_\fa$ as
well.

\emph{Step 3: balanced radii.} Let $R$ be balanced, $X=(X_\rho(R))_\rho$,
$x=x(R)=\prod X_\rho^{n_\rho}$, $\lambda=x^{1/g}$ and $X^1=X/\lambda$. Then
$t_R(\nu)\in\cD$ if and only if $\nu\in\lambda\,(X^1\cD)$, the set $X^1\cD$ is a cell with
$\Leb(X^1\cD)=\Leb(\cD)$, and by \eqref{nc:eq:balanced} $X^1$ lies in the compact set
$\mathfrak X=\{c\in[b_0^{-2},b_0^2]^{e+l+s}:\prod c_\rho^{n_\rho}=1\}$. Given
$\epsilon>0$ choose $\varrho'>0$ and a finite set $\mathfrak X_0\subset\mathfrak X$ such
that every $c\in\mathfrak X$ satisfies $|\log(c_\rho/c^0_\rho)|\le\varrho'$ for all $\rho$,
for some $c^0\in\mathfrak X_0$. For such $c$, $c\,\cD=c^0\cdot(c/c^0)\cD$, and
$(c/c^0)\cD$ contains the cell $\cD^-$ and is contained in the cell $\cD^+$ obtained from
$\cD$ by multiplying the end points of the intervals, and the radii $r_1,r_2$ of the
polar rectangles, by $e^{\pm\varrho'}$ (inwards for $\cD^-$, outwards for $\cD^+$; the
arguments are not changed, because the $c_\rho$ are positive reals). The cells $\cD^\pm$
depend only on $\cD$ and $\varrho'$, and $\Leb(\cD^+\setminus\cD^-)\le\epsilon$ if
$\varrho'$ is small. The count of the theorem is monotone in the cell, so it lies
between the counts for $\lambda c^0\cD^-$ and $\lambda c^0\cD^+$; apply Steps 1 and 2 to
the finitely many cells $c^0\cD^\pm$ and let $\epsilon\to0$. \qed

\begin{lemma}[Types of norms]\label{nc:lem:T}
Let $M\ge1$ and let $\cV\subseteq\FR^\circ\times\hnM$ be open and bounded. Then, for
balanced $R$ with $x=x(R)\to\infty$,
\[
  \liminf\ \frac{\#\{\nu\in\cN_\fa:\ (t_R(\nu),\nu)\in\cV\}}{\sa(x)}\ \ge\
  \frac{\beta_K}{\covol(\fn_0)}\,(\Leb\times\sn_M)(\cV).
\]
\end{lemma}

\begin{proof}
A point of $\FR^\circ$ has a neighbourhood base of cells that are neighbourhoods of the
point (they need not be open sets: polar rectangles are half-open), and a point of
$\hnM$ a neighbourhood base of compact open sets. So the open set $\cV$ is a countable union of
products $\cD\times\Omega$ with $\cD$ a cell and $\Omega$ compact open, and (differences
of cells being finite disjoint unions of cells, and likewise for compact open sets) it
contains finite disjoint unions of such products of measure arbitrarily close to its
own. Apply Theorem~\ref{nc:thm:EQ} to each product.
\end{proof}

\begin{remark}[Numerical checks]\label{nf:rem:EQnum}
We counted norms in signed boxes for four
fields with signatures $(1,1,0)$ and $(2,1,0)$, $r\in\{0,1,2\}$, up to $x=2^{27}$, by
Hasse's local test. Normalised by $x$ and $\sqrt{\log x}$ the counts are $5$ to $7\%$
above the limit and decrease like $1/\log x$; normalised by the number $n$ of points of
the box set and $\sqrt{\log n}$, the same data read $3\%$ below. The counts for the two signs at the Lorentzian place agree to
$5\cdot10^{-5}$: differences between signs (and likewise between arguments at complex
places and between unit residue classes) come from Dirichlet series that
are regular at $s=1$ and are far smaller than the Delange correction to the main term.
This is not so for the shape of the cell: at the same $x$, two cells in which
$|\mathrm Nt|$ is distributed differently give counts that differ at relative order
$1/\log x$ (a cell that reaches $0$ contains more norms of small $|\mathrm N\nu|$, where
the density $1/\sqrt{\log|\mathrm N\nu|}$ is larger). A further computation found differences of $3.5\%$
and $4\%$ between two cells in two fields, and agreement to $2\cdot10^{-4}$ and $10^{-3}$
after dividing by the sum of $1/\sqrt{\log|\mathrm N\nu|}$ over the lattice points of the
cell.
The factor $2^{1-r}$ is confirmed for $r=0,1,2$. These computations test the case $M=1$,
$s=0$ only; see also Section~\ref{nf:sec:numerics}.
\end{remark}

\subsection{All radii, and the case of CM fields}\label{nf:sub:allradii}

A finite union $\cD$ of cells is \emph{symmetric} if it is invariant under
$t_\rho\mapsto-t_\rho$ at every Lorentzian place and under rotations
$t_\rho\mapsto e^{i\phi}t_\rho$ at every complex place; for example $\fT_c$, or the set of
$t\in\fT_c$ with $|t_\rho|\ge\eta_0$ at the places that are not Euclidean. For a CM field
every finite union of cells is symmetric.

\begin{corollary}[All radii]\label{nf:cor:allradii}
Let $K$, $\fa$, $M$, $\Omega$ be as in Theorem~\ref{nc:thm:EQ} and let $\cD$ be a
symmetric finite union of cells. Then the conclusion of Theorem~\ref{nc:thm:EQ} holds
uniformly over all radii $R$, balanced or not.
\end{corollary}

\begin{proof}
Write $R=\epsilon R'$ with $\epsilon\in\cO_K^\times$ and $R'$ balanced
(Section~\ref{nf:sub:infinity}), and put $\eta=N(\epsilon)\in U$. For
$\nu\in F^\times$, $t_{R}(\eta\nu)_\rho=(\rho(\eta)/|\rho(\eta)|)\,t_{R'}(\nu)_\rho$, a
change of sign or of argument at the places that are not Euclidean (at a Euclidean
place $\rho(\eta)=|\sigma_\rho\epsilon|^2>0$). Multiplication by $\eta$ maps $\cN_\fa$
and $N(K^\times)\cap\fn_0$ onto themselves, so
\[
  \#\{\nu\in\cN_\fa:\ t_R(\nu)\in\cD,\ \nu\in\Omega\}
  =\#\{\nu\in\cN_\fa:\ t_{R'}(\nu)\in\cD,\ \nu\in\eta^{-1}\Omega\} .
\]
The set $\eta^{-1}\Omega$ is compact open, and $\sn_M(\eta^{-1}\Omega)=\sn_M(\Omega)$,
because multiplication by the unit $\eta$ preserves the Haar measure of $\fn_{0,v}$ and
the set $N(\fa_v)$ at every $v\mid M$. A compact open set $\Omega$ is a finite union of
cosets of $M^j\hnM$ for some $j\ge1$, so $\eta^{-1}\Omega$ depends only on the class of
$\eta$ modulo $M^j$, and only finitely many sets $\eta^{-1}\Omega$ occur. Apply
Theorem~\ref{nc:thm:EQ}, cell by cell, to each of them.
\end{proof}

For a CM field of degree $2g$ the places of $F$ are the $g$ real embeddings
$\sigma_1=\mathrm{id},\dots,\sigma_g$, all Euclidean, and $\covol(\fn_0)=\sqrt{d_F}\,N\fa$.
For $X\in\R^g_{>0}$ let $B(X)=\{\delta\in F:\ 0<\sigma_j\delta\le X_j\ (1\le j\le g)\}$,
which is $\{\delta:t_R(\delta)\in(0,1]^g\}$ for $R_j=\sqrt{X_j}$, and $x=\prod_jX_j$.

\begin{corollary}[Norms in boxes, CM fields]\label{qr:thm:A}
Let $K$ be a CM field, $\fa$ a fractional ideal of $K$ and $\fn_0=N_{K/F}\fa$. Let
\[
   A_\fa(X)=\#\bigl(\cN_\fa\cap B(X)\bigr),\qquad
   A'_\fa(X)=\#\bigl(N(K^\times)\cap\fn_0\cap B(X)\bigr)\ \ge\ A_\fa(X).
\]
As $x\to\infty$, uniformly in $X\in\R^g_{>0}$,
\[
  A_\fa(X)=(\beta_K+o(1))\,\frac{x}{\sqrt{d_F}\;N\fa\;\sqrt{\log x}},
\]
and the same holds for $A'_\fa$; moreover
$A'_\fa(X)-A_\fa(X)=O\bigl(x(\log x)^{-1/2-\kappa_0}\bigr)$ with $\kappa_0=1/(4|\cG|)$,
$\cG$ the finite group of Lemma~\ref{nc:lem:integral}. For every $M\ge1$ and every
compact open $\Omega\subseteq\hnM$ with boundary of measure zero,
\[
   \#\{\nu\in\cN_\fa\cap B(X):\ \nu\in\Omega\}=\bigl(\sn_M(\Omega)+o(1)\bigr)\,A_\fa(X),
\]
uniformly in $X$; the same holds for $N(K^\times)\cap\fn_0$ and $A'_\fa$.
\end{corollary}

\begin{proof}
Corollary~\ref{nf:cor:allradii} with $\cD=(0,1]^g$, $\Leb(\cD)=1$, and $\Omega$ or
$\hnM$; the bound for $A'_\fa-A_\fa$ is Step~2 of the proof of
Theorem~\ref{nc:thm:EQ}, made uniform in the same way.
\end{proof}

\begin{remark}[Imaginary quadratic fields]\label{nf:rem:bernays}
For $g=1$, $K=\Q(\sqrt{-D})$, the count $A_\fa(X)$ is the number of integers $n\le x/N\fa$
represented by the positive definite binary quadratic form $N(z)/N\fa$, $z\in\fa$, of
discriminant $d_K$. Corollary~\ref{qr:thm:A} is then Bernays's theorem
\cite{bernays}: the number of such integers is $(\kappa_D+o(1))\,y/\sqrt{\log y}$ with
$\kappa_D=\beta_K$, independent of the class of the form; see Blomer and Granville
\cite[pp.~261 and~268]{blomer-granville}, whose $\kappa_D=a_{1/2}$ agrees with
$\beta_K=2^{1-r}\sqrt{L(1,\chi)E/\pi}$, and Moree and Osburn \cite{moree-osburn}. For
$\Z[i]$ it is Landau's theorem \cite{landau}, $\beta_K=b=0.764223\ldots$, the
Landau--Ramanujan constant, and for $\Z[\omega]$ it gives Bernays's constant
$0.638909\ldots$ for the form $X^2+XY+Y^2$. The equidistribution in residue classes is,
for $\Z[i]$ and $\cO=\Z$, the theorem of Prachar \cite{prachar} on sums of two squares
in arithmetic progressions.
\end{remark}

\begin{remark}[Odoni's theorem]\label{nf:rem:odoni}
For an extension $K_2/K_1$ of number fields and a full module $M\subseteq\cO_{K_2}$,
Odoni \cite[Theorem~S]{odoni3} counts the principal ideals of $K_1$ of norm at most $x$
that are relative norms of principal ideals generated by elements of $M$, and proves
an asymptotic expansion with main term of order $x(\log x)^{\alpha-1}$, where $\alpha$
is the Dirichlet density of the primes of $K_1$ that are norms of primes of $K_2$; for a
quadratic extension $\alpha=\frac12$. The exponent and the existence of an asymptotic
ordered by the norm of the ideal are therefore his. Theorem~\ref{nc:thm:EQ} differs in
three ways: it counts elements of $F$, with their signs, arguments and residue classes,
in boxes rather than principal ideals ordered by norm; it is uniform in the shape of the
box; and it evaluates the constant $\beta_K$, which Odoni does not identify. The value
of the constant is what Sections~\ref{nf:sec:differences} and~\ref{nf:sec:gap} need.
\end{remark}
% ---- end s5-count.tex ----
% ---- s6-differences.tex ----
\section{Norms of difference sets of boxes}\label{nf:sec:differences}

For a finite set $S\subseteq K$ let
\[
   \cN^\Delta(S)=\#\bigl\{N(z-z'):\ z,z'\in S,\ z\ne z'\bigr\}
   =\#N\bigl((S-S)\setminus\{0\}\bigr),
\]
the number of distinct relative norms of the nonzero differences of $S$. In this section
we determine $\cN^\Delta$ for boxes of CM fields, and we bound it for boxes and for
diamond-shaped subsets of boxes in general. This is where the constant $\kappa_K$
appears. Since $z-z'\in K\subset\C$ has $|z-z'|^2=\rho_1(N(z-z'))$ and $\rho_1$ is
injective on $F$, $\cN^\Delta(S)$ is also the number of distinct distances between the
points of $S$ in the plane; this is the application in \cite{amit-ar}.

\subsection{The recipe}\label{nf:sub:recipe}

The two halves of the paper combine as follows. Let $S=\fa\cap W$ for a large window
$W\subseteq\KR$; then $|S|\approx\vol(W)/\covol(\fa)$, and the norms of the differences
of $S$ are the elements of $\cN_\fa$ whose image in $\FR$ lies in $\bN(W-W)$. By
Theorem~\ref{nc:thm:EQ} a proportion $\beta_K/\sqrt{\log x}$ of the points of
$\fn_0$ in a region of $\FR$ are such norms, so one expects
\[
   \cN^\Delta(S)\ \approx\ \frac{\beta_K}{\sqrt{\log x}}\cdot
   \frac{\vol(\bN(W-W))}{\covol(\fn_0)} .
\]
By Theorem~\ref{nc:thm:NKinf} (with $M=1$) the ratio
$\vol(\bN(W-W))/\vol(W)$ is at least $c_\infty$, with equality for the diamond windows of
Remark~\ref{nf:rem:NKinfequality}. With \eqref{nf:eq:kappacinf} the expected value is at
least
\[
   c_\infty\,\beta_K\,\frac{\covol(\fa)}{\covol(\fn_0)}\cdot\frac{|S|}{\sqrt{\log|S|}}
   =\kappa_K\,\frac{|S|}{\sqrt{\log|S|}} .
\]
The theorems of this section make the upper half of this heuristic precise for windows
that are boxes and diamonds, and the whole of it for CM fields. That the lower bound
holds for every subset of positive density of a box, with the residue classes taken into
account by Theorem~\ref{cm:thm:NK}, is the main theorem of \cite{amit-ar}
(Theorem~\ref{nf:thm:dense} below).

\subsection{CM fields}

Let $K$ be a CM field of degree $2g$; the places of $F$ are all Euclidean, and boxes are
\emph{polydiscs} $\{z\in\fa:|\sigma_jz|\le R_j\}$, $R\in\R^g_{>0}$, in the notation of
Corollary~\ref{qr:thm:A}. Let $\Sq\colon\C^g\to\R^g_{\ge0}$, $\Sq(w)=(|w_j|^2)_j$; for a
window $\cW\subseteq\C^g=\KR$, $\bN(\cW-\cW)=\Sq(\cW-\cW)$.

\begin{proposition}[Brunn--Minkowski for the norm map]\label{qr:prop:BM}
For every bounded measurable $\cW\subset\C^g$ for which $\cW-\cW$ and
$\Sq(\cW-\cW)$ are measurable,
\[
   \vol_g\big(\Sq(\cW-\cW)\big)\ \ge\ \Big(\frac4\pi\Big)^g\vol_{2g}(\cW),
\]
with equality when $\cW$ is convex, centrally symmetric and invariant under
$(w_j)\mapsto(e^{i\theta_j}w_j)$.
\end{proposition}

\begin{proof}
Let $U=\Sq(\cW-\cW)$ and $\widetilde U=\Sq^{-1}(U)\supseteq\cW-\cW$. In polar coordinates
in each factor, $\vol_{2g}(\widetilde U)=\pi^g\vol_g(U)$, because the map $w\mapsto|w|^2$
pushes Lebesgue measure on $\C$ to $\pi$ times Lebesgue measure on $[0,\infty)$. By the
Brunn--Minkowski inequality $\vol(\cW-\cW)\ge2^{2g}\vol(\cW)$. Hence
$\pi^g\vol(U)\ge4^g\vol(\cW)$. If $\cW$ is convex, symmetric and torus invariant, then
$\cW-\cW=2\cW=\Sq^{-1}(4\Sq(\cW))$, and both inequalities are equalities.
\end{proof}

\begin{theorem}[Norms of differences in boxes, CM fields]\label{qr:thm:B}
Let $K$ be a CM field, $\fa$ a fractional ideal, and
\[
  c_K=\kappa_K=\Big(\frac2\pi\Big)^g\sqrt{d_F\,N\fd}\;\beta_K
  =2^{1-r}\Big(\frac2\pi\Big)^g\sqrt{d_F\,N\fd}\,\sqrt{\frac{L(1,\chi)\,E}{\pi\rho_F}} .
\]
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=1pt]
\item \textup{(Polydiscs.)} Let $M=M(\fa,R)$ and $n=|M|$. As $\prod_jR_j\to\infty$,
uniformly in $R$,
\[
  n=(1+o(1))\,\frac{(2\pi)^g\prod_jR_j^2}{\sqrt{|d_K|}\,N\fa},\qquad
  \cN^\Delta(M)=(c_K+o(1))\,\frac{n}{\sqrt{\log n}} .
\]
\item \textup{(Reinhardt windows.)} Let $\cW\subset\C^g$ be a compact convex set with nonempty
interior, invariant under $(w_j)\mapsto(e^{i\theta_j}w_j)$ for all real $\theta_j$, and
$M_t=\{z\in\fa:(\sigma_jz)_j\in t\cW\}$. Then
$\cN^\Delta(M_t)=(c_K+o(1))\,|M_t|/\sqrt{\log|M_t|}$ as $t\to\infty$.
\item In both cases $\cN^\Delta(M)\le\#N\big((\fa\cap2\cW)\setminus\{0\}\big)$, where
$\cW$ is the window of $M$, and the ratio tends to $1$.
\end{enumerate}
In particular $c_K$ does not depend on $\fa$, on the shape of the polydisc, or on the
Reinhardt window.
\end{theorem}

For $g=1$ this is, in the language of distances, the theorem of Moree and Osburn
\cite{moree-osburn} for the maximal orders, and for $\Z[i]$ and $\Z[\omega]$ the
classical count of sums of two squares and of Loeschian numbers in a disc (Landau,
Bernays), which gives the constants $\csq$ and $\ctri$ of Theorem~\ref{qr:thm:gap}.

\begin{lemma}[Sandwich]\label{qr:lem:42}
Let $\cW\subset\C^g$ be compact, convex and symmetric, $M=\fa\cap\cW$ in the
coordinates $(\sigma_jz)_j$, and $0<\tau<1$ such that every translate of $\tau\cW$
contains a point of $\fa$. Then
$\fa\cap2(1-\tau)\cW\subseteq M-M\subseteq\fa\cap2\cW$.
\end{lemma}

\begin{proof}
Right: $\cW-\cW=2\cW$. Left: for $z\in\fa\cap2(1-\tau)\cW$ the set $-\frac z2+\tau\cW$
lies in $\cW\cap(\cW-z)$, by convexity:
$-\frac z2+\tau w=(1-\tau)\frac{-z}{2(1-\tau)}+\tau w$, and likewise for
$\frac z2+\tau w$. A point $u$ of $\fa$ in it gives $u,u+z\in M$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{qr:thm:B}\textup{(a)}]
Let $W_\varrho$ denote the polydisc with radii $\varrho\in\R^g_{>0}$. Since
$|\sigma_jz|\le\varrho_j$ if and only if $\sigma_j(N(z))\le\varrho_j^2$,
\begin{equation}\label{qr:eq:41}
   \#N\big((\fa\cap W_\varrho)\setminus\{0\}\big)=A_\fa\big((\varrho_j^2)_j\big).
\end{equation}
\emph{Balancing.} For $\varepsilon\in U$, $z\mapsto\varepsilon z$ maps $\fa$ onto $\fa$
and $W_R$ onto $W_{R'}$ with $R'_j=|\sigma_j\varepsilon|R_j$, and it maps the norms of
the differences of $M(\fa,R)$ bijectively onto those of $M(\fa,R')$ (multiplication by
$\varepsilon^2$); so $n$ and $\cN^\Delta(M(\fa,R))$ are unchanged, and by Dirichlet's theorem
we may assume $c_1\varrho\le R_j\le c_2\varrho$ for all $j$, where
$\varrho=(\prod R_j)^{1/g}$ and $c_1,c_2$ depend on $F$ only. \emph{Count of $n$.} $\fa$
is a lattice in $\C^g=\R^{2g}$ of covolume $2^{-g}\sqrt{|d_K|}\,N\fa$, and $W_R$ has volume
$\pi^g\prod R_j^2$; for balanced $R$ the number of lattice points is
$(\text{volume}/\text{covolume})\cdot(1+O(1/\varrho))$. Hence the formula for $n$, and
$\log n=\log\prod R_j^2+O(1)$. \emph{Upper bound.} By Lemma~\ref{qr:lem:42} and
\eqref{qr:eq:41}, $\cN^\Delta(M(\fa,R))\le A_\fa((4R_j^2)_j)$. \emph{Lower
bound.} Let $\varrho_0$ be such that every closed polydisc with all radii at least
$\varrho_0$ contains a point of $\fa$, and $\tau=\varrho_0/(c_1\varrho)\to0$. Then
$\cN^\Delta(M(\fa,R))\ge A_\fa((4(1-\tau)^2R_j^2)_j)$. By Corollary~\ref{qr:thm:A} with
$x=4^g\prod R_j^2$, respectively $(1-\tau)^{2g}x$, both bounds are
$(\beta_K+o(1))\,x/(\sqrt{d_F}\,N\fa\sqrt{\log x})$. Dividing by $n/\sqrt{\log n}$,
\[
  \frac{\cN^\Delta(M(\fa,R))\sqrt{\log n}}{n}\to\beta_K\,\frac{4^g}{\sqrt{d_F}}\cdot
  \frac{\sqrt{|d_K|}}{(2\pi)^g}=\Big(\frac2\pi\Big)^g\sqrt{d_F\,N\fd}\;\beta_K=c_K .
  \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{qr:thm:B}\textup{(b)}, \textup{(c)}]
$\cW$ is convex and invariant under the torus, hence symmetric and \emph{complete}: if
$w\in\cW$ and $|w'_j|\le|w_j|$ for all $j$ then $w'\in\cW$ (changing the sign of the
$j$-th coordinate of $w$ stays in $\cW$, and a convex combination of the two points
multiplies that coordinate by any number in $[-1,1]$; do this for each $j$, then rotate).
Let $\Omega=\Sq(\cW)\subset\R^g_{\ge0}$. It is compact and
down-closed, $w\in\cW$ if and only if $\Sq(w)\in\Omega$, its boundary has measure zero,
and $\vol_{2g}(\cW)=\pi^g\vol_g(\Omega)$ by polar coordinates in each factor. So
$\#N((\fa\cap\lambda\cW)\setminus\{0\})=\#\{\delta\in\cN_\fa:\delta\in\lambda^2\Omega\}$.
A down-closed Jordan-measurable $\Omega$ is approximated
from inside and from outside by finite unions of boxes $B(X^{(i)})$; the indicator of a
finite union of such boxes is, by inclusion and exclusion, a signed sum of indicators of
such boxes, because intersections of boxes $B(\cdot)$ are boxes $B(\cdot)$; and for fixed
$X$, Corollary~\ref{qr:thm:A} gives
$A_\fa(\lambda^2X)=(\beta_K+o(1))\lambda^{2g}\vol(B(X))/(\sqrt{d_F}\,N\fa
\sqrt{2g\log\lambda})$. Hence
\[
  \#N\big((\fa\cap\lambda\cW)\setminus\{0\}\big)=(\beta_K+o(1))\,
  \frac{\lambda^{2g}\,\vol(\Omega)}{\sqrt{d_F}\,N\fa\,\sqrt{2g\log\lambda}}
  \qquad(\lambda\to\infty).
\]
By Lemma~\ref{qr:lem:42} with $\tau=\tau(t)\to0$, $\tau t\to\infty$
($\cW$ contains a ball, so every translate of $\tau t\cW$ meets $\fa$ once $\tau t$ is
large), $\cN^\Delta(M_t)$ lies between the counts for $\lambda=2(1-\tau)t$ and $\lambda=2t$, and
$|M_t|\sim t^{2g}\pi^g\vol(\Omega)\,2^g/(\sqrt{|d_K|}\,N\fa)$. The quotient is the same as
in (a). Statement (c) was shown along the way.
\end{proof}

\begin{remark}[Finite sizes]\label{qr:rem:boxcount}
(1) $\cN^\Delta(M)$ is not equal to $\#N((\fa\cap2\cW)\setminus\{0\})$ in general. For
$\Q(\zeta_{12})$: $2744$ against $2846$ at $n=5257$ ($3.6\%$), and $10283$ against
$10498$ at $n=21037$ ($2.0\%$). Heuristically, a difference is missing from $M-M$ only if
a product of lenses contains no lattice point, which predicts a relative deficit of
order $n^{-2/3}(\log n)^{g-1}$. Theorem~\ref{nc:thm:EQ} has no error term, so no rate is
proved. (2) When the group $\cG$ of Lemma~\ref{nc:lem:integral} is not trivial
(roughly: when the class group of $K$ is not killed by $1-\tau$), the quantity
$\cN^\Delta\sqrt{\log n}/n$ is $15$ to $30\%$ below $c_K$ at every size that can be
computed, and different ideal classes differ by tens of percent. For example, for
$\Q(\sqrt{-23})$, of class number $3$, direct enumeration gives $1.948$, $1.952$,
$1.969$, $1.984$ at $n=10^3,\dots,10^6$ against the limit $c_K=2.569$. The reason is
that the exceptional set of Lemma~\ref{nc:lem:integral} has relative size only a
negative power of $\log x$.
\end{remark}

\subsection{All fields: boxes and diamonds}

For a field that is not CM the box is not the extremal window: at a Lorentzian place the
norms of the differences of a box $\{|x|,|y|\le R\}$ fill $[-4R^2,4R^2]$, while the
diamond $\{|x|+|y|\le R\}$, of half the area, gives $[-R^2,R^2]$ (Theorem~\ref{nc:lem:twoset}).
Let
\[
  S^\diamond(\fa,R)=\Bigl\{z\in M(\fa,R):\
  \frac{|\sigma_\rho z|}{R_{\sigma_\rho}}+\frac{|\sigma'_\rho z|}{R_{\sigma'_\rho}}\le1\
  \text{at every place $\rho$ of $F$ that is not Euclidean}\Bigr\}.
\]

\begin{theorem}[Boxes and diamonds]\label{nf:thm:diamond}
Let $K$ be as in Section~\ref{nc:sub:setting}, of any signature, and $\fa$ a fractional
ideal. As $x(R)\to\infty$, uniformly in $R$:
$|M(\fa,R)|\sim\vol\sB(R)/\covol(\fa)$, $|S^\diamond(\fa,R)|\sim2^{-l}6^{-s}\,|M(\fa,R)|$,
and
\[
  \cN^\Delta(S^\diamond)\le\bigl(\kappa_K+o(1)\bigr)\frac{|S^\diamond|}{\sqrt{\log|S^\diamond|}},
  \qquad
  \cN^\Delta(M(\fa,R))\le\bigl(4^l16^s\,m_K+o(1)\bigr)\frac{|M(\fa,R)|}{\sqrt{\log|M(\fa,R)|}} .
\]
For a CM field both are equalities \textup{(}Theorem~\ref{qr:thm:B}\textup{)}.
\end{theorem}

\begin{proof}
All four quantities are unchanged when $R$ is replaced by $\epsilon R$,
$\epsilon\in\cO_K^\times$: multiplication by $\epsilon$ maps $M(\fa,R)$ onto
$M(\fa,\epsilon R)$ and $S^\diamond(\fa,R)$ onto $S^\diamond(\fa,\epsilon R)$, and the
norms of the differences of a set $S$ onto those of $\epsilon S$, by multiplication by
$N(\epsilon)$. So it suffices to consider balanced $R$ with $x=x(R)\to\infty$.

\emph{Cardinalities.} $S^\diamond(\fa,R)$ is the set of points of $\fa$ in the convex body
$R\cdot\mathsf D$, where $\mathsf D\subset\KR$ is the product of unit discs at the
Euclidean places, diamonds $\{|x|+|y|\le1\}\subset\R^2$ at the Lorentzian places and
sets $\{|z_1|+|z_2|\le1\}\subset\C^2$ at the complex places; so
$\vol\mathsf D=\pi^e2^l(\pi^2/6)^s=2^{-l}6^{-s}\vol\sB_1$ (the volume of
$\{|z_1|+|z_2|\le1\}$ is $\int_0^1 2\pi r(1-r)^2\pi\,dr=\pi^2/6$). For balanced $R$ the
bodies $R\cdot\mathsf D$ and $\sB(R)$ contain a ball and lie in a ball of radii
comparable to $\varrho=x^{1/2g}$, and the set of points within distance $t'$ of their
boundary has volume $O(\varrho^{2g-1}t')$; so the number of points of the lattice $\fa$
in them is $(1+O(1/\varrho))$ times volume over covolume. This gives the first two
statements, and $\log|S^\diamond|\sim\log|M(\fa,R)|\sim\log x$.

\emph{Upper bounds.} Let $d=z-z'$ with $z,z'\in S^\diamond$. At a place $\rho$ that is not
Euclidean, $|\sigma_\rho d|/R_{\sigma_\rho}+|\sigma'_\rho d|/R_{\sigma'_\rho}\le2$, so by
the inequality of arithmetic and geometric means
$|\rho(N(d))|=|\sigma_\rho d|\,|\sigma'_\rho d|\le X_\rho$; at a Euclidean place
$\rho(N(d))\le4X_\rho$. So the type $t_R(N(d))$ lies in
\[
  \cD^\diamond=(0,4]^e\times\bigl([-1,0)\cup(0,1]\bigr)^l\times\{v\in\C:0<|v|\le1\}^s,
\]
a disjoint union of $2^l$ cells of total measure $4^e2^l\pi^s$. By
Theorem~\ref{nc:thm:EQ} with $M=1$,
\[
  \cN^\Delta(S^\diamond)\le\#\{\nu\in\cN_\fa:t_R(\nu)\in\cD^\diamond\}=
  \bigl(4^e2^l\pi^s+o(1)\bigr)\frac{\beta_K}{\covol(\fn_0)}\,\sa(x).
\]
With \eqref{nc:eq:covolratio}:
\[
  \frac{\cN^\Delta(S^\diamond)\sqrt{\log|S^\diamond|}}{|S^\diamond|}\le(1+o(1))\,
  \frac{4^e2^l\pi^s}{\pi^e2^l(\pi^2/6)^s}\,\beta_K\,2^{-e-s}\sqrt{|d_F|N\fd}
  =(1+o(1))\,\beta_K\Bigl(\frac2\pi\Bigr)^e\Bigl(\frac3\pi\Bigr)^s\sqrt{|d_F|N\fd},
\]
which is $(1+o(1))\,\kappa_K$ by \eqref{nc:eq:mK}. In the same way the differences of
$M(\fa,R)$ have type in $\fT_4$, which up to a null set is a union of $2^l$ cells of
total measure $\vol\fT_4=4^g2^l\pi^s$, and
\[
  \cN^\Delta(M(\fa,R))\le\bigl(4^g2^l\pi^s+o(1)\bigr)\frac{\beta_K}{\covol(\fn_0)}\,\sa(x),\qquad
  \frac{4^g2^l\pi^s}{\pi^{e+2s}4^l}\,\beta_K\,2^{-e-s}\sqrt{|d_F|N\fd}=4^l16^s\,m_K .
  \qedhere
\]
\end{proof}

The ratio of the two constants is $4^l16^sm_K/\kappa_K=2^l(8/3)^s$: for a field that is
not CM the diamonds, subsets of density $2^{-l}6^{-s}$ of the boxes, have
proportionally fewer norms of differences than the boxes themselves. The bounds of
Theorem~\ref{nf:thm:diamond} are equalities, and $\kappa_K$ is the least constant for
dense subsets:

\begin{theorem}[{\cite{amit-ar}}]\label{nf:thm:dense}
Let $K$ be as in Section~\ref{nc:sub:setting}, $\fa$ a fractional ideal, $\delta>0$ and
$\tau_0\in(0,1)$. There is $n_1$ such that for all radii $R$ and all
$S\subseteq M(\fa,R)$ with $|S|\ge\max(n_1,\delta\,\vol\sB(R)/\covol(\fa))$,
\[
   \cN^\Delta(S)\ \ge\ (1-\tau_0)\,\kappa_K\,\frac{|S|}{\sqrt{\log|S|}} .
\]
Consequently both inequalities of Theorem~\ref{nf:thm:diamond} are asymptotic
equalities.
\end{theorem}

We do not use Theorem~\ref{nf:thm:dense} in this paper. Its proof combines
Theorems~\ref{cm:thm:NK}, \ref{nc:thm:NKinf} and~\ref{nc:thm:EQ} with an equidistribution
theorem for the lattice points on the fibres $\{d\in\fa:N(d)=\nu\}$ against additive
characters \cite{amit-circles} and a compactness argument; the lower bound for the full box needs a further limit
theorem \cite{amit-ar}. So the number
\[
  \kappa_K=\inf_{\delta>0}\ \liminf_{x(R)\to\infty}\ \min\Bigl\{\frac{\cN^\Delta(S)\sqrt{\log|S|}}{|S|}:
  \ S\subseteq M(\fa,R),\ |S|\ge\delta|M(\fa,R)|\Bigr\}
\]
is the sharp constant for the number of norms of the differences of dense subsets of
boxes, independent of $\fa$; for CM fields the box itself is extremal, and for other
fields the diamond is.
% ---- end s6-differences.tex ----
% ---- s7-gap.tex ----
\section{The gap}\label{nf:sec:gap}

By Theorems~\ref{qr:thm:B} and \ref{nf:thm:diamond}, the number $\kappa_K$ measures how
few relative norms the differences of a box can have. This section shows that two
fields stand apart. Define
\begin{equation}\label{qr:eq:twoconstants}
  \ctri=\frac{2\sqrt3}{\pi}\,C_3,\qquad
  \csq=\frac4\pi\,b,
\end{equation}
where
$C_3=2^{-1/2}3^{-1/4}\prod_{p\equiv2\,(3)}(1-p^{-2})^{-1/2}=0.638909\ldots$ is the
constant in Bernays's theorem \cite{bernays} that the number of integers up to $x$ of the
form $u^2+uv+v^2$ is $(C_3+o(1))\,x/\sqrt{\log x}$, and
$b=2^{-1/2}\prod_{p\equiv3\,(4)}(1-p^{-2})^{-1/2}=0.764223\ldots$ is the
Landau--Ramanujan constant \cite{landau}. Rigorous enclosures are
\begin{equation}\label{qr:eq:enclosures}
  0.70449843<\ctri<0.70449847,\qquad 0.97303977<\csq<0.97303983 .
\end{equation}
They are certified in integer arithmetic by the script
\gfile{arithmetic-rigidity/hexagon/anc/constants.py}{arithmetic-rigidity/hexagon/anc/constants.py} of the repository \cite{repo} \textup{(}also the ancillary file \texttt{anc/constants.py} of this paper\textup{)}, a
certificate proposed in the referee report \cite{chatgpt-report}: it
bounds the two Euler products over $p\le10^7$ with outward rounding, and the omitted
factors by $\prod_{j>N}(1-j^{-2})^{-1}=(N+1)/N$.

\begin{theorem}[The gap]\label{qr:thm:gap}
Let $K\subset\C$ be a number field that is stable under complex conjugation and not
real.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item $\kappa_{\Q(\sqrt{-3})}=\ctri=0.70449\ldots$ and $\kappa_{\Q(i)}=\csq=0.97303\ldots$\,.
\item If $K$ is a CM field other than $\Q(\sqrt{-3})$ and $\Q(i)$, then
$\kappa_K=c_K\ge1.066$.
\item If $K$ is not a CM field, then $\kappa_K^2\ge1.307$, so $\kappa_K>1.143$.
\end{enumerate}
In particular $\ctri\le\kappa_K$ for every $K$, with equality only for
$K=\Q(\sqrt{-3})$, and $\kappa_K>1>\csq$ for every $K$ other than $\Q(\sqrt{-3})$ and
$\Q(i)$.
\end{theorem}

\begin{proof}
(a) For $K=\Q(\sqrt{-3})$: $F=\Q$, $e=1$, $d_F=1$, $\rho_F=1$, $N\fd=3$, $r=1$,
$L(1,\chi)=\pi/(3\sqrt3)$, and $E=\frac32\prod_{p\equiv2\,(3)}(1-p^{-2})^{-1}$. By
\eqref{nc:eq:mK},
$\kappa_K=\frac2\pi\sqrt3\,\sqrt{E/(3\sqrt3)}=\frac{2\sqrt3}{\pi}\cdot
2^{-1/2}3^{-1/4}\prod_{p\equiv2\,(3)}(1-p^{-2})^{-1/2}$. For $K=\Q(i)$: $N\fd=4$, $r=1$,
$L(1,\chi)=\pi/4$, $E=2\prod_{p\equiv3\,(4)}(1-p^{-2})^{-1}$, and
$\kappa_K=\frac2\pi\cdot2\cdot\sqrt{E/4}=\frac4\pi\cdot2^{-1/2}\prod_{p\equiv3\,(4)}
(1-p^{-2})^{-1/2}$. (b) is Theorem~\ref{qr:thm:C} below, and (c) is
Theorem~\ref{nc:thm:kappa} below.
\end{proof}

Together with the lower bound of \cite{amit-ar} (Theorem~\ref{nf:thm:dense}), the theorem says: the
asymptotically least number of relative norms of differences, among dense subsets of
boxes in all fields $K$, is attained by $\Z[\omega]$, $\omega=e(1/3)$, then by $\Z[i]$, and every
other field is above $1$. For CM fields the theorem gives this ranking for the boxes
themselves, by Theorem~\ref{qr:thm:B}, without Theorem~\ref{nf:thm:dense}.

\subsection{CM fields}\label{nf:sub:gapCM}

\begin{theorem}[Only two CM fields have $c_K<1$]\label{qr:thm:C}
Let $K$ be a CM field of degree $2g$ other than $\Q(\sqrt{-3})$ and $\Q(i)$. Then
$c_K\ge1.066$. More precisely $c_K\ge1.118$ if $g=1$, $c_K\ge1.089$ if $g=2$,
$c_K\ge1.066$ if $g=3$, $c_K\ge1.19$ if $g\ge4$; for $g\ge2$,
\[
   c_K^2\ \ge\ \frac{3\sqrt3}{4\pi}\cdot\frac{(8/\pi)^g}{w_K};
\]
and $c_K\ge0.227\,(8/\pi)^{g/2}/g\to\infty$ as $g\to\infty$.
\end{theorem}

For $g=1$, $c_K^2=4^{1-r}(8/\pi^2)\sqrt{|d_K|}\,h_KE/w_K$. The factor $1/w_K$ is the
reason why $\Q(\sqrt{-3})$ ($w_K=6$) and $\Q(i)$ ($w_K=4$) win. For $g=1$ the constant,
the ranking of the fields and the fact that only these two have $c_K<1$ are due to
Moree and Osburn \cite{moree-osburn}, also for non-maximal orders.

\subsection{Proof of Theorem~\ref{qr:thm:C}}\label{qr:sub:proofC}

In this subsection $K$ is a CM field of degree $2g$, so $e=g$ and $l=s=0$, $d_F>0$, and $c_K=\kappa_K=m_K$. Let $w=w_K$ be the number of roots of unity of $K$, $h^-=h_K/h_F$,
$Q=[\cO_K^\times:\mu_KU]\in\{1,2\}$ the Hasse unit index, and $R_F$, $R_K$ the regulators.

\begin{lemma}[Class number form]\label{qr:lem:51}
\begin{gather*}
  c_K^2=\frac{T'(K)}{Q\,w}\cdot\frac1\pi\Big(\frac8\pi\Big)^g\cdot
  \frac{\sqrt{d_F}}{\rho_F}\cdot E_{\mathrm{in}},\\
  T'(K)=4^{1-r}\,h^-\prod_{\fp\in\Ram}\frac{\sqrt{N\fd_\fp}}{1-N\fp^{-1}},\qquad
  E_{\mathrm{in}}=\prod_{\fp\ \mathrm{inert}}\frac1{1-N\fp^{-2}}\ \ge1,
\end{gather*}
where $\fd_\fp$ is the $\fp$-part of $\fd$.
\end{lemma}
\begin{proof}
By definition $c_K^2=4^{1-r}(2/\pi)^{2g}d_F\,N\fd\,L(1,\chi)E/(\pi\rho_F)$, and
$L(1,\chi)=\rho_K/\rho_F$ with
\[
  \rho_K=\frac{(2\pi)^gh_KR_K}{w\sqrt{|d_K|}},\qquad
  \rho_F=\frac{2^{g-1}h_FR_F}{\sqrt{d_F}},\qquad
  \frac{R_K}{R_F}=\frac{2^{g-1}}Q,\qquad |d_K|=d_F^2\,N\fd,
\]
so $L(1,\chi)=(2\pi)^gh^-/(Qw\sqrt{d_F\,N\fd})$. Substituting,
\[
  c_K^2=4^{1-r}h^-\sqrt{N\fd}\,E\cdot\frac{2\,(4/\pi)^g\,d_F}{\pi\,Q\,w\,h_FR_F},
\]
and $d_F/(h_FR_F)=2^{g-1}\sqrt{d_F}/\rho_F$.
\end{proof}

As a numerical check, the identity was verified to $10^{-9}$ on $7444$ CM fields
($3546$ quartic, $3898$ sextic).

\begin{lemma}[Genus bound]\label{qr:lem:52}
$h^-\ge2^{r-1}$. Consequently $T'(K)\ge4$ if $r=0$, and
$T'(K)\ge2\prod_{\fp\in\Ram}t'(\fp)$ if $r\ge1$, where
\[
  t'(\fp)=\frac{\sqrt{N\fd_\fp}}{2(1-N\fp^{-1})}\ \ge\
  \begin{cases}\dfrac{N\fp^{3/2}}{2(N\fp-1)}\ \ge\ \dfrac{3\sqrt3}4=1.2990,&\fp\nmid2,\\[8pt]
  \dfrac{N\fp^2}{2(N\fp-1)}\ \ge\ 2,&\fp\mid2 .\end{cases}
\]
So $T'(K)\ge\frac{3\sqrt3}2=2.598$ always, and $T'(K)\ge4$ if no odd prime ramifies in
$K/F$.
\end{lemma}
\begin{proof}
In (Ch) for $K/F$: $\prod_ve_v=2^{r+g}$, since $r$ finite primes and all $g$ real places
ramify; $[K:F]=2$; and $[U:U\cap N(K^\times)]\le[U:U^2]=2^g$. So
$h_K\ge|\mathrm{Cl}_K^\tau|\ge h_F\,2^{r-1}$. For the values: an odd ramified prime is
tamely ramified, so $\fd_\fp=\fp$, and $N^{3/2}/(2(N-1))$ is increasing for $N\ge3$
(values $1.299$, $1.398$, $1.543$, $1.688$ at $N=3,5,7,9$); a prime above $2$ has
$v_\fp(\fd)\ge2$. Finally
$T'=4^{1-r}h^-\prod2t'(\fp)\ge4^{1-r}2^{r-1}2^r\prod t'=2\prod t'$.
\end{proof}

\begin{lemma}\label{qr:lem:53}
For $g\ge2$:
$\Psi_F:=\sqrt{d_F}/\rho_F\ge\sqrt{d_F}\big/\big(\mathrm e\log d_F/(2(g-1))\big)^{g-1}\ge1$, where $\mathrm e=\exp(1)$.
\end{lemma}
\begin{proof}
(L1), and $\min_{\ell>0}\mathrm e^{\ell/2}\big(2(g-1)/(\mathrm e\ell)\big)^{g-1}=1$, attained at
$\ell=2(g-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{qr:thm:C}]
By Lemmas~\ref{qr:lem:51} to \ref{qr:lem:53} and $Q\le2$, $E_{\mathrm{in}}\ge1$, for $g\ge2$:
\begin{equation}\label{qr:eq:51}
  c_K^2\ \ge\ \frac{T'(K)}{2w}\cdot\frac1\pi\Big(\frac8\pi\Big)^g\Psi_F\ \ge\
  \frac{3\sqrt3}{4\pi}\cdot\frac{(8/\pi)^g}{w}=\frac{0.41350\cdot(2.54648)^g}{w} .
\end{equation}
The number $w$ is even and $\varphi(w)\mid2g$, because $\Q(\zeta_w)\subseteq K$; if
$\varphi(w)=2g$ then $K=\Q(\zeta_w)$.

\emph{$g=1$.} $c_K^2=\frac{T'}{w}\cdot\frac8{\pi^2}E_{\mathrm{in}}$ (Lemma~\ref{qr:lem:51}
with $\rho_\Q=1$, $Q=1$). For $d_K\ne-3,-4$: $w=2$, $r\ge1$ and
$T'\ge2\prod_{p\mid d_K}t'(p)$. If one prime ramifies it is $p=2$ with $d_K=-8$ and
$t'=\sqrt8$, or $p\ge7$ with $t'\ge1.543$; if two or more, $\prod t'\ge
t'(3)t'(5)=1.815$. So $c_K^2\ge\frac8{\pi^2}\cdot1.5434=1.2510$ and $c_K\ge1.118$. (The
true minimum is $c_{\Q(\sqrt{-7})}=1.2207$.)

\emph{$g=2$.} $\rho_F=L(1,\chi_{d_F})\le\frac12(\log d_F+0.0462)$ by (L2), so
$\Psi_F\ge2\sqrt{d_F}/(\log d_F+0.0462)\ge \mathrm e^{1-0.0231}=2.656$, the minimum over real
$d>1$. If $w=2$: $c_K^2\ge\frac{2.598}{4}\cdot2.0641\cdot2.656=3.56$. If $w=4$:
$K=F(i)$ is unramified outside $2$ over $F$, so $T'\ge4$ and
$c_K^2\ge\frac48\cdot2.0641\cdot2.656=2.74$. If $w=6$:
$c_K^2\ge\frac{2.598}{12}\cdot2.0641\cdot2.656=1.187$, $c_K\ge1.089$. If $w=8,10,12$:
$K=\Q(\zeta_8),\Q(\zeta_5),\Q(\zeta_{12})$ with $c_K\ge2.2186$, $1.8085$, $1.5513$ (see
below). With (L1) alone, $\Psi_F\ge1$, the cases $w=2$ and $w=4$ still give
$c_K^2\ge1.34$ and $1.03$; only $w=6$ needs (L2).

\emph{$g=3$.} $w\in\{2,4,6,14,18\}$. By \eqref{qr:eq:51}: $c_K^2\ge3.41$, $1.71$, $1.138$
for $w=2,4,6$, so $c_K\ge1.066$. If $w=14,18$: $K=\Q(\zeta_7),\Q(\zeta_9)$ with
$c_K\ge5.2566$, $4.3153$.

\emph{$g=4$.} $w\in\{2,4,6,8,10,12,16,20,24,30\}$; \eqref{qr:eq:51} gives
$c_K^2\ge17.387/w\ge1.449$ for $w\le12$. If $w=16,20,24,30$:
$K=\Q(\zeta_{16}),\Q(\zeta_{20}),\Q(\zeta_{24}),\Q(\zeta_{15})$ with $c_K\ge18.79$,
$13.97$, $12.75$, $10.69$.

\emph{$g=5,6,7$.} The even $w$ with $\varphi(w)\mid2g$ are $\{2,4,6,22\}$, a set with
largest element $42$, and $\{2,4,6\}$; \eqref{qr:eq:51} gives $c_K^2\ge44.27/22$, $112.7/42$,
$287.1/6$, all greater than $2$.

\emph{$g\ge8$.} $w\le2\varphi(w)^2\le8g^2$, and $0.4135\,(8/\pi)^g/(8g^2)\ge1.428$ at
$g=8$ and is increasing in $g$.

\emph{The nine cyclotomic values.} The lower bounds $c_K\ge1.55135$, $1.80853$,
$2.21864$, $5.25665$, $4.31537$, $10.69414$, $18.79956$, $13.97454$, $12.75609$ for the
cyclotomic fields of conductor $12$, $5$, $8$, $7$, $9$, $15$, $16$, $20$, $24$ were
computed from $c_K^2=4^{1-r}(2/\pi)^{2g}d_FN\fd\,\rho_KE/(\pi\rho_F^2)$ with class
numbers, regulators and roots of unity from PARI/GP, certified unconditionally, and
with $E$ replaced by the partial product over the primes above $p\le20000$. Every omitted
factor is greater than $1$, so the computed values are lower bounds.
\end{proof}

\begin{remark}
(1) No lower bound for an $L$-value is used: (L1), (L2) are upper bounds, and Siegel
zeros play no role. (2) The decisive ingredient is the
genus bound $h^-\ge2^{r-1}$, which makes every ramified prime help; after it,
Lemma~\ref{qr:lem:53} holds for all $d_F$ and no discriminant bounds of Odlyzko type are
needed. (3) The bound $1.066$ is far from sharp. The smallest values met are
$1.5513$ ($\Q(\zeta_{12})$) among $3546$ quartic CM fields, and $4.315$ ($\Q(\zeta_9)$)
among $3898$ sextic CM fields over the $96$ totally real cubic fields with $d_F\le3000$.
That $\Q(\zeta_{12})$ is the minimizer in degree at least $4$ is not proved; it would
need a finite enumeration of ray class fields with small ramification. (4) For $g=1$ and
all orders, maximal or not, the corresponding statement is the theorem of Moree and
Osburn \cite{moree-osburn}: in their normalization the constant is $\frac\pi4c$, and it is
below $\frac\pi4$ only for discriminants $-3$ and $-4$.
\end{remark}

\begin{remark}[A shorter proof that $c_K>1$]\label{qr:rem:shortgap}
For the application in \cite{amit-ar} only $c_K\ge\csq$ is needed for the CM fields other than
$\Q(\sqrt{-3})$ and $\Q(i)$. The following argument, proposed in the
referee report \cite{chatgpt-report}, proves $c_K>1$ for all these fields. It
uses the residue bound of Lemma~\ref{nc:lem:residue} below \textup{(}which rests on
the monotonicity of the completed zeta function on $[1,\infty)$, item \textup{($\Xi$)}
of Section~\ref{nc:sub:cited}\textup{)} in place of \textup{(L1)} and \textup{(L2)}, and
it uses neither the nine certified cyclotomic values nor any other computation.

\emph{The inequality.} For every CM field $K$ of degree $2g$,
\begin{equation}\label{qr:eq:shortgap}
   c_K^2\ \ge\ \frac{(48/\pi^2)^g}{\pi\,w}\;T\,J,\qquad
   T=\prod_{\fp\in\Ram}t'(\fp)\ \ge1,\qquad
   J=\frac{\zeta(2)^g}{\zeta_F(2)}\,E_{\mathrm{in}}\ \ge1 ,
\end{equation}
with $t'(\fp)$ as in Lemma~\ref{qr:lem:52}. Indeed, Lemma~\ref{qr:lem:52} can be
sharpened to $h^-\ge Q\,2^{r-1}$: if $Q=2$ there is a unit $\varepsilon$ of $K$ outside
$\mu_KU$, and $N(\varepsilon)=\varepsilon\bar\varepsilon\in U$ is not a square in $U$
\textup{(}if $N(\varepsilon)=u^2$ then $\varepsilon/u$ has absolute value $1$ at every
embedding, so it is a root of unity\textup{)}; hence
$[U:U\cap N(K^\times)]\le2^g/Q$ in \textup{(Ch)}. So
$T'(K)=4\cdot2^{-r}h^-T\ge2QT$, and the unit index cancels in
Lemma~\ref{qr:lem:51}. By Lemma~\ref{nc:lem:residue} for the totally real field $F$,
$\rho_F\le2\sqrt{d_F}\,\zeta_F(2)/\pi^g$, that is,
$\sqrt{d_F}/\rho_F\ge\pi^g/(2\zeta_F(2))$. Substituting both in
Lemma~\ref{qr:lem:51} and using $\zeta(2)=\pi^2/6$,
\[
  c_K^2\ \ge\ \frac{2T}{w}\cdot\frac1\pi\Big(\frac8\pi\Big)^g\cdot
  \frac{\pi^g}{2\,\zeta_F(2)}\cdot E_{\mathrm{in}}
  =\frac{8^g\,T\,E_{\mathrm{in}}}{\pi\,w\,\zeta_F(2)}
  =\frac{(48/\pi^2)^g}{\pi\,w}\,T\,J .
\]
Here $T\ge1$ because every $t'(\fp)\ge3\sqrt3/4>1$, and $J\ge1$ because the Euler
factor of $\zeta_F(2)$ at a rational prime $p$ is at most $(1-p^{-2})^{-g}$. More
precisely, when $g=2$ the factor of $\zeta(2)^2/\zeta_F(2)$ at $p$ is $p^2/(p^2-1)$ if
$p$ ramifies in $F$, $(p^2+1)/(p^2-1)$ if $p$ is inert, and $1$ if $p$ splits.

\emph{The cases.} Recall that $w$ is even, $\varphi(w)\mid2g$, and $K=\Q(\zeta_w)$ if
$\varphi(w)=2g$; and $48/\pi^2=4.8634\ldots$\,.
For $g=1$ and $K\ne\Q(\sqrt{-3}),\Q(i)$ the proof of Theorem~\ref{qr:thm:C} gives
$c_K^2\ge1.2510$ directly. For $g=3$ one has $w\le18$ and \eqref{qr:eq:shortgap} gives
$c_K^2\ge115.03/(18\pi)>2.03$. For $g=4$, $w\le30$ and $c_K^2\ge559.4/(30\pi)>5.93$. For
$g\ge5$, $w\le2\varphi(w)^2\le8g^2$ and $c_K^2\ge(48/\pi^2)^g/(8\pi g^2)$, which is
greater than $4.33$ at $g=5$ and increases with $g$, since
$(48/\pi^2)\,g^2/(g+1)^2>1$. For $g=2$, $(48/\pi^2)^2/\pi=7.5289\ldots$ and
$w\in\{2,4,6,8,10,12\}$:
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
$w$ & $F$ & lower bound for $J$ & lower bound for $c_K^2$\\
\midrule
$2,4,6$ & any & $1$ & $7.5289/6>1.254$\\
$8$ & $\Q(\sqrt2)$ & $\frac43$ \ ($2$ ramified) & $7.5289\cdot\frac43/8>1.254$\\
$10$ & $\Q(\sqrt5)$ & $\frac53$ \ ($2$ inert) & $7.5289\cdot\frac53/10>1.254$\\
$12$ & $\Q(\sqrt3)$ & $\frac43\cdot\frac98\cdot\frac{26}{24}$ \ ($2,3$ ramified, $5$ inert)
 & $7.5289\cdot1.625/12>1.019$\\
\bottomrule
\end{tabular}
\end{center}
In the last three rows $K=\Q(\zeta_w)$. So $c_K>1>\csq$ for every CM field other than
$\Q(\sqrt{-3})$ and $\Q(i)$. This argument does not give the bound $1.066$ of
Theorem~\ref{qr:thm:C} when $g=2$ and $w=12$, and it does not attempt the numerical
ranking of Subsection~\ref{qr:sub:values}.
\end{remark}

\subsection{Values of \texorpdfstring{$c_K$}{cK}}\label{qr:sub:values}

Table~\ref{qr:tab:cK} lists $c_K$ for some CM fields, by two methods. The column
``formula'' is $c_K$ computed from \eqref{nc:eq:mK}, with the Euler product $E$ taken
over the primes of $F$ above $p\le5000$ and class numbers and regulators from PARI/GP.
The column ``enum'' is $\cN^\Delta(M)\sqrt{\log n}/n$, or rather its upper bound $\#N\big((\cO_K\cap2\cW)\setminus\{0\}\big)\sqrt{\log n}/n$ of Theorem~\ref{qr:thm:B}(c), for a box $M=\cO_K\cap\cW$ of $n$ points with a
balanced polydisc window $\cW$, at the largest computed $n$ (about $10^6$), computed in exact integer arithmetic; the column ``extrap'' is
the linear extrapolation in $1/\log n$ from the two largest $n$. The table is an
illustration and a check of the formula; no proof depends on it, except that the nine
cyclotomic values used in the proof of Theorem~\ref{qr:thm:C} were computed separately
with certified class groups, as described there.

\begin{table}[ht]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\caption{Values of $c_K$ for CM fields. $r$: number of primes of $F$ ramified in $K$;
$w$: number of roots of unity. Enumerations are at $n=10^6$, except those marked
$\dagger$, at $n=10^5$; $\uparrow$ means that the values are still rising with $n$. A
dash means not computed.}\label{qr:tab:cK}
\begin{tabular}{@{}lrrrrllll@{}}
\toprule
field & deg & $d_F$ & $r$ & $w$ & enum & extrap & formula & $c_K/\ctri$\\
\midrule
$\Q(\sqrt{-3})$ & 2 & 1 & 1 & 6 & $0.7383$ & $0.690$ & $0.7045$ & $1.000$\\
$\Q(i)$ & 2 & 1 & 1 & 4 & $1.0140$ & $0.959$ & $0.9730$ & $1.381$\\
$\Q(\sqrt{-7})$ & 2 & 1 & 1 & 2 & $1.2560$ & $1.207$ & $1.2207$ & $1.733$\\
$\Q(\sqrt{-15})$, $h=2$ & 2 & 1 & 2 & 2 & $1.2696$ & $1.221$ & $1.2375$ & $1.757$\\
$\Q(\sqrt{-11})$ & 2 & 1 & 1 & 2 & -- & -- & $1.4302$ & $2.030$\\
$\Q(\sqrt{-5})$, $h=2$ & 2 & 1 & 2 & 2 & -- & -- & $1.5237$ & $2.163$\\
$\Q(\sqrt{-2})$ & 2 & 1 & 1 & 2 & -- & -- & $1.5717$ & $2.231$\\
$\Q(\sqrt{-23})$, $h=3$ & 2 & 1 & 1 & 2 & $1.9844$$\,\uparrow$ & $2.06$ & $2.5692$ & $3.647$\\
\midrule
$\Q(\zeta_{12})$ & 4 & 12 & 0 & 12 & $1.5617$ & $1.536$ & $1.5513$ & $2.202$\\
$\Q(\zeta_5)$ & 4 & 5 & 1 & 10 & $1.8183$ & $1.788$ & $1.8085$ & $2.567$\\
$\Q(\zeta_8)$ & 4 & 8 & 1 & 8 & $2.2218$ & $2.200$ & $2.2186$ & $3.149$\\
$\Q(\sqrt{-3},\sqrt{-2})$ & 4 & 24 & 0 & 6 & -- & -- & $2.2931$ & $3.255$\\
$\Q(\sqrt{-3},\sqrt{-11})$ & 4 & 33 & 0 & 6 & -- & -- & $2.319$ & $3.29$\\
$\Q(\sqrt{-3},\sqrt{-7})$ & 4 & 21 & 0 & 6 & $2.3586$ & $2.344$ & $2.3855$ & $3.386$\\
$\Q(\sqrt{-3},\sqrt{13})$, $h=2$ & 4 & 13 & 2 & 6 & $2.4962$ & $2.52$ & $2.5322$ & $3.594$\\
$\Q(\sqrt{-3},\sqrt5)$ & 4 & 5 & 1 & 6 & $2.5221$ & $2.516$ & $2.5347$ & $3.598$\\
$\Q(i,\sqrt{-7})$ & 4 & 28 & 0 & 4 & -- & -- & $2.6101$ & $3.705$\\
$\Q(i,\sqrt5)$ & 4 & 5 & 1 & 4 & $3.7902$ & $3.80$ & $3.8315$ & $5.438$\\
\midrule
$\Q(\zeta_9)$ & 6 & 81 & 1 & 18 & $4.146$$\,\dagger$ & $3.8$ to $4.4$ & $4.3154$ & $6.125$\\
$\Q(\zeta_7)$ & 6 & 49 & 1 & 14 & $5.016$$\,\dagger$ & $5.1$ to $5.8$ & $5.2566$ & $7.461$\\
$\Q(\zeta_7)^+(\sqrt{-3})$ & 6 & 49 & 1 & 6 & -- & -- & $10.62$ & $15.1$\\
cubic $d_F=148$ with $\sqrt{-3}$ & 6 & 148 & 1 & 6 & -- & -- & $12.14$ & $17.2$\\
\midrule
$\Q(\zeta_{15})$; $\Q(\zeta_{24})$ & 8 & 1125; 2304 & 0 & 30; 24 & -- & -- & $10.69$; $12.76$ & $15.2$; $18.1$\\
$\Q(\zeta_{20})$; $\Q(\zeta_{16})$ & 8 & 2000; 2048 & 0; 1 & 20; 16 & -- & -- & $13.97$; $18.80$ & $19.8$; $26.7$\\
\bottomrule
\end{tabular}
\end{table}

The two methods agree to between $0.2\%$ and $1.5\%$ at $n=10^6$ for the seven quartic
CM fields that were enumerated, including cases with $r=0$ and $r=2$, which test the
factor $2^{1-r}$. The quadratic rows show the known slow drift in $1/\log n$: the
triangular lattice has $0.7383$ at $n=10^6$ against the limit $\ctri=0.70449\ldots$\,.
A scan of the
$4496$ quartic CM fields $\Q\big(\sqrt{-(a\pm\sqrt{a^2-4b})/2}\big)$ with $1\le a\le40$
found no value below $c_{\Q(\zeta_{12})}=1.5513$, and among $3898$ sextic CM fields over
the totally real cubic fields with $d_F\le3000$ the smallest value is
$c_{\Q(\zeta_9)}=4.315$. This supports the following, which Theorem~\ref{qr:thm:C} does
not prove.

\begin{conjecture}\label{qr:conj:zeta12}
Among CM fields of degree at least $4$ the minimum of $c_K$ is
$c_{\Q(\zeta_{12})}=1.5513\ldots$\,.
\end{conjecture}

By the last bound of Theorem~\ref{qr:thm:C} the inequality $c_K\ge1.5513$ holds for all\subsection{Fields that are not CM}\label{nc:sec:kappa}

In this subsection $K$ is as in Section~\ref{nc:sub:setting}, of signature $(e,l,s)$ with
$k=l+s$, and $\kappa_K=2^l6^sm_K$ is the constant \eqref{nc:eq:mK}. Apart from
Lemma~\ref{nc:lem:hasse}(c), the subsection does not use Sections~\ref{nf:sec:local}
to \ref{nf:sec:differences}: it is a statement about
the number $\kappa_K$. It uses the classical theorems (CNF), (Ch), ($\Xi$), (Mk), (Kr)
and (N) of Section~\ref{nc:sub:cited}, Lemma~\ref{nc:lem:U1} and Lemma~\ref{nc:lem:hasse}(c).

\subsubsection*{Statement}

Recall $\Lambda=\pos(U^1)\subset\R^k$ from Lemma~\ref{nc:lem:U1}, the set $\Ram$ of the $r$
finite primes of $F$ that ramify in $K$, and $w_K=|\mu_K|$. Put
\[
  \mathrm{Reg}^1=2^s\covol(\Lambda),\qquad\Psi_F=\frac{\sqrt{|d_F|}}{\rho_F},\qquad
  t'(\fp)=\frac{\sqrt{N\fd_\fp}}{2\,(1-N\fp^{-1})}\quad(\fp\in\Ram),
\]
where $\fd_\fp$ is the $\fp$-part of the relative discriminant $\fd$, and
$\covol(\Lambda)=1$, $\mathrm{Reg}^1=1$ when $k=0$. If $u_1,\dots,u_k$ is a basis of $U^1$
modulo $\mu_K$ then $\mathrm{Reg}^1=|\det(n_\rho\log|\sigma_\rho u_i|)_{i,\rho}|$, with $\rho$
running over the places of $F$ that are not Euclidean; we call it the relative
regulator.

\begin{theorem}[Lower bound for $\kappa_K$]\label{nc:thm:kappa}
Let $K\subset\C$ be a number field that is stable under complex conjugation, not real
and not CM. Then
\[
   \kappa_K^2\ \ge\ 1.307 ,\qquad\text{so}\qquad\kappa_K>1.143 .
\]
More precisely:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $l\ge1$, then $m_K^2\ge0.1344\cdot2.4317^{\,e}\cdot0.15925^{\,s}$, and
$\kappa_K^2=4^l36^sm_K^2\ge0.1344\cdot2.4317^{\,e}\cdot4^{\,l}\cdot5.733^{\,s}\ge1.307$
\textup{(}Theorem~\ref{nc:thm:l1}\textup{)};
\item if $l=0$, then $s\ge1$ and $\kappa_K^2\ge1.533$
\textup{(}Theorem~\ref{nc:thm:l0}\textup{)}.
\end{enumerate}
\end{theorem}

For comparison, $\csq^2<0.94673$. The proof has three parts. Subsection~\ref{nc:sub:cnf} writes $m_K^2$, by the class
number formula, as a product of an explicit factor for each place of $F$, the quantity
$\Psi_F$ and the relative regulator, and bounds $\Psi_F$ from below
(Proposition~\ref{nc:prop:23}, Lemma~\ref{nc:lem:residue}). Section~\ref{nc:sub:packing} bounds
$\covol(\Lambda)$ from below by a packing argument in the group $K^1_\R$
(Theorem~\ref{nc:thm:packing}). Subsections~\ref{nc:sub:l0} and \ref{nc:sub:l1} combine the two, for
$l=0$ directly and for $l\ge1$ through Minkowski's theorem for the sublattice of units
that are positive at the Lorentzian places.

\subsubsection{The class number form of \texorpdfstring{$m_K$}{mK}}\label{nc:sub:cnf}

\begin{lemma}[Regulators]\label{nc:lem:reg}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mu_K\subseteq U^1$ and $\cO_F^\times\cap U^1=\{\pm1\}$. The group
$\cO_F^\times U^1$ is the kernel of the homomorphism
$\cO_K^\times\to\cO_F^\times/(\cO_F^\times)^2$, $v\mapsto N(v)(\cO_F^\times)^2$; so its index
\[
  \iota:=[\cO_K^\times:\cO_F^\times U^1]=[N(\cO_K^\times):(\cO_F^\times)^2]
\]
is finite and divides $[\cO_F^\times:(\cO_F^\times)^2]=2^{e+k}$.
\item $\displaystyle\frac{R_K}{R_F}=\frac{2^{\,e+k-1}\,\mathrm{Reg}^1}{\iota}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For a root of unity $\zeta\in K$, $\zeta\,\tau\zeta=|\zeta|^2=1$, because $\tau$ is the
restriction of complex conjugation. If $\eta\in\cO_F^\times\cap U^1$ then
$\eta^2=\eta\,\tau\eta=1$. If $N(v)=\eta^2$ with $\eta\in\cO_F^\times$, then
$v/\eta\in U^1$; conversely $N(\eta u)=\eta^2$ for $u\in U^1$. So the kernel is
$\cO_F^\times U^1$, and the image is $N(\cO_K^\times)/(\cO_F^\times)^2$; note
$(\cO_F^\times)^2=N(\cO_F^\times)\subseteq N(\cO_K^\times)$. By Dirichlet's theorem
$\cO_F^\times\cong\{\pm1\}\times\Z^{e+k-1}$, so $[\cO_F^\times:(\cO_F^\times)^2]=2^{e+k}$.

(b) Let $\eta_1,\dots,\eta_{e+k-1}$ be a basis of $\cO_F^\times$ modulo $\{\pm1\}$ and
$u_1,\dots,u_k$ a basis of $U^1$ modulo $\mu_K$ (Lemma~\ref{nc:lem:U1}(a)). Their classes
generate $\cO_F^\times U^1/\mu_K$, and they are independent: if
$\prod\eta_j^{a_j}\prod u_i^{b_i}\in\mu_K$, the norm gives $\prod\eta_j^{2a_j}=1$, so all
$a_j=0$, and then all $b_i=0$. Their number is $e+2k-1$, the rank of $\cO_K^\times$. As
$\mu_K\subseteq\cO_F^\times U^1$, the index of $\cO_F^\times U^1/\mu_K$ in
$\cO_K^\times/\mu_K$ is $\iota$, and therefore
\[
   \iota\,R_K=|\det\mathsf M|,
\]
where $\mathsf M$ is the square matrix of size $e+2k-1$ with rows indexed by
$\eta_1,\dots,\eta_{e+k-1},u_1,\dots,u_k$, columns indexed by the places $\sigma$ of $K$
other than $\sigma_{\rho_1}$ ($\rho_1$ the Euclidean place of Section~\ref{nc:sub:setting}),
and entries $n_\sigma\log|\sigma(\cdot)|$. Write $\ell_\rho(\eta)=\log|\rho(\eta)|$ and
$a_\rho(u)=\log|\sigma_\rho(u)|$. The entries are as follows.
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item At a Euclidean place $\rho\ne\rho_1$ (one column, $n_\sigma=2$): $2\ell_\rho(\eta_j)$
in the row of $\eta_j$, and $0$ in the row of $u_i$, since $|\sigma_\rho u_i|=1$.
\item At a place $\rho$ that is not Euclidean (two columns $\sigma_\rho$, $\sigma'_\rho$,
with $n_\sigma=n_\rho$): $(n_\rho\ell_\rho(\eta_j),\,n_\rho\ell_\rho(\eta_j))$ in the row of
$\eta_j$, and $(n_\rho a_\rho(u_i),\,-n_\rho a_\rho(u_i))$ in the row of $u_i$, since
$\sigma'_\rho(u_i)=\sigma_\rho(u_i)^{-1}$.
\end{itemize}
For each $\rho$ that is not Euclidean, add the column $\sigma'_\rho$ to the column
$\sigma_\rho$, and then subtract half of the new column $\sigma_\rho$ from the column
$\sigma'_\rho$. The determinant does not change. The new columns are
$(2n_\rho\ell_\rho(\eta_j),\,0)$ in the row of $\eta_j$ and $(0,\,-n_\rho a_\rho(u_i))$ in
the row of $u_i$. After reordering the columns the matrix is block diagonal. The first
block has rows $\eta_j$ and one column for each place $\rho\ne\rho_1$ of $F$, with
entries $2n_\rho\ell_\rho(\eta_j)$; it is twice the regulator matrix of $F$ with the
place $\rho_1$ omitted, so its determinant is $\pm2^{e+k-1}R_F$. The second block has
rows $u_i$ and one column for each $\rho$ that is not Euclidean, with entries
$-n_\rho a_\rho(u_i)$; its determinant is $\pm\mathrm{Reg}^1$, because
$|\det(a_\rho(u_i))|=\covol(\Lambda)$ and there are $s$ columns with $n_\rho=2$. Hence
$\iota R_K=2^{e+k-1}R_F\,\mathrm{Reg}^1$.
\end{proof}

\begin{lemma}[Class numbers]\label{nc:lem:chev}
Given \textup{(Ch)}: $\displaystyle\frac{h_K}{h_F}\ \ge\ \iota\,2^{\,r-1-k}$.
\end{lemma}

\begin{proof}
The places of $F$ that ramify in $K$ are the $r$ primes of $\Ram$ and the $e$ Euclidean
places; so $t=r+e$ in (Ch). Since $N(\cO_K^\times)\subseteq\cO_F^\times\cap N(K^\times)$,
Lemma~\ref{nc:lem:reg}(a) gives
\[
  [\cO_F^\times:\cO_F^\times\cap N(K^\times)]\ \le\ [\cO_F^\times:N(\cO_K^\times)]
  =\frac{[\cO_F^\times:(\cO_F^\times)^2]}{[N(\cO_K^\times):(\cO_F^\times)^2]}
  =\frac{2^{e+k}}{\iota}.
\]
So $h_K\ge|\mathrm{Cl}_K^\tau|\ge h_F\,2^{r+e-1}\,\iota\,2^{-e-k}$.
\end{proof}

\begin{proposition}[The class number form of $m_K$]\label{nc:prop:23}
Given \textup{(CNF)}, with $A=4^{1-r}E\sqrt{N\fd}\,h_K/h_F$:
\begin{equation}\label{nc:eq:cnf1}
  m_K^2=\frac{1}{\pi\,w_K}\Bigl(\frac8\pi\Bigr)^e\pi^{-s}\ \frac A\iota\ \Psi_F\,
  \mathrm{Reg}^1 .
\end{equation}
Given also \textup{(Ch)}:
\begin{equation}\label{nc:eq:23}
  m_K^2\ \ge\ \frac{2}{\pi\,w_K}\Bigl(\frac8\pi\Bigr)^e2^{-l}(2\pi)^{-s}
  \prod_{\fp\in\Ram}t'(\fp)\ \cdot\ \Psi_F\,\mathrm{Reg}^1 ,
\end{equation}
and $t'(\fp)\ge\frac34\sqrt3>1.299$ for every $\fp\in\Ram$.
\end{proposition}

\begin{proof}
By \eqref{nc:eq:mK} and $L(1,\chi)=\rho_K/\rho_F$,
\[
  m_K^2=\frac{4^{1-r}E}{\pi}\cdot\frac{\rho_K}{\rho_F^2}\cdot
  \Bigl(\frac2\pi\Bigr)^{2e}4^{-l}(2\pi)^{-2s}\,|d_F|\,N\fd .
\]
$K$ has $2l$ real and $e+2s$ complex places and $\sqrt{|d_K|}=|d_F|\sqrt{N\fd}$; $F$ has
$e+l$ real and $s$ complex places and two roots of unity. So by (CNF)
\[
  \rho_K\,|d_F|\,N\fd=\frac{2^{2l}(2\pi)^{e+2s}h_KR_K\sqrt{N\fd}}{w_K},\qquad
  \frac1{\rho_F^2}=\frac{\Psi_F}{\rho_F\sqrt{|d_F|}}
  =\frac{2\,\Psi_F}{2^{e+l}(2\pi)^s\,h_FR_F}.
\]
Multiplying, and collecting the powers
\[
 \bigl(\tfrac2\pi\bigr)^{2e}(2\pi)^e2^{-e}=\bigl(\tfrac4\pi\bigr)^e,\qquad
 4^{-l}2^{2l}2^{-l}=2^{-l},\qquad(2\pi)^{-2s}(2\pi)^{2s}(2\pi)^{-s}=(2\pi)^{-s},
\]
we get
\[
  m_K^2=\frac{2}{\pi\,w_K}\Bigl(\frac4\pi\Bigr)^e2^{-l}(2\pi)^{-s}\cdot
  4^{1-r}E\sqrt{N\fd}\,\frac{h_K}{h_F}\cdot\Psi_F\cdot\frac{R_K}{R_F}.
\]
Insert $R_K/R_F=2^{e+l+s-1}\mathrm{Reg}^1/\iota$ (Lemma~\ref{nc:lem:reg}(b)); this gives
\eqref{nc:eq:cnf1}. For \eqref{nc:eq:23}: every prime of $\Ram$ divides $\fd$ and no other
prime does (Dedekind's discriminant theorem), so $N\fd=\prod_{\fp\in\Ram}N\fd_\fp$; the
inert factors of $E$ are at least $1$; and $h_K/h_F\ge\iota\,2^{r-1-l-s}$
(Lemma~\ref{nc:lem:chev}). Hence
\[
  \frac A\iota\ \ge\ 4^{1-r}\,2^{\,r-1-l-s}\prod_{\fp\in\Ram}
  \frac{\sqrt{N\fd_\fp}}{1-N\fp^{-1}}=2^{1-l-s}\prod_{\fp\in\Ram}t'(\fp),
\]
and $\frac1{\pi w_K}(\frac8\pi)^e\pi^{-s}\,2^{1-l-s}=\frac2{\pi w_K}(\frac8\pi)^e2^{-l}(2\pi)^{-s}$.
Finally, for $\fp\in\Ram$ let $q=N\fp$, a prime power; $N\fd_\fp\ge q$, so
$t'(\fp)\ge f(q):=q^{3/2}/(2(q-1))$. The function $f$ increases for $q\ge3$
(the sign of $f'$ is that of $q-3$), $f(2)=\sqrt2$ and $f(3)=\frac34\sqrt3=1.29903\ldots$
\end{proof}

The index $\iota$ has cancelled in \eqref{nc:eq:23}. The budget per
place of $F$ in \eqref{nc:eq:23} is $\frac8\pi$ at Euclidean, $\frac12$ at Lorentzian and
$\frac1{2\pi}$ at complex places, against $\Psi_F\,\mathrm{Reg}^1$.

\begin{lemma}[Residue bound]\label{nc:lem:residue}
Given \textup{($\Xi$)}: for every number field $k_0$ with $r_1$ real and $r_2$ complex
places,
\[
  \rho_{k_0}\ \le\ \frac{2\sqrt{|d_{k_0}|}\ \zeta_{k_0}(2)}{\pi^{r_1}(2\pi)^{r_2}},
  \qquad\text{hence}\qquad
  \frac{\sqrt{|d_{k_0}|}}{\rho_{k_0}}\ \ge\ \frac12\Bigl(\frac6\pi\Bigr)^{r_1}
  \Bigl(\frac{72}{\pi^3}\Bigr)^{r_2}.
\]
In particular $\Psi_F\ge\frac12(6/\pi)^{e+l}(72/\pi^3)^{s}$.
\end{lemma}

\begin{proof}
Since $\pi^{-1/2}\Gamma(\frac12)=1$ and $\lim_{\sigma\to1}(\sigma-1)\zeta_{k_0}(\sigma)=
\rho_{k_0}$, and since $\Gamma(1)=\Gamma(2)=1$,
\[
  \xi_{k_0}(1)=\sqrt{|d_{k_0}|}\,(2\pi)^{-r_2}\rho_{k_0},\qquad
  \xi_{k_0}(2)=2\,|d_{k_0}|\,\pi^{-r_1}(2\pi)^{-2r_2}\zeta_{k_0}(2).
\]
The first inequality is $\xi_{k_0}(1)\le\xi_{k_0}(2)$. For the second,
$\zeta_{k_0}(2)\le\zeta(2)^{r_1+2r_2}$: in the Euler product the primes $\fp$ above a
rational prime $p$ have $N\fp=p^{f_\fp}$ with $\sum_\fp f_\fp\le r_1+2r_2$, and
$(1-p^{-2f})^{-1}\le(1-p^{-2})^{-f}$. With $\zeta(2)=\pi^2/6$,
\[
  \frac{\sqrt{|d_{k_0}|}}{\rho_{k_0}}\ \ge\ \frac{\pi^{r_1}(2\pi)^{r_2}}2
  \Bigl(\frac6{\pi^2}\Bigr)^{r_1+2r_2}
  =\frac12\Bigl(\frac6\pi\Bigr)^{r_1}\Bigl(\frac{72}{\pi^3}\Bigr)^{r_2}.\qedhere
\]
\end{proof}

No bound for the discriminant and no bound for an $L$-value enters. In the fields that
were tested the lemma loses a factor of at least $2.49$, and much more in large degree
(Section~\ref{nf:sec:numerics}); this loss and the loss in Theorem~\ref{nc:thm:packing} are
the reasons why Theorem~\ref{nc:thm:kappa} is far from the truth.

\subsubsection{Packing units of relative norm one}\label{nc:sub:packing}

We work in the group $K^1_\R=\{w\in\KR:\bN(w)=1\}$ of Lemma~\ref{nc:lem:U1}(b). A point
$w\in K^1_\R$ is determined by its coordinates $w_\rho:=w_{\sigma_\rho}$, one for each
place $\rho$ of $F$: $w_\rho\in S^1$ at a Euclidean place, $w_\rho\in\R^\times$ at a
Lorentzian place, $w_\rho\in\C^\times$ at a complex place, and
$w_{\sigma'_\rho}=w_\rho^{-1}$ at the places that are not Euclidean. We write
\[
  w_\rho=e^{i\theta_\rho}\ (\text{Euclidean}),\qquad w_\rho=\pm e^{a_\rho}\
  (\text{Lorentzian}),\qquad w_\rho=e^{a_\rho+i\varphi_\rho}\ (\text{complex}),
\]
so that $\pos(w)=(a_\rho)_\rho$, and we use the Haar measure
$\mathsf h=\prod_\rho\mathsf h_\rho$ on $K^1_\R$ with factors $d\theta/2\pi$ on $S^1$,
$da$ on each of the two components of $\R^\times$, and $da\,d\varphi$ on $\C^\times$.
The group $U^1$ is embedded in $K^1_\R$ by $u\mapsto(\sigma_\rho(u))_\rho$; this is the
restriction of $K\subset\KR$, because $\sigma'_\rho(u)=\sigma_\rho(u)^{-1}$ for $u\in U^1$.

\begin{lemma}[Volume]\label{nc:lem:vol}
Let $V\subseteq K^1_\R$ be a measurable set such that the sets $uV$, $u\in U^1$, are
pairwise disjoint. Then
\[
   \mathsf h(V)\ \le\ \frac{2^l(2\pi)^s\covol(\Lambda)}{w_K}.
\]
\end{lemma}

\begin{proof}
The homomorphism $\pos\colon K^1_\R\to\R^k$ is onto, and the image of $\mathsf h$ under
$\pos$ is $2^l(2\pi)^s$ times Lebesgue measure (the circles at the Euclidean places have
mass $1$; at a Lorentzian place there are two components; at a complex place
$\int_0^{2\pi}d\varphi=2\pi$). By Lemma~\ref{nc:lem:U1}(a), $\pos(U^1)=\Lambda$ and the kernel
of $\pos$ on $U^1$ is $\mu_K$. Let $P$ be a fundamental parallelepiped of $\Lambda$ and
$\tilde P=\pos^{-1}(P)$, so $\mathsf h(\tilde P)=2^l(2\pi)^s\covol(\Lambda)$. For
$u\in U^1$, $u^{-1}\tilde P=\pos^{-1}(P-\pos(u))$, and the sets $P+\lambda$,
$\lambda\in\Lambda$, tile $\R^k$; so
\[
  \sum_{u\in U^1}\mathsf h(uV\cap\tilde P)=\sum_{u\in U^1}\mathsf h\bigl(V\cap
  \pos^{-1}(P-\pos(u))\bigr)=w_K\sum_{\lambda\in\Lambda}\mathsf h\bigl(V\cap
  \pos^{-1}(P+\lambda)\bigr)=w_K\,\mathsf h(V).
\]
The left side is at most $\mathsf h(\tilde P)$, because the sets $uV$ are disjoint.
\end{proof}

\begin{lemma}[Avoidance]\label{nc:lem:avoid}
For $w\in K^1_\R$ let
\[
  \Phi(w)=\prod_{\rho\ \mathrm{Euclidean}}|w_\rho-1|\
  \prod_{\rho\ \mathrm{Lorentzian}}\frac{|w_\rho-1|}{|w_\rho|^{1/2}}\
  \prod_{\rho\ \mathrm{complex}}\frac{|w_\rho-1|^2}{|w_\rho|}.
\]
In the coordinates above the three kinds of factors are $2|\sin(\theta_\rho/2)|$;
$2\sinh(|a_\rho|/2)$ if $w_\rho>0$ and $2\cosh(a_\rho/2)$ if $w_\rho<0$; and
$2\cosh a_\rho-2\cos\varphi_\rho$. For every $u\in U^1$ with $u\ne1$,
\[
   \Phi(u)^2=\bigl|N_{F/\Q}\bigl((u-1)(u^{-1}-1)\bigr)\bigr|\in\Z_{\ge1},
   \qquad\text{so}\qquad\Phi(u)\ge1 .
\]
\end{lemma}

\begin{proof}
Let $x=(u-1)(u^{-1}-1)=2-(u+\tau u)$, using $u^{-1}=\tau u$. It is an algebraic integer
fixed by $\tau$, so $x\in\cO_F$; and $x\ne0$ because $u\ne1$. Hence $|N_{F/\Q}(x)|$ is a
positive integer, and $|N_{F/\Q}(x)|=\prod_\rho|\rho(x)|^{n_\rho}$. For each $\rho$, with
$\mu=\sigma_\rho(u)$: $\rho(x)=\sigma_\rho(x)=(\mu-1)(\mu^{-1}-1)$, so
$|\rho(x)|=|\mu-1|^2/|\mu|$. At a Euclidean place $|\mu|=1$. A complex place has
$n_\rho=2$. So $|N_{F/\Q}(x)|=\Phi(u)^2$. The formulas in coordinates:
$|e^{i\theta}-1|=2|\sin(\theta/2)|$;
$|\pm e^{a}-1|\,e^{-a/2}=|e^{a/2}\mp e^{-a/2}|$; and
$|e^{a+i\varphi}-1|^2e^{-a}=e^{a}+e^{-a}-2\cos\varphi$.
\end{proof}

Equality $\Phi(u)=1$ occurs: $u=\zeta_6$ has $|\sigma(u)-1|=1$ for every embedding. The
lemma says that a unit $u\in U^1$ whose absolute value is close to $1$ at a complex
place must have an argument far from $0$ there, or be far from $1$ at another place.
Lower bounds for the height of $u$ alone cannot see this, and the arguments also absorb
the roots of unity; this is why $w_K$ appears on the right side of the next theorem.

\begin{theorem}[Packing bound]\label{nc:thm:packing}
Let $\alpha\in(0,\frac\pi2]$, $c>0$ and $b\in(0,\frac\pi2)$ be such that
\[
   (2\sin\alpha)^e\,\bigl(2\sinh\tfrac c2\bigr)^l\,(2\sinh b)^{2s}\ \le\ 1 .
\]
Then
\[
   \covol(\Lambda)\ \ge\ w_K\Bigl(\frac\alpha\pi\Bigr)^e\Bigl(\frac c2\Bigr)^l
   \Bigl(\frac{b^2}2\Bigr)^s .
\]
\end{theorem}

\begin{proof}
Let $0<\alpha'<\alpha$, $0<c'<c$, $0<b'<b$, and let $V\subset K^1_\R$ be the set of $w$
with
\begin{align*}
  &w_\rho=e^{i\theta},\ |\theta|\le\alpha'&&\text{at the Euclidean places;}\\
  &w_\rho=e^{a},\ |a|\le\tfrac{c'}2&&\text{at the Lorentzian places;}\\
  &w_\rho=e^{a+i\varphi},\ a^2+\varphi^2\le b'^2&&\text{at the complex places.}
\end{align*}
Since $\alpha'<\pi$ and $b'<\pi$, the parametrisations are injective, and
\[
   \mathsf h(V)=\Bigl(\frac{\alpha'}\pi\Bigr)^e c'^{\,l}\,(\pi b'^2)^s .
\]
Let $v,v'\in V$ and $\gamma=v\,v'^{-1}$. At a Euclidean place $\gamma_\rho=e^{i\theta}$
with $|\theta|\le2\alpha'\le\pi$, so $|\gamma_\rho-1|=2\sin(|\theta|/2)\le2\sin\alpha'$.
At a Lorentzian place $\gamma_\rho=e^{a}>0$ with $|a|\le c'$, and the factor of
$\Phi(\gamma)$ is $2\sinh(|a|/2)\le2\sinh(c'/2)$. At a complex place
$\gamma_\rho=e^{a+i\varphi}$ with $a^2+\varphi^2\le4b'^2$, and
\begin{align*}
  2\cosh a-2\cos\varphi&=2\sum_{n\ge1}\frac{a^{2n}-(-1)^n\varphi^{2n}}{(2n)!}\le
  2\sum_{n\ge1}\frac{(a^2+\varphi^2)^n}{(2n)!}\\
  &=2\cosh\sqrt{a^2+\varphi^2}-2\ \le\ 2\cosh2b'-2=(2\sinh b')^2 .
\end{align*}
Since $e\ge1$ and $\sin\alpha'<\sin\alpha$,
\[
  \Phi(\gamma)\le(2\sin\alpha')^e\bigl(2\sinh\tfrac{c'}2\bigr)^l(2\sinh b')^{2s}
  <(2\sin\alpha)^e\bigl(2\sinh\tfrac c2\bigr)^l(2\sinh b)^{2s}\le1 .
\]
By Lemma~\ref{nc:lem:avoid} no element $\gamma\ne1$ of $U^1$ is of the form $v\,v'^{-1}$
with $v,v'\in V$; that is, the sets $uV$, $u\in U^1$, are pairwise disjoint. By
Lemma~\ref{nc:lem:vol},
\[
  \Bigl(\frac{\alpha'}\pi\Bigr)^e c'^{\,l}\,(\pi b'^2)^s\le
  \frac{2^l(2\pi)^s\covol(\Lambda)}{w_K}.
\]
Let $\alpha'\to\alpha$, $c'\to c$, $b'\to b$.
\end{proof}

\begin{remark}\label{nc:rem:packing}
(1) For a CM field ($l=s=0$, $\covol(\Lambda)=1$) the theorem with $\alpha=\pi/6$ says
$w_K\le6^e$, with equality for $\Q(\sqrt{-3})$. (2) The proof uses only (Kr), through
Lemma~\ref{nc:lem:U1}, and the fact that the norm of a nonzero algebraic integer has
absolute value at least $1$. It does not use a lower bound for a Mahler measure. A
bound for the shortest vector of $\Lambda$ would not suffice: at a complex place nothing
forces $|\sigma_\rho u|\ne1$. (3) The set $V$ is a product; no attempt was made to
optimise its shape.
\end{remark}

\subsubsection{Fields without Lorentzian places}\label{nc:sub:l0}

\begin{lemma}\label{nc:lem:oddram}
Given \textup{(N)}: if $e$ is odd, then $\Ram\ne\emptyset$, and so
$\prod_{\fp\in\Ram}t'(\fp)>1.299$.
\end{lemma}

\begin{proof}
If $\Ram=\emptyset$ then $e$ is even by Lemma~\ref{nc:lem:hasse}(c). The bound for $t'$ is
in Proposition~\ref{nc:prop:23}.
\end{proof}

\begin{theorem}[$l=0$]\label{nc:thm:l0}
Let $l=0$ and $s\ge1$, and put $b=\operatorname{arsinh}\bigl(2^{-1-e/(2s)}\bigr)$. Given
\textup{(CNF)}, \textup{(Ch)}, \textup{($\Xi$)}, \textup{(Kr)} and \textup{(N)}:
\begin{gather*}
  \kappa_K^2=36^s\,m_K^2\ \ge\ \prod_{\fp\in\Ram}t'(\fp)\cdot B_0(e,s),\\
  B_0(e,s):=\frac1\pi\Bigl(\frac{24}{\pi^2}\Bigr)^e\Bigl(\frac{1296\,b^2}{\pi^4}\Bigr)^s
  \ \ge\ \frac1\pi\,(1.2158)^e\,(3.0808)^s ,
\end{gather*}
and $\prod_{\fp\in\Ram}t'(\fp)\cdot B_0(e,s)\ge1.533$ for all $e\ge1$, $s\ge1$. Moreover
$B_0(e,s)\ge3.67$ when $s\ge2$.
\end{theorem}

\begin{proof}
By \eqref{nc:eq:23} with $l=0$, Lemma~\ref{nc:lem:residue} for $F$ ($r_1=e$, $r_2=s$) and
$\mathrm{Reg}^1=2^s\covol(\Lambda)$,
\[
  m_K^2\ \ge\ \frac{2}{\pi w_K}\Bigl(\frac8\pi\Bigr)^e(2\pi)^{-s}\prod t'(\fp)\cdot
  \frac12\Bigl(\frac6\pi\Bigr)^e\Bigl(\frac{72}{\pi^3}\Bigr)^s\cdot2^s\covol(\Lambda)
  =\frac{\prod t'(\fp)}{\pi\,w_K}\Bigl(\frac{48}{\pi^2}\Bigr)^e
  \Bigl(\frac{72}{\pi^4}\Bigr)^s\covol(\Lambda).
\]
Apply Theorem~\ref{nc:thm:packing} with $\alpha=\frac\pi2$ and the given $b$. Its
hypothesis holds: $2\sinh b=2^{-e/(2s)}$, so
$(2\sin\alpha)^e(2\sinh b)^{2s}=2^e2^{-e}=1$, and
$b\le\operatorname{arsinh}\frac12<0.49<\frac\pi2$. It gives
$\covol(\Lambda)\ge w_K\,2^{-e}(b^2/2)^s$; the factor $w_K$ cancels, and
\[
  m_K^2\ \ge\ \frac{\prod t'(\fp)}{\pi}\Bigl(\frac{24}{\pi^2}\Bigr)^e
  \Bigl(\frac{36\,b^2}{\pi^4}\Bigr)^s .
\]
Multiplying by $36^s$ gives the first inequality.

\emph{The closed form.} The function $\operatorname{arsinh}$ is concave on $[0,\infty)$
and vanishes at $0$, so $\operatorname{arsinh}y\ge2\operatorname{arsinh}(\frac12)\,y$ for
$0\le y\le\frac12$; and $2\operatorname{arsinh}\frac12=2\log\frac{1+\sqrt5}2=0.962423\ldots$,
whose square is $0.926259\ldots$ So $b^2\ge0.92625\cdot2^{-2-e/s}$ and
\[
  B_0(e,s)\ \ge\ \frac1\pi\Bigl(\frac{24}{\pi^2}\Bigr)^e2^{-e}
  \Bigl(\frac{1296\cdot0.92625}{4\pi^4}\Bigr)^s\ \ge\ \frac1\pi(1.2158)^e(3.0808)^s,
\]
since $12/\pi^2=1.215854\ldots$ and $1296\cdot0.92625/(4\pi^4)=3.08087\ldots$

\emph{The minimum.} The closed form increases with $e$ and with $s$. If $e\ge3$ or
$s\ge2$ it is at least
$\frac1\pi\min(1.2158^3\cdot3.0808,\ 1.2158\cdot3.0808^2)=\min(1.7623\ldots,3.673\ldots)$,
so $B_0(e,s)\ge1.762$; and if $s\ge2$ it is at least
$\frac1\pi1.2158\cdot3.0808^2\ge3.67$. Two pairs remain. For $(e,s)=(2,1)$:
$b=\operatorname{arsinh}\frac14=\log\frac{1+\sqrt{17}}4=0.247466\ldots$ and
$B_0(2,1)=\frac1\pi\cdot\frac{576}{\pi^4}\cdot\frac{1296\,b^2}{\pi^4}=1.53359\ldots$ For
$(e,s)=(1,1)$: $b=\operatorname{arsinh}(2^{-3/2})=\frac12\log2$ and
$B_0(1,1)=7776(\log2)^2/\pi^7=1.23696\ldots$; here $e$ is odd, so
$\prod t'(\fp)>1.299$ by Lemma~\ref{nc:lem:oddram}, and the product is at least
$1.299\cdot1.2369>1.606$. As $\prod t'(\fp)\ge1$ in all cases, the product
$\prod t'(\fp)\cdot B_0(e,s)$ is at least $\min(1.762,\,1.533,\,1.606)=1.533$.
\end{proof}

The exponents show how the bound arises: a Euclidean place costs the factor $2$ in the
constraint of Theorem~\ref{nc:thm:packing} and returns $48/\pi^2$ in \eqref{nc:eq:23} and
Lemma~\ref{nc:lem:residue}, net $24/\pi^2\cdot\frac12>1.2158$; a complex place returns
$36\cdot\frac{72}{\pi^4}\cdot\frac{b^2}2$ with $b$ close to $2^{-1-e/(2s)}$. The factor
$36^s$ comes from the sharp constant: for $m_K$ itself the argument gives only
$m_K^2\ge\frac1\pi(1.2158)^e(0.0855)^s$, which is not enough.

\subsubsection{Fields with a Lorentzian place}\label{nc:sub:l1}

Let $l\ge1$. Then $K$ has a real embedding, so $\mu_K=\{\pm1\}$ and $w_K=2$. Let
\[
  U^1_+=\{u\in U^1:\ \sigma_\rho(u)>0\ \text{at every Lorentzian place }\rho\},\qquad
  \Lambda_+=\pos(U^1_+)\subseteq\Lambda .
\]

\begin{lemma}\label{nc:lem:plus}
Let $l\ge1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $[\Lambda:\Lambda_+]\le2^{\,l-1}$.
\item For $u\in U^1_+$, $u\ne1$, with $a_\rho=\log|\sigma_\rho u|$:
\[
  \prod_{\rho\ \mathrm{Lorentzian}}2\sinh\frac{|a_\rho|}2\
  \prod_{\rho\ \mathrm{complex}}\Bigl(2\cosh\frac{a_\rho}2\Bigr)^2\ \ge\ 2^{-e}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The map $U^1\to\{\pm1\}^l$, $u\mapsto(\sgn\sigma_\rho(u))_\rho$, has kernel $U^1_+$, so
$[U^1:U^1_+]\le2^l$. The kernel of $\pos$ on $U^1$ is $\{\pm1\}$, and $-1\notin U^1_+$
because $l\ge1$. So $\Lambda/\Lambda_+\cong U^1/(\{\pm1\}\cdot U^1_+)$ has order
$[U^1:U^1_+]/2\le2^{l-1}$. (b) By Lemma~\ref{nc:lem:avoid}, $\Phi(u)\ge1$. The Euclidean
factors of $\Phi(u)$ are at most $2$; the Lorentzian factors are $2\sinh(|a_\rho|/2)$,
because $\sigma_\rho(u)>0$; and a complex factor is
$2\cosh a_\rho-2\cos\varphi_\rho\le2\cosh a_\rho+2=(2\cosh\frac{a_\rho}2)^2$.
\end{proof}

\begin{theorem}[$l\ge1$]\label{nc:thm:l1}
Let $l\ge1$. Given \textup{(CNF)}, \textup{(Ch)}, \textup{($\Xi$)}, \textup{(Kr)} and
\textup{(Mk)}: for every $c>0$,
\begin{equation}\label{nc:eq:B2}
  m_K^2\ \ge\ \frac1{\pi}\Bigl(\frac{48}{\pi^2}\Bigr)^e\Bigl(\frac3\pi\Bigr)^l
  \Bigl(\frac{72\,c}{\pi^4}\Bigr)^s\ \frac{1}{l!}
  \Bigl(l\operatorname{arsinh}\Bigl(\tfrac12\bigl(2^{-e}(2\cosh\tfrac c2)^{-2s}\bigr)^{1/l}
  \Bigr)\Bigr)^{l},
\end{equation}
and consequently
\begin{gather*}
  m_K^2\ \ge\ 0.1344\cdot(2.4317)^e\cdot(0.15925)^s,\\
  \kappa_K^2=4^l36^sm_K^2\ \ge\ 0.1344\cdot(2.4317)^e\cdot4^{\,l}\cdot(5.733)^s\ \ge\ 1.307 .
\end{gather*}
\end{theorem}

\begin{proof}
\emph{A bound for $\covol(\Lambda_+)$.} Let $c>0$, $S>0$, and
\[
  \fB=\Bigl\{(a_\rho)\in\R^{k}:\ \sum_{\rho\ \mathrm{Lorentzian}}|a_\rho|\le S,\quad
  |a_\rho|\le c\ \ (\rho\ \text{complex})\Bigr\},
\]
a compact convex set, symmetric about $0$, of volume $\frac{(2S)^l}{l!}(2c)^s$. On $\fB$,
\[
  \prod_{\rho\ \mathrm{Lorentzian}}2\sinh\frac{|a_\rho|}2\ \le\
  \Bigl(2\sinh\frac S{2l}\Bigr)^l ,\qquad
  \Bigl(2\cosh\frac{a_\rho}2\Bigr)^2\le\Bigl(2\cosh\frac c2\Bigr)^2\ \
  (\rho\ \text{complex}):
\]
the first because $\log\sinh$ is concave and increasing on $(0,\infty)$ (its second
derivative is $-1/\sinh^2$), so that
$\sum_\rho\log\sinh\frac{|a_\rho|}2\le l\log\sinh\frac{\sum_\rho|a_\rho|}{2l}$ when all
$a_\rho\ne0$, and the product vanishes otherwise. Suppose that
\begin{equation}\label{nc:eq:Scond}
  \Bigl(2\sinh\frac S{2l}\Bigr)^l\Bigl(2\cosh\frac c2\Bigr)^{2s}<2^{-e}.
\end{equation}
A nonzero point of $\Lambda_+$ is $\pos(u)$ with $u\in U^1_+$, $u\ne1$; by
Lemma~\ref{nc:lem:plus}(b) it does not lie in $\fB$. So $\fB$ contains no nonzero point of
$\Lambda_+$, and by (Mk) $\vol\fB<2^{k}\covol(\Lambda_+)$, that is
$\covol(\Lambda_+)>S^lc^s/l!$. The supremum of the $S$ that satisfy \eqref{nc:eq:Scond} is
\[
  S_0=2l\operatorname{arsinh}X,\qquad
  X=\tfrac12\bigl(2^{-e}(2\cosh\tfrac c2)^{-2s}\bigr)^{1/l}\ \le\ \tfrac12 .
\]
Hence $\covol(\Lambda_+)\ge S_0^{\,l}c^s/l!$, and by Lemma~\ref{nc:lem:plus}(a)
\[
  \mathrm{Reg}^1=2^s\covol(\Lambda)\ \ge\ 2^s\,2^{1-l}\,\frac{S_0^{\,l}c^s}{l!}
  =\frac{2\,(2c)^s}{l!}\bigl(l\operatorname{arsinh}X\bigr)^l .
\]

\emph{Insertion.} By \eqref{nc:eq:23} with $w_K=2$ and $\prod t'(\fp)\ge1$, and
Lemma~\ref{nc:lem:residue} for $F$ ($r_1=e+l$, $r_2=s$),
\[
  m_K^2\ \ge\ \frac1\pi\Bigl(\frac8\pi\Bigr)^e2^{-l}(2\pi)^{-s}\cdot\frac12
  \Bigl(\frac6\pi\Bigr)^{e+l}\Bigl(\frac{72}{\pi^3}\Bigr)^s\cdot\mathrm{Reg}^1
  =\frac1{2\pi}\Bigl(\frac{48}{\pi^2}\Bigr)^e\Bigl(\frac3\pi\Bigr)^l
  \Bigl(\frac{36}{\pi^4}\Bigr)^s\mathrm{Reg}^1 ,
\]
and with the bound for $\mathrm{Reg}^1$ this is \eqref{nc:eq:B2}.

\emph{The closed form.} As in the proof of Theorem~\ref{nc:thm:l0},
$\operatorname{arsinh}X\ge0.9624\,X$ because $X\le\frac12$. So
$(l\operatorname{arsinh}X)^l\ge(0.4812\,l)^l\,2^{-e}(2\cosh\frac c2)^{-2s}$, and
\eqref{nc:eq:B2} gives
\[
  m_K^2\ \ge\ \frac1\pi\Bigl(\frac{24}{\pi^2}\Bigr)^e\cdot\frac{(0.4595\,l)^l}{l!}\cdot
  \Bigl(\frac{72\,c}{\pi^4(2\cosh\frac c2)^2}\Bigr)^s ,
\]
where $\frac3\pi\cdot0.4812=0.45951\ldots\ge0.4595$. The sequence
$v_l=(0.4595\,l)^l/l!$ has $v_{l+1}/v_l=0.4595\,(1+1/l)^l$, which is $0.919$ for $l=1$
and at least $0.4595\cdot\frac94>1$ for $l\ge2$; so its minimum is
$v_2=2\cdot0.4595^2=0.42228\ldots$, and $v_l/\pi\ge0.1344$. Further
$24/\pi^2=2.43170\ldots$ Choose $c=\frac32$: then $2\cosh\frac34=2.58936\ldots$ and
$72c/(\pi^4(2\cosh\frac c2)^2)=0.16536\ldots\ge0.15925$. This gives the bound for $m_K^2$.
(Any constant up
to $0.1653$ is proved; we keep $0.15925$.) Finally $36\cdot0.15925=5.733>1$, $l\ge1$ and $e\ge1$, so
$\kappa_K^2\ge0.1344\cdot2.4317\cdot4=1.30727\ldots$
\end{proof}

\begin{remark}\label{nc:rem:l1}
(1) For $s=0$ the bound of Theorem~\ref{nc:thm:l1} is $\kappa_K^2\ge0.1344\cdot2.4317^e\cdot4^l$.
For $m_K$ itself it gives $m_K\ge0.973$ only when $e\ge2.068\,s+2.20$. (2) Theorem~\ref{nc:thm:packing} can be used for $l\ge1$
as well, in place of Minkowski's theorem. With the choices that were tried it gives
$\kappa_K^2\ge1.09$ except in the signatures $(1,1,0)$ and $(2,1,0)$, where it gives
less than $\csq^2$ (a computed table, not a proof). This is why the two cases
are treated by different arguments.
\end{remark}

\subsubsection{Proof of Theorem~\ref{nc:thm:kappa}}

\begin{proof}[Proof of Theorem~\ref{nc:thm:kappa}]
A field that is not CM has $k=l+s\ge1$. If $l\ge1$, Theorem~\ref{nc:thm:l1} gives (a). If
$l=0$ then $s\ge1$, and Theorem~\ref{nc:thm:l0} gives (b). In both cases
$\kappa_K^2\ge1.307$, and $1.143^2=1.306449<1.307$.
\end{proof}

\begin{remark}[What the theorem rests on]\label{nc:rem:rests}
Theorem~\ref{nc:thm:kappa} uses the classical theorems (CNF), (Ch) and ($\Xi$), through
Proposition~\ref{nc:prop:23} and Lemma~\ref{nc:lem:residue}; (Kr) and the integrality of a
norm, in Theorem~\ref{nc:thm:packing}; (Mk) for $l\ge1$; and (N), through
Lemma~\ref{nc:lem:hasse}(c), only to raise the constant for $l=0$ from $1.2369$ to
$1.533$. Without Lemma~\ref{nc:lem:oddram} the theorem would read $\kappa_K^2\ge1.2369$,
which is still above $\csq^2<0.94673$. It uses no bound for the number of roots of unity, no
table of Mahler measures, no theorem of Dobrowolski type, no list of number fields and
no computation beyond the evaluation of the explicit constants above. The factor
$2^l6^s$ that separates $\kappa_K$ from $m_K$ matters: without it the bounds of this
section do not reach $\csq^2$ in many signatures, for example when $l=0$ and $e$ is small
compared with $s$, or when $s=0$ and $e\le2$.
\end{remark}
% ---- end s7-gap.tex ----
% ---- s8-numerics.tex ----
\section{Numerical checks}\label{nf:sec:numerics}

None of the following is part of a proof. The scripts and their logs are in the folder
\gdir{arithmetic-rigidity/code/}{arithmetic-rigidity/code/} of the repository \cite{repo}; the folder
\gdir{norms-in-number-fields/}{norms-in-number-fields/} there maps each of them to the result it tests.

\paragraph{Norms by type with a complex place and local conditions.} A script in
\gdir{arithmetic-rigidity/code/N/phase13/}{code/N/phase13/} (\gfile{arithmetic-rigidity/code/N/phase13/eq_check.gp}{eq\_check.gp}, log \gfile{arithmetic-rigidity/code/N/phase13/eq_check.log}{eq\_check.log}; about six
minutes) tests Theorem~\ref{nc:thm:EQ} in a case with a complex place: $F=\Q(\theta)$,
$\theta^3=2$, and $K=F(\sqrt{-3})$, of signature $(e,l,s)=(1,0,1)$, with $h_F=h_K=1$,
one ramified prime $\fp_3$ ($r=1$), $\fa=\cO_K$, $\beta_K=0.63891$. It counts the
$\nu\in\cO_F$ with $0<\rho_1(\nu)\le\lambda$, $|\rho_{\rm c}(\nu)|\le\lambda$ that are norms
from $K$ (global Hilbert symbol), for $x=\lambda^3$ up to $1.06\cdot10^7$, and splits the
count by the argument of $\rho_{\rm c}(\nu)$ in $8$ sectors and by local type at the
primes $\fp_2$ (inert), $\fp_3$ (ramified) and $\fp_5$ (inert, of norm $5$). Results:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item count divided by $\pi\beta_K\,x/(\covol(\fn_0)\sqrt{\log x})$: $1.118$, $1.097$,
$1.083$, $1.076$, $1.069$, $1.064$ at $\lambda=30,50,80,110,160,220$. The excess
decreases roughly like $1/\log x$, as for the fields of Remark~\ref{nf:rem:EQnum}.
\item the $8$ sectors of the argument: each holds between $0.12490$ and $0.12509$ of
the $1\,087\,579$ norms at $\lambda=220$ (predicted $0.125$).
\item residues modulo $\fp_5$ at $\lambda=220$: the four unit classes hold
$0.2387$, $0.2386$, $0.2386$, $0.2386$ (predicted $0.24$ each) and the class $0$ holds
$0.0456$ (predicted $0.04$).
\item valuation at $\fp_2$ equal to $0$, $1$, $2$: $0.737$, $0$, $0.194$ (predicted $0.75$, $0$,
$0.1875$); valuation at $\fp_3$ equal to $0$, $1$: $0.653$, $0.226$ (predicted $0.6667$,
$0.2222$); all norms prime to $\fp_3$ lie in the residue class $1$ modulo $\fp_3$, as
Lemma~\ref{nc:lem:cellmeasure} predicts.
\end{itemize}
The proportions that depend on a valuation approach their limits slowly (the count of
$\fm\in S$ with a prescribed valuation has its own correction of relative size
$1/\log x$); the equidistribution in argument and in unit residue classes is already
accurate to three digits.

\paragraph{The two-set inequalities.} We searched for counterexamples to
Theorem~\ref{nc:lem:twoset}(b), (c) (scripts and logs in
\gdir{arithmetic-rigidity/code/R/phase16/}{code/R/phase16/}). In $\R^2$: an optimiser over pairs of
convex polygons with $3$ to $8$ vertices and exact image measure found no ratio of the
image measure to $\min(|W|,|W'|)$ below $1.0058$; unions of grid cells, by annealing,
none below $1.333$; staircase approximations of the diamond with $2$ to $32$ steps give
$2$, $1.33$, $1.14$, $1.067$, $1.032$. In $\C^2$: the set $\{|z_1|+|z_2|\le1\}$ gives
$1.9106$ in a discretisation ($6/\pi=1.9099$); the ball gives $8/\pi$, the bidisc
$16/\pi$, the sets $|z_1|^p+|z_2|^p\le1$ with $p\in\{0.5,0.7,1.5,3\}$ at least $2.27$;
the planar problem of \eqref{nc:eq:cx3} for pairs of star-shaped sets with $3$ to $13$
knots stays above the bound by a factor $1.0036$ for equal sets and $1.025$ for
different sets. With $\sqrt{|W|\,|W'|}$ in place of the minimum the
optimiser found no ratio below $1.0078$ in $\R^2$, in agreement with
Proposition~\ref{nc:prop:geomean}(b). We also
solved, on grids of $60$, $120$ and $240$ cells, the linear programme for the best
window with sections that are symmetric intervals (maximise $\int a$ subject to
$|x-x'|\,(a(x)+a(x'))\le1$): the ratios are $1.033$, $1.017$, $1.008$, with the diamond
as optimiser, in agreement with Theorem~\ref{nc:lem:twoset}(b).

\paragraph{Boxes and diamonds.} In the quartic field of discriminant $-507$
($e=l=1$, $m_K=1.378$; \gdir{arithmetic-rigidity/code/R/phase14b/}{code/R/phase14b/}, \gfile{arithmetic-rigidity/code/R/phase14b/norm_cover.py}{norm\_cover.py}) let $U$ be the
number of norms whose type lies in the admissible region, which is the upper bound used
in the proof of Theorem~\ref{nf:thm:diamond}, and let ``limit'' be
$4m_K\,n/\sqrt{\log n}$ for the box and $2m_K\,n/\sqrt{\log n}=\kappa_K\,n/\sqrt{\log n}$
for the diamond, $n$ the number of points.
\begin{center}\small
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
 & \multicolumn{4}{c}{full box} & \multicolumn{4}{c}{diamond}\\
$R$ & $n$ & $\cN^\Delta$ & $\cN^\Delta/U$ & $U/$limit & $n$ & $\cN^\Delta$ & $\cN^\Delta/U$ & $U/$limit\\
\midrule
7 & 2679 & 3762 & 0.749 & 0.956 & 1353 & 1277 & 0.926 & 0.993\\
11 & 16319 & 21912 & 0.788 & 0.963 & 8197 & 7134 & 0.954 & 0.994\\
13 & 31877 & 41712 & 0.794 & 0.963 & 15925 & 13458 & 0.957 & 0.997\\
15 & 56481 & 72665 & 0.800 & 0.965 & 28205 & 23406 & 0.967 & 0.997\\
\bottomrule
\end{tabular}
\end{center}
The counts of admissible norms agree with Theorem~\ref{nc:thm:EQ} and the constants
$4m_K$, $2m_K$ to within $4\%$ and $0.5\%$. At this size the full box realises only $80\%$
of its admissible norms as norms of differences, the diamond $97\%$. A fibre of the norm
map with a single orbit of $U^1$ is certain to meet the doubled box only if the arc of
the hyperbola inside the window is longer than one period of $U^1$, which is
$\log1.7221$ in this field; for the box this holds for $|t|\le2.32$ out of the range
$|t|\le4$, and for the doubled diamond for $|t|\le0.93$ out of $|t|\le1$. So the upper
bound of Theorem~\ref{nf:thm:diamond} for boxes is approached slowly, if at all; the
lower bound for boxes given by Theorem~\ref{nf:thm:dense} is $2m_K$.

\paragraph{The lower bound for $\kappa_K$.} We computed, in PARI/GP
\cite{pari}, for $1347$ fields $K=F(\sqrt d)$ with $l=0$ or $l=1$, of degree up to $24$
and with $w_K$ up to $30$ (scripts and logs in \gdir{arithmetic-rigidity/code/R/phase17/}{code/R/phase17/}):
the group $U^1$, the lattice $\Lambda$, the function $\Phi$ on about $30\,000$ units,
$m_K^2$ from the definition \eqref{nc:eq:mK}, and $\prod t'(\fp)$. In all of them:
$\Phi^2$ is an integer to $10^{-36}$ and $\min\Phi\ge1$, with equality exactly when
$3\mid w_K$ and for some units of infinite order; $\covol(\Lambda)$ exceeds the bound
of Theorem~\ref{nc:thm:packing} by a factor at least $3.72$; $m_K^2$ exceeds the right
side of \eqref{nc:eq:23} by a factor between $1.001$ and $1.008$ at the minimum of each
family; $\Psi_F$ exceeds the bound of Lemma~\ref{nc:lem:residue} by a factor at least
$2.49$; and $\kappa_K^2$ exceeds the bound of Theorem~\ref{nc:thm:l0} by a factor at
least $29.9$. Class groups were certified for a part of the fields only; in degree $12$
and above they rest on GRH.

\paragraph{Chevalley's formula and the lower bound, a second search.} We computed, in
PARI/GP, for $11\,624$ fields $K=F(\sqrt d)$ that are not CM (scripts and logs in
\gdir{arithmetic-rigidity/code/R/phase19/}{code/R/phase19/}: \gfile{arithmetic-rigidity/code/R/phase19/chev.gp}{chev.gp}, \gfile{arithmetic-rigidity/code/R/phase19/scan.gp}{scan.gp}, \gfile{arithmetic-rigidity/code/R/phase19/aggregate.log}{aggregate.log};
$F$ real quadratic with $D\le110$, $28$ cubic, $19$ quartic and $8$ quintic fields $F$,
with $h_F\in\{1,2,3,4,6\}$; $17$ signatures with $e\le4$, $l\le4$, $s\le2$; $r$ from
$0$ to $6$; class groups certified for $[F:\Q]\le3$, under GRH otherwise):
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item the number of ideal classes of $K$ fixed by $\tau$, from the action of $\tau$ on
the class group, and the index $[\cO_F^\times:\cO_F^\times\cap N(K^\times)]$, from global
Hilbert symbols. The formula (Ch), in exactly the form stated in
Section~\ref{nc:sub:cited} with $t=r+e$, holds in all $11\,624$ fields; they have $t$
from $2$ to $7$, unit index from $2$ to $32$, and $3\,317$ of them have $h_F>1$.
\item the index $\iota$ from the norms of the units of $K$: the inequality of
Lemma~\ref{nc:lem:chev} holds in all fields, with equality in $9\,785$ of them.
\item $U^1$ as the kernel of the norm on units, $\mathrm{Reg}^1$, and $m_K^2$ from
\eqref{nc:eq:mK} with both kinds of Euler factors of $E$ (the product over the inert primes
up to $3000$): \eqref{nc:eq:cnf1}, hence Lemma~\ref{nc:lem:reg}(b), holds to $15$ digits;
\eqref{nc:eq:23} holds, the smallest ratio of the two sides being $1.0019$; $\Psi_F$ is at
least $2.22$ times the bound of Lemma~\ref{nc:lem:residue}, and ($\Xi$) in the form
$\xi_F(1)\le\xi_F(2)$ holds; the bounds for $\covol(\Lambda)$ and $\mathrm{Reg}^1$ in
the proofs of Theorems~\ref{nc:thm:l0} and \ref{nc:thm:l1} hold, the latter with ratio only
$1.098$ in the field of discriminant $-507$.
\item $\kappa_K^2$ against the bound of Theorem~\ref{nc:thm:kappa}. The smallest values
are: signature $(1,1,0)$, $\kappa_K^2=7.596$ (discriminant $-507$, $F=\Q(\sqrt{13})$;
then $9.996$ for discriminant $-448$ and $13.25$ for $-1156$), $5.81$ times the bound
$1.307$; $(2,1,0)$: $49.72$ (discriminant $52441$), ratio $15.6$; $(1,0,1)$: $48.02$
(discriminant $-22707$), ratio $29.9$; $(1,2,0)$: $203.0$, ratio $38.8$; $(2,0,1)$:
$375.0$, ratio $245$; $(3,1,0)$: $444.9$, ratio $57.6$; every other signature tested
has $\kappa_K^2>2000$ and a ratio above $180$.
\end{itemize}
So the smallest value of $\kappa_K$ for a field that is not CM that we know is
$\sqrt{7.596}=2.756$, for the quartic field of discriminant $-507$, against
$c_{\Q(\sqrt{-7})}=1.2207$ for CM fields other than $\Q(\sqrt{-3})$ and $\Q(i)$.
% ---- end s8-numerics.tex ----
% ---- s9-earlier.tex ----
\section{Earlier work}\label{nf:sec:earlier}

We searched for earlier statements of the results of this paper in preprint servers,
bibliographic databases and publisher pages. A search can show that something exists;
it cannot show that it does not, and we claim priority for nothing beyond the
statement that the search did not find it.

\paragraph{Counting norms.} Landau \cite{landau} and Bernays \cite{bernays} counted the
integers represented by a binary quadratic form; Blomer and Granville
\cite{blomer-granville} give the constants in the form used here. Moree and Osburn
\cite{moree-osburn} computed the number of distinct distances of discs of planar
lattices: their ``Erd\H{o}s number'' $E$ of a lattice satisfies $c=(4/\pi)E$, and their
Theorem~1 says that the hexagonal lattice has the least, followed by the square lattice.
So for imaginary quadratic fields and their orders the constant $c_K$ of
Theorem~\ref{qr:thm:B}, the ranking of the fields and the fact that only the
discriminants $-3$ and $-4$ give a constant below $1$ are known. Odoni
\cite{odoni1,odoni2,odoni3} counted norms of algebraic integers and of elements of full
modules, ordered by the norm of the ideal they generate (Remark~\ref{nf:rem:odoni}).
Prachar \cite{prachar} counted sums of two squares in arithmetic progressions; the
equidistribution in residue classes of Corollary~\ref{qr:thm:A} generalises this to all
CM fields. Hecke \cite{hecke} is the source of the equidistribution of ideals in sectors
that we use as input~(H).

\paragraph{Sumsets and norms of differences.} Kneser's theorem \cite{kneser} and the
Brunn--Minkowski inequality \cite{gardner} are the models for
Theorems~\ref{cm:thm:NK} and \ref{nc:lem:twoset}. Croot, Mao, Pohoata, Sheffer and Yip
\cite{croot} bound the size of sets $A\subset[N]^2$ on whose difference set a positive
definite form, or a norm form, takes no value too often, using the residues of $A$
modulo primes and a large sieve; this is the nearest published use that we found of the
idea that the residues of a set control the norms of its differences. The two-set form
with the geometric mean and the cases of equality in Theorem~\ref{ds:thm:astraB} are
due to ChatGPT-Astra \cite{astra}.

\paragraph{Not found.} We found no earlier statement of the following: the norm Kneser
inequality at a finite place, in any form; counts of relative norms from CM fields of
degree greater than $2$ in boxes, with their constants; the constants $\kappa_K$ of
fields that are not CM, or lower bounds for them. Lower bounds for regulators and for
relative regulators exist in the literature; we make no claim of novelty for the packing
argument of Theorem~\ref{nc:thm:packing} as a tool, and no search specific to it was made.
% ---- end s9-earlier.tex ----
% ---- s10-provenance.tex ----
\section{AI Provenance}\label{nf:sec:provenance}

This section says who produced what, so that the reader can judge how much weight the
paper can bear.

\emph{The mathematics.} The statements, proofs and computations of this paper were
produced by Claude Fable~5.2, an AI model of Anthropic, in the work for the first version \cite{amit-ar-v1} of \cite{amit-ar}
(18 to 21 December 2026), where most of them appear in a less general form. The
generalisations made here (Theorem~\ref{cm:thm:NK} and Theorem~\ref{ds:thm:astraB}(a),
(b) over an arbitrary nonarchimedean local field, where \cite{amit-ar-v1} treats
$F_v=\Q_p$; the norm count for all signatures as the single route to the CM case; the
upper bounds of Theorem~\ref{nf:thm:diamond}) and the text of this paper were written by
Claude Opus~5.5, also an AI model of Anthropic, on 21 December 2026. The model is the
author of the results and of the text.

\emph{The human contribution.} Alon Amit proposed the problem from which the results
arose, proposed separating the results on norms into this paper, supplied the note
\cite{astra}, the referee report \cite{chatgpt-report} and the pages of the printed
sources against which the cited theorems were checked, and takes responsibility for
posting the paper. He did not write or verify the proofs.

\emph{Contributions of ChatGPT \textup{(}OpenAI\textup{)}.} The note ``Products of local
norm maps'' \cite{astra} of ChatGPT-Astra contains the two-set form with the geometric mean
of Theorem~\ref{cm:thm:NK}, its synchronized induction, the classification of the cases
of equality in Theorem~\ref{ds:thm:astraB} and the example of the dyadic ramified
factors; its results are used with credit. A referee report by ChatGPT
\cite{chatgpt-report} on \cite{amit-ar-v1} proposed the certificate for the constants
$\ctri$ and $\csq$, the shorter proof of Remark~\ref{qr:rem:shortgap}, and the form of
Proposition~\ref{nc:prop:geomean}.

\emph{Checks.} The proofs taken from \cite{amit-ar-v1} were read there by further sessions
of the same model, which had not written the proof in question and derived the
statements again independently, and were tested numerically
(Section~\ref{nf:sec:numerics}). The generalisations listed above have been read once,
by the session that wrote them. Independent sessions of one model can share blind
spots, so this checking is weaker than a reading by a mathematician. \emph{No human has
verified the proofs.}

\emph{Formalization in Lean.} The results of \cite{amit-ar-v1} were formalized in Lean~4
with Mathlib; the files are in the folder \gdir{arithmetic-rigidity/lean/}{arithmetic-rigidity/lean} of the
repository \cite{repo}, whose file \gfile{arithmetic-rigidity/lean/PARTS-III-IV-STATUS.md}{PARTS-III-IV-STATUS.md} lists what is checked
and what is assumed. For the results of this paper, the following are machine-checked
as deductions from classical statements that enter as hypotheses: the norm Kneser
inequality at a finite level for every quadratic extension of number fields, tame and
wild (the two-set form for the factor at one prime, and $\nu(N(X-X))\ge|X|$ at every
level), the cases of
equality for $\Z[i]$ and $\Z[\omega]$, the two-set inequalities of
Theorem~\ref{nc:lem:twoset} with their equality cases, Proposition~\ref{nc:prop:geomean},
Theorem~\ref{nc:thm:NKinf}, the count of Theorem~\ref{nc:thm:EQ}, and the lower bound
$\kappa_K\ge1.066$ for $K\ne\Q(\sqrt{-3}),\Q(i)$ (for fields that are not CM in the
weaker form $\kappa_K^2\ge1.186$). Not formalized: Theorem~\ref{ds:thm:astraB} in
general, Corollaries~\ref{nf:cor:allradii} and \ref{qr:thm:A}, Theorems~\ref{qr:thm:B}
and \ref{nf:thm:diamond}, the values in Theorem~\ref{qr:thm:gap}(a), the refined
constants of Theorems~\ref{qr:thm:C} and \ref{nc:thm:kappa}, and Lemma~\ref{nc:lem:oddram}.
The formalization found no false statement among the results of this paper.

\emph{Classical inputs.} Section~\ref{nc:sub:cited} lists the classical theorems that
the proofs use. Their statements were compared with the printed sources cited there,
except (WA), (P), (SW), (BM), (Mk), (Kr), ($\Xi$), (L1), (L2) and Dedekind's
discriminant theorem; the comparisons are recorded in the file
\gfile{arithmetic-rigidity/lean/LITERATURE-CHECK.md}{LITERATURE-CHECK.md} of the same folder, and found no mismatch.

\emph{Computations.} Apart from the certified constants \eqref{qr:eq:enclosures} and the
nine certified cyclotomic values in the proof of Theorem~\ref{qr:thm:C}, no proof
depends on a computation. The programs and logs are in the repository \cite{repo}.

\emph{What we ask of the reader.} The results should be treated as announced and
unverified until a human reader has checked them. Corrections are welcome at the
repository.
% ---- end s10-provenance.tex ----
% ---- bib.tex ----

% ---- end bib.tex ----

\end{document}